\DocumentMetadata{lang=en-US,
pdfversion=2.0,pdfstandard=ua-2} 
\documentclass[letterpaper,12pt]{amsart}
\tagpdfsetup{math/alt/use}

\usepackage[american]{babel}
\usepackage[margin = 1.2in]{geometry}
\usepackage{amsthm}
\usepackage{etoolbox}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathrsfs}
\usepackage{csquotes}
\usepackage{bm}
\usepackage{xcolor}
\usepackage{sansmathfonts}
\usepackage[sfdefault]{biolinum}
\usepackage{graphicx}
\usepackage{caption, subcaption}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{matrix,arrows}
\usepackage{tikz-cd}
\AddToHook{env/tikzcd/begin}[paper-accessibility]{\MathCollectFalse}
\usepackage{spectralsequences}
\usepackage{youngtab}
\usepackage{mathtools}
\usepackage[normalem]{ulem}
\usepackage{rotating}
\usepackage{extarrows}
\usepackage{accents}
\usepackage{leftidx}
\usepackage{upgreek}

\usepackage{macros}
\newcommand{\bbA}{\mathbb{A}}
\newcommand{\bbC}{\mathbb{C}}
\newcommand{\bbQ}{\mathbb{Q}}
\newcommand{\bbZ}{\mathbb{Z}}
\newcommand{\bfR}{\mathbf{R}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\sH}{\mathscr{H}}
\newcommand{\tens}[1]{\mathbin{\mathop{\otimes}\limits^{\scriptscriptstyle #1}}}
\newcommand{\res}[2]{\mathbin{\operatorname{Res}^{#2}_{#1}}}
\newcommand{\ind}[2]{\mathbin{\operatorname{Ind}^{#2}_{#1}}}
\renewcommand{\ker}{\operatorname{Ker}}
\newcommand{\im}{\operatorname{Im}}
\renewcommand{\dim}{\operatorname{dim}}
\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\proj}{\operatorname{Proj}}
\renewcommand{\hom}{\operatorname{Hom}}
\newcommand{\coh}{\operatorname{coh}}
\newcommand{\qcoh}{\operatorname{Qcoh}}
\newcommand{\hilb}{\operatorname{Hilb}}

\definecolor{editpurple}{RGB}{216,48,43}
\newcommand{\rev}[1]{\textcolor{editpurple}{#1}}
\newenvironment{revblock}{\color{editpurple}}{\normalcolor}

\def\C{\mathbb{C}}
\def\Z{\mathbb{Z}}
\def\Q{\mathbb{Q}}
\def\P{\mathbb{P}}

\def\d{{\partial}}
\newcommand{\mathbbm}[1]{\mathbf{#1}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\R}{\mathbf{R}}
\newcommand{\A}{\mathbf{\mathcal{A}}}
\newcommand{\D}{\mathrm{D}}
\renewcommand{\L}{\mathbf{L}}
\renewcommand{\O}{\mathcal{O}}
\AtBeginDocument{%
  \def\P{\mathbb{P}}%
  \def\d{{\partial}}%
  \renewcommand{\L}{\mathbf{L}}%
  \renewcommand{\O}{\mathcal{O}}%
}

\makeatletter
\def\paragraph{\@startsection{paragraph}{4}%
  \z@\z@{-\fontdimen2\font}%
  {\normalfont\bfseries}}
\makeatother

\makeatletter
\patchcmd{\@sect}{\@tocwrite{#1}{#8}}{\@tocwrite{#1}{#7}}{}{}
\patchcmd{\@sect}{\@tocwrite{#1}{#8}}{\@tocwrite{#1}{#7}}{}{}
\makeatother

\usepackage{xr-hyper}
\usepackage{hyperref}

\makeatletter
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\removelastskip\vskip\z@skip
  \@startsection{}\@M\z@{\linespacing\@plus\linespacing}%
    {.5\linespacing}{\centering\contentsnamefont}{#2}%
  \ifx\contentsname#2%
  \else \addcontentsline{toc}{section}{#2}\fi
  \makeatletter
  \UseTaggingSocket{toc/starttoc/before}{#1}%
  \@input{\jobname.#1}%
  \UseTaggingSocket{toc/starttoc/after}{#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{32\p@\@plus14\p@}%
  \let\tableofcontents\relax
}
\makeatother

\hypersetup{
  pdftitle    = {The Derived McKay Correspondence in Dimension 2},
  pdfauthor   = {Dylan Spence},
  colorlinks=true,
  citecolor=orange,
  linkcolor=blue,
  urlcolor=editpurple}

\title{The Derived McKay Correspondence in Dimension 2}
\author{Dylan Spence}

\begin{document}

\begin{abstract}
  We discuss the proof of the McKay correspondence in dimension two for the affine plane. Along the way, we discuss the various background material involved in the proof, and provide a fairly complete discussion of the derived category of coherent sheaves in the presence of an action by a finite group. A bibliography and discussion of the literature are also included throughout the paper.

\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

The McKay correspondence, named after John McKay, relates conjugacy classes of nontrivial finite subgroups of $\operatorname{SL}(2,\C)$ to the affine Dynkin diagrams in the ADE classification. For such a finite group $G$, let $V$ denote its tautological two-dimensional representation. The full McKay quiver has one vertex for each irreducible representation $\rho_i$ of $G$, including the trivial representation, and $a_{ij}\in\Z_{\geq0}$ edges from the $i$th vertex to the $j$th vertex, where
$$V\otimes\rho_i\cong\bigoplus_j\rho_j^{\oplus a_{ij}}.$$
Since $V$ is self-dual, these multiplicities are symmetric and one may equally speak of the McKay graph. This graph, with the vertex labelled by the trivial representation included, is the affine (or extended) ADE diagram. Deleting that vertex and its incident edges gives the corresponding non-affine ADE diagram.

A more geometric realization begins with the quotient $\C^2/G$. Since $G$ acts freely away from the origin, this surface has only the quotient singularity at the image of $0$. In honor of Klein, who discovered them \cite{Klein}, singularities locally isomorphic to such quotients are called Kleinian singularities. On the minimal resolution, the preimage of the singular point is a connected union of rational curves. Its intersection graph is the non-affine ADE graph just described: its vertices correspond to the nontrivial irreducible representations, or equivalently to the irreducible exceptional curves. 

A different formulation, called the \emph{geometric McKay correspondence}, was formulated by Gonzalez-Sprinberg and Verdier in 1983 \cite{GSVerd-McKay}. On $U=\C^2\setminus\{0\}$, the action of $G$ is free, so $U\to U/G$ is a principal $G$-bundle. Since the resolution is an isomorphism away from its exceptional set $E$, this identifies $U$ with a principal $G$-bundle over $X\setminus E$. The associated Grothendieck-group isomorphism compares the equivariant $K$-theory of the affine plane with the ordinary $K$-theory of the resolution; here $K_0^G(\C^2)$ and $K_0(X)$ denote the Grothendieck groups of equivariant coherent sheaves and coherent sheaves, respectively.

To understand the isomorphism, let $X=\hilb^G_{\mathrm{reg}}\C^2$ be the minimal crepant resolution of $\C^2/G$, let $\mathcal Z\subset X\times\C^2$ be the universal $G$-cluster, and write $i:\mathcal Z\hookrightarrow X\times\C^2$ for its inclusion \cite{ItoNakamura}. We use $X$ and $\mathcal Z$ consistently for the resolution and its universal family.

To describe the kernel, let $\tilde p_1:X\times\C^2\to X$ and $\tilde p_2:X\times\C^2\to\C^2$ be the product projections. The integral transform is induced by
$$F\longmapsto\Phi_{\mathcal Z}(F):=
\R\tilde p_{1*}^G\bigl(\tilde p_2^*F\tens{\L}i_*\O_{\mathcal Z}\bigr),$$
where the superscript $G$ denotes the equivariant pushforward. The tensor is supported on $\mathcal Z$, which is finite over $X$, so the pushforward preserves bounded complexes with coherent cohomology. Taking Euler characteristics therefore gives the lower map in the commutative diagram
\begin{center}
\begin{tikzcd}[alt={Commutative square for the geometric McKay correspondence. The top arrow is the integral transform Phi sub Z from the bounded G-equivariant derived category of C squared to the bounded derived category of X. Both vertical arrows take K-theory classes. The bottom arrow is the induced isomorphism from G-equivariant K zero of C squared to K zero of X.}]
\D^b_G(\C^2) \arrow[r, "\Phi_{\mathcal Z}"] \arrow[d, "{[-]}"'] & \D^b(X) \arrow[d, "{[-]}"] \\
K_0^G(\C^2) \arrow[r, "{[\Phi_{\mathcal Z}]}"', "\sim"] & K_0(X).
\end{tikzcd}
\end{center}
The bottom isomorphism is the $K$-theoretic geometric McKay correspondence; its derived lift uses precisely this universal-family kernel \cite{KapranovVasserot}. Such a composition is called a ``Fourier--Mukai'' transform and has revealed itself to be a functor of fundamental importance in many contexts.

The story doesn't end here however. The Fourier-Mukai functor was named after Shigeru Mukai, who first recognized the functor's importance when studying derived categories on abelian varieties. A natural question is whether a Fourier-Mukai functor gives an equivalence of derived categories. Indeed we aim to show such an equivalence. This is the so-called \emph{derived McKay correspondence}, first proved in \cite{KapranovVasserot}, and later generalized in \cite{BKR}.

\begin{theorem}{Derived McKay correspondence}{DerivedMckay}
  Let $G$ be a finite subgroup of $\text{SL}(2,\C)$, acting on $\C^2$ via the natural action. Then there is an equivalence of triangulated categories $$\D^b(X) \cong \D^b_G(\C^2)$$ between the bounded derived category of coherent sheaves on the crepant resolution $X$ of $\C^2/G$, and the $G$-equivariant bounded derived category of coherent sheaves on $\C^2$.
\end{theorem}

\noindent This is of course a result which essentially compares the geometry of the quotient to the equivariant geometry of the plane, which provides some justification for the general principle in equivariant geometry. Namely the study of equivariant things on some object, should be the same as the study of normal things on the quotient object. The notion of geometry here seems loose, but it has long been recognized that equipping a space with a sheaf gives rise to genuine geometric structures, in particular incidence structures (a l\'a algebraic geometry), and hence one can regard the derived category as a genuinely geometric object in this sense. A more insightful person than I might also say that this correspondence is a statement about the comparison of two resolutions of singularities, one commutative, and the other non-commutative (in the sense of van den Bergh), but we will not elaborate on this here. Our aim is to prove Theorem \ref{theorem:DerivedMckay}, and introduce the necessary tools as we go.

Let us now give a brief outline of the notes. The first section is split into three parts. Up first is a rough sketch of the classification of the finite subgroups of $\text{SL}(2,\C)$, following \cite{Dolgachev-McKay}. These groups were classified by Klein in \cite{Klein} using a beautiful argument. 
We however will follow a different route due to Dolgachev \cite{Dolgachev-McKay}, which is a purely algebraic argument, and has the benefit of working over (at least in principle) any characteristic. From a larger perspective the two methods do not diverge so much geometrically, but the original has the benefit of elegance. The following subsection provides a short introduction to algebraic groups and actions on varieties, as well as the existence of a quotient by a finite group (in the affine case). The final subsection provides an introduction to representation theory, which can be skipped until the section on the equivariant derived category, where it becomes essential. 

More can be said about the surfaces $\C^2/G$ however, and the following section addresses them in more detail. In 1934, du Val \cite{duVal} characterized the Kleinian singularities as those which are \emph{crepant}, i.e., resolving them does not affect the canonical class. Such resolutions are always minimal, in the sense that they are the ``smallest" nonsingular variety birational to the original. In the same work du Val obtained the description of the minimal resolution as follows. The pre-image of the singular point $0 \in \C^2/G$ under the resolution map is a connected union of projective lines $E_1 \cup \cdots \cup E_r$, each $E_i \cong \P^1$, with self-intersection -2. To each curve one associates a vertex, and two such vertices are connected by an edge if the corresponding curves intersect. The miracle is that these intersection graphs then give the ADE Dynkin diagrams. The modern and convenient approach is to understand these resolutions as suitable fine moduli spaces of objects on the surface, which are in a rough sense tracking the original polyhedra which arose as part of the classification. This allows us inordinate strength when we define the Fourier-Mukai transform later.

While the classical story ends here, we want to go further and see the equivalence of derived categories as in Theorem \ref{theorem:DerivedMckay}. Derived categories were first developed in the thesis of Verdier \cite{Verdier}. While they have long been seen as the correct framework for derived functors and their applications to algebraic geometry, they have of late been recognized as an invariant of a scheme which (somewhat mysteriously) controls much of the geometry. The next section (and the following) deal exclusively with the foundations of their theory. This section and the next form the bulk of the note. I have tried to simultaneously make the discussion elementary and yet comprehensive, and I hope that I have succeeded. The related equivariant derived category is also addressed shortly thereafter, and the final section gives a brief but thorough tour of the theory of Fourier-Mukai transforms before moving on to the proof.

\textbf{AI Disclosure:} An early and unfinished version of this document was available online on the author's website since approximately 2018. The author used an AI assistant to act as a copy-editor, fixing many mathematical and grammatical mistakes. Some portions of these notes were also completed and expanded by the AI assistant. All changes were reviewed and accepted by the human author, and they retain full responsiblity for the content.

\section{Algebraic Groups and Geometric Invariant Theory}

\subsection[Finite Subgroups of SL(2, C)]{Finite Subgroups of \texorpdfstring{$\operatorname{SL}(2,\C)$}{SL(2, C)}}
Our first goal will be to sketch the following classical theorem. This is not, strictly speaking, integral to the rest of the note, so the reader may skip this section if they desire. We don't prove the following in complete detail either, so more interested readers should see the references.
\begin{theorem}{}{}
  Let $G$ be a finite subgroup of $\operatorname{SL}(2,\C)$. Then up to conjugacy, $G$ is one of the following:
  \begin{enumerate}
    \item $\Z/n\Z$ for some $n \in \Z_{>0}$,
    \item a binary dihedral group of order $4n$ ($n\geq2$),
    \item the binary tetrahedral group of order 24,
    \item the binary octahedral group of order 48, or
    \item the binary icosahedral group of order 120.
  \end{enumerate}
\end{theorem}

This classification was originally done by Klein. The original argument is briefly as follows. Any finite subgroup of $\operatorname{SL}(2,\C)$ is conjugate to a finite subgroup of $\operatorname{SU}(2)$, as it preserves a Hermitian inner product on $\C^2$. Passing then to $\operatorname{SU}(2)$, we have at our disposal a beautiful mathematical fact: it is the double cover of $\operatorname{SO}(3)$. This allows us to think about finite subgroups of $\operatorname{SL}(2,\C)$ via their images in the group of orientation-preserving isometries of the sphere. Such finite subgroups come in only a few classes, namely the rotational symmetry groups of regular polyhedra, and two infinite families given by the cyclic groups of any order and the dihedral groups. Lifting these back to the original group, we obtain the desired classification.
Note that by the dual identification of regular polyhedra, we only need to consider the binary groups corresponding to the tetrahedron, octahedron, and icosahedron.

While the above is certainly elegant and beautiful, we will follow roughly the first half of a more algebraic route, due to Dolgachev \cite{Dolgachev-McKay}. This is more natural for our purposes, and at least a priori, has the benefit of working over a field of any characteristic not dividing $|G|$. We know that $\operatorname{GL}(2,\C)$ acts naturally on $\P^1$, i.e., $[t_0:t_1] \mapsto g[t_0:t_1] = [at_0+bt_1:ct_0+dt_1]$, 
and if we quotient by $g \sim \lambda g$ for $\lambda \in \C^\times$ we have the well-known fact $\operatorname{Aut}(\P^1) = \operatorname{PGL}(2,\C)$.

For each $g\in\operatorname{GL}(2,\C)$, choose $\delta\in\C^\times$ with $\delta^2=\det(g)$. Then $\delta^{-1}g\in\operatorname{SL}(2,\C)$, and $g$ and $\delta^{-1}g$ have the same image in $\operatorname{PGL}(2,\C)$. In particular, the natural map $\operatorname{SL}(2,\C)\to\operatorname{PGL}(2,\C)$ is surjective.

Since we are in dimension two, $\det(g) = \det (-g)$, and the only scalar matrices in $\operatorname{SL}(2,\C)$ are $\pm I_2$. Thus the map sending an element of $\operatorname{SL}(2,\C)$ to the automorphism of $\P^1$ it determines has $\{\pm I_2\}$ as its kernel. Together with the surjectivity just proved, this gives the proposition below.

\begin{proposition}{}{}
  The sequence \[1 \to \Z/2\Z \to \operatorname{SL}(2,\C) \to \operatorname{Aut}(\P^1)\to 1\] (with maps described above) is exact.
\end{proposition}

Given a finite subgroup $G \subset \operatorname{SL}(2,\C)$, its image is a finite subgroup of $\operatorname{Aut}(\P^1)$. Moreover, $|G|$ is either even or odd. If $|G|$ is even, then $G$ contains an element of order $2$ by Cauchy's theorem, which must be $-I_2$ (the unique element of order $2$ in $\operatorname{SL}(2,\C)$); hence $G$ is the full preimage of its image in $\operatorname{Aut}(\P^1)$. If $|G|$ is odd, then $-I_2 \notin G$, so $G$ maps isomorphically onto an odd-order subgroup of $\operatorname{Aut}(\P^1)$. Thus we have mostly reduced the problem to classifying finite subgroups of the automorphism group of $\P^1$.

Let $\overline{G}$ be a finite subgroup of $\operatorname{Aut}(\P^1)$. If $\overline{G}$ is trivial, its preimage in $\operatorname{SL}(2,\C)$ is either trivial or $\{\pm I_2\}$, so these cases are already covered by the cyclic family. Assume henceforth that $\overline{G}$ is nontrivial. Each element of $\overline{G}$ has a finite-order lift in $\operatorname{SL}(2,\C)$: if $\overline{g}$ has order $m$ and $g$ is any lift, then $g^m=\pm I_2$, and hence $g^{2m}=I_2$. Such a lift is diagonalizable as it has finite order. If $\overline{g}\neq 1$, then $g$ is not a scalar multiple of the identity, so it has two distinct eigenvalues and exactly two one-dimensional eigenspaces. Consequently, every nonidentity element of $\overline{G}$ has exactly two fixed points in $\P^1$.

Keeping this in mind, set
\[\Sigma = \{(x,\bar g) \in \P^1 \times(\overline{G}\setminus\{1\}) \, | \, \bar{g}x = x\}\]
to be the incidence correspondence of fixed points and the automorphisms fixing them. Let $p:\Sigma \to \P^1$ be the projection. Now decompose $p(\Sigma) = O_1 \cup \cdots \cup O_k$ into disjoint orbits. Since all stabilizer subgroups of points in the same orbit are conjugate, $e_i = |\operatorname{Stab}_{\overline{G}}(x)|$ is the same for all $x \in O_i$, so by orbit-stabilizer, $|O_i| = N/e_i$, where $N = |\overline{G}|$.

Counting the cardinality of $\Sigma$:
\begin{align*}
  |\Sigma| & = 2 (N-1) = \sum_{x \in p(\Sigma)} (|\operatorname{Stab}_{\overline{G}}(x)|-1) = \sum_{i=1}^k \sum_{x \in O_i}(|\operatorname{Stab}_{\overline{G}}(x)|-1) \\
  & = \sum_{i=1}^k |O_i|(e_i-1) = \sum_{i=1}^k \frac{N(e_i-1)}{e_i}.
\end{align*}

\noindent Rearranging gives the equation
\[\sum_{i=1}^k \frac{1}{e_i} = k-2+ \frac{2}{N}.\]
Since $\Sigma$ is nonempty, we must clearly have $k>0$. Further, since $e_i \geq 2$, the left-hand side is less than or equal to $k/2$, and so
\[k-2 + 2/N \leq k/2 \implies k/2-2 + 2/N \leq 0.\]
Thus $k/2\leq2-2/N<2$, which gives $k<4$. On the other hand, the reciprocal sum is positive. If $k=1$, this would require $-1+2/N>0$, impossible because $N\geq2$ and hence $2/N\leq1$. Therefore $k\geq2$, and we conclude that $k=2$ or $3$.

If $k=2$, the equation becomes $1/e_1+1/e_2=2/N$. Since every stabilizer satisfies $e_i\leq N$, we have $1/e_i\geq1/N$, which forces $e_1=e_2=N$. Since $|O_i| = N/e_i$, all of $\overline{G}$ fixes each of two points in $\P^1$. Call these points $z_1$ and $z_2$, and by a projective automorphism we may assume they are $0$ and $\infty$. In affine coordinates, every element of $\overline{G}$ must then have the form $z \mapsto az$. These form a finite subgroup of $\C^\times$, which must be cyclic, and hence $\overline{G}$ is cyclic.

If $k=3$, the equation
\[\frac{1}{e_1} + \frac{1}{e_2} + \frac{1}{e_3} = 1 + \frac{2}{N}\]
poses a Diophantine problem, and admits exactly three isolated solutions and one family. Setting $x=e_1$, $y=e_2$, $z=e_3$, and $w=N$, where $x,y,z\geq2$ and $w>0$, and multiplying by $e_1e_2e_3N$ gives
\[yzw+xzw+xyw=xyzw+2xyz,\]
or equivalently,
\[yzw+xzw+xyw-xyz(w+2)=0.\]

The infinite family of solutions occurs when $N=2n$ for some $n\geq 2$. Then $(e_1,e_2,e_3;N) = (2,2,n;2n)$ is a solution, which we will refer to as an orbit type. Choose an orbit $O_3$ of size $2$ and normalize it as $\{0,\infty\}$ by conjugating $\overline{G}$ if necessary. The stabilizer $H = \operatorname{Stab}_{\overline{G}}(0) = \operatorname{Stab}_{\overline{G}}(\infty)$ then has order $n$ and fixes both points. In affine coordinates it is generated by an automorphism $\bar{g_1}:z \mapsto az$, where $a$ is a primitive $n$th root of unity.

Now choose $\bar{g_2}\in\overline{G}$ sending $0$ to $\infty$. Since $\{0,\infty\}$ is an orbit, $\bar{g_2}(\infty)=0$, and hence $\bar{g_2}:z\mapsto c/z$ for some $c\in\C^\times$. After rescaling the affine coordinate, which does not change $\bar{g_1}$, we may assume $c=1$, so $\bar{g_2}(z)=1/z$. In particular, $\bar{g_2}$ has order $2$ and is not in $H$. The subgroup $H$ has index $2$ and is therefore normal. Moreover, $\langle \bar{g_1}\rangle\cap\langle \bar{g_2}\rangle=1$, and these two subgroups generate a group of order $2n$. A simple computation gives $\bar{g_2}\bar{g_1}=\bar{g_1}^{-1}\bar{g_2}$, so $\overline{G}=H\rtimes\langle \bar{g_2}\rangle$ is the ordinary dihedral group of order $2n$. Its full preimage in $\operatorname{SL}(2,\C)$ is the binary dihedral group of order $4n$, corresponding to the singularity of type $D_{n+2}$.

The possible orbit data are recorded in the table below, together with generators for the corresponding subgroups of $\operatorname{SL}(2,\C)$. For the details of the remaining $k=3$ cases, see \cite{Dolgachev-McKay}.

It remains, however, to determine the finite subgroups $G$ of $\operatorname{SL}(2,\C)$ lifting the groups $\overline{G}$. By the discussion above, if $\overline{G}$ is not cyclic of odd order, then $G$ is its full preimage, so $|G| = 2|\overline{G}|$. Indeed, every such $\overline{G}$ has even order, hence so does $G$, forcing $-I_2 \in G$. Moreover, if $\overline{G}$ is cyclic of even order $n$, a lift of a generator is conjugate to $\operatorname{diag}(\zeta_{2n},\zeta_{2n}^{-1})$, which has order $2n$, so $G \cong \Z/2n\Z$. Thus $G$ is either a cyclic group, a binary dihedral group of order $4n$, the binary tetrahedral group of order 24, the binary octahedral group of order 48, or the binary icosahedral group of order 120. If $\overline{G}$ is cyclic of odd order $n$, then a subgroup of $\operatorname{SL}(2,\C)$ lifting it is either an isomorphic copy of $\overline{G}$ or the full preimage, which is isomorphic to $\Z/2\Z\times\overline{G}\cong\Z/2n\Z$.

\begin{center}
  \tagpdfsetup{table/header-rows={1}}
  \resizebox{\columnwidth}{!}{
  \begin{tabular}{| c | c | c |}
    \hline
    Group & $(e_1,e_2,e_3;N)$ & Generators in $\operatorname{SL}(2,\C)$ \\ \hline
    Cyclic $\Z/n\Z$ & - & ${\begin{pmatrix} \zeta_n & 0 \\ 0 & \zeta_n^{-1} \end{pmatrix}}$ \\ \hline
    Binary Dihedral ($n\geq 2$) & $(2,2,n;2n)$ & ${\begin{pmatrix} \zeta_{2n} & 0 \\ 0 & \zeta_{2n}^{-1} \end{pmatrix}}$, ${\begin{pmatrix} 0 & i \\ i & 0 \end{pmatrix}}$\\ \hline
    Binary Tetrahedral &$(2,3,3;12)$ & ${\begin{pmatrix} \zeta_{4} & 0 \\ 0 & \zeta_{4}^{-1} \end{pmatrix}}$, ${\begin{pmatrix} 0 & i \\ i & 0 \end{pmatrix}}$,  $\displaystyle \frac{1}{1-i}{\begin{pmatrix} 1 & i \\ 1 & -i \end{pmatrix}}$ \\ \hline
    Binary Octahedral & $(2,3,4;24)$ & ${\begin{pmatrix} \zeta_{8} & 0 \\ 0 & \zeta_{8}^{-1} \end{pmatrix}}$, ${\begin{pmatrix} 0 & i \\ i & 0 \end{pmatrix}}$,  $\displaystyle \frac{1}{1-i}{\begin{pmatrix} 1 & i \\ 1 & -i \end{pmatrix}}$\\ \hline
    Binary Icosahedral & $(2,3,5;60)$ & ${\begin{pmatrix} \zeta_{10} & 0 \\ 0 & \zeta_{10}^{-1} \end{pmatrix}}$, ${\begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}}$,  $\displaystyle \frac{1}{\sqrt{5}}{\begin{pmatrix} \zeta_5 - \zeta_5^4 & \zeta_5^2-\zeta_5^3  \\ \zeta_5^2 - \zeta_5^3 & -\zeta_5 + \zeta_5^4 \end{pmatrix}}$ \\ \hline
  \end{tabular}}
\end{center}

\noindent In the table, $\zeta_n=e^{2\pi i/n}$ denotes a primitive $n$th root of unity.

\subsection{Algebraic Groups}

The McKay correspondence as we will present it lies firmly inside the realm of algebraic geometry. As such we want to now tackle the questions of what is a group object in algebraic geometry? what is an action of such an object? and how do we take a quotient of a variety with such an action?
The main result of this section is a discussion and proof of the existence of a quotient of an affine variety by a finite (algebraic) group. We follow this with a brief discussion of geometric invariant theory and give the explicit equations which describe the quotient surfaces $\C^2/G$. 

\begin{definition}{}{AlgGroup}
  A group scheme $G$ over $k$ is a group object in the category of schemes over $k$. That is, we have a ``multiplication'' $\mu:G \times G \to G$, a morphism for the ``inverse'' $\iota:G \to G$, and a section $e: \spec k \to G$ giving the identity element, all satisfying the following diagrams:
  \begin{center}
    \begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Associativity of multiplication: both paths from G times G times G to G, using mu and the identity map, give the same morphism.}]
G \times G \times G \arrow[d, "\mu \times \text{id}"] \arrow[r, "\text{id} \times \mu"] & G \times G \arrow[d, "\mu"] \\
G \times G \arrow[r, "\mu"] & G
\end{tikzcd}
  \endgroup
\begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Identity laws for a group scheme: multiplication with the identity section e on either side agrees with the canonical isomorphism from Spec k times G to G.}]
  \operatorname{Spec} k\times G \arrow[rd, "\cong"'] \arrow[r, "e \times \text{id}"] & G \times G \arrow[d, "\mu"] & G \times\operatorname{Spec} k \arrow[l, "\text{id} \times e"'] \arrow[ld, "\cong"] \\
  & G &
\end{tikzcd}
  \endgroup
\begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Inverse laws for a group scheme: composing iota times identity or identity times iota with multiplication factors through the identity section e.}]
   G \arrow[d] \arrow[r, "\iota \times \text{id}"] & G \times G \arrow[d, "\mu"] & G \arrow[l, "\text{id} \times \iota"'] \arrow[d]  \\
   \operatorname{Spec} k \arrow[r, "e"] & G & \operatorname{Spec} k \arrow[l, "e"']
 \end{tikzcd}
  \endgroup
  \end{center}
\end{definition}

\noindent Alternatively one could define them in terms of their functor of points, which can be computationally more convenient, but for us obscures the point. An algebraic group will be a group scheme which is reduced, separated, and of finite type over a field (in particular, $\C$). In other words, an algebraic group is a group scheme which is also a variety.

\begin{example}{}{}
  We may realize the general linear group $\operatorname{GL}(n,\bbC)$ as an algebraic group as follows. Consider such a matrix as an element of $\bbA^{n^2}$, and recall that the determinant is a polynomial in the entries. Hence, $\operatorname{GL}(n,\bbC) \cong D(\det) \cong V(t\det -1) \subset \bbA^{n^2+1}$ and is an affine variety. To realize it as an algebraic group, we see that the multiplication map is normal matrix multiplication, as the entries of the product are polynomials in the entries of the two terms. Similarly matrix inversion is also algebraic (once the determinant is inverted) by considering the adjugate matrix. 

  As a corollary to this example, any Zariski-closed subgroup is also an algebraic group, for a particularly relevant example, $\operatorname{SL}(n,\C)$, as this is the group defined by $\det(A) -1=0$.

  Another special case is the group $\C^\times = \operatorname{GL}(1,\C)$ is a (one-dimensional) algebraic torus. More generally, if $T_n \subset \operatorname{GL}(n,\C)$ is the subgroup of diagonal matrices, we can easily see that $T_n \cong (\C^\times)^n$, and this is appropriately considered as a higher dimensional algebraic torus. A toric variety is a normal variety $X$ containing an algebraic torus $T$ as a dense open subset, such that the multiplication action of $T$ on itself extends to an action of $T$ on all of $X$ \cite{CoxLittleSchenck}. These form a particularly amiable class of objects to work with. There is a large amount of literature on the subject of toric varieties.
\end{example}

\begin{example}{}{}
  The most common first examples one encounters are the additive and multiplicative group schemes, given by $\mathbb{G}_a = \spec k[t]$ and $\mathbb{G}_m = \spec k[t,t^{-1}]$, where the multiplication map is given by the maps \[k[t] \to k[t] \otimes_k k[t], \qquad t \mapsto 1 \otimes t+t\otimes 1\] and \[k[t,t^{-1}] \to k[t,t^{-1}] \otimes_k k[t,t^{-1}], \qquad t \mapsto t \otimes t\] respectively. We leave it to the reader to check the remaining conditions on the definition.
\end{example}

There are many examples of algebraic groups, however the most important example for us is the following:
\begin{example}{Finite Groups}{}
  There are many ways to see that finite groups are algebraic. Indeed since $\operatorname{GL}(n,\C)$ is an algebraic group, any Zariski-closed subgroup is also an algebraic group. Since $\mathfrak{S}_n$ can be realized as a group of permutation matrices (a set of closed points in $\operatorname{GL}(n,\C)$ - hence an algebraic group), and every finite group is a subgroup of some $\mathfrak{S}_n$, it follows that every finite group is algebraic.

  Another construction is a special case of so-called \emph{constant group schemes}. Let $G$ be a finite group; we construct a group scheme \[\mathbb{G} = \coprod_{g\in G} (\spec \C)_g\] which is simply the disjoint union of points labeled by group elements. We then give the group structure by defining the multiplication to be $\mu: \mathbb{G} \times \mathbb{G} \to \mathbb{G}$ mapping the component $(\operatorname{Spec}\C)_{g_1} \times_{\operatorname{Spec}\C} (\operatorname{Spec}\C)_{g_2} \cong (\operatorname{Spec}\C)_{(g_1,g_2)}$ isomorphically onto $(\operatorname{Spec}\C)_{g_1 g_2}$
  We leave it to the reader to show that this is an algebraic group.
\end{example}

Affine algebraic groups are also intimately connected to objects in algebra known as (commutative) \emph{Hopf algebras}. These algebras, in many ways, are the fundamental objects of study in representation theory. We won't delve into this very intricate and fascinating subject here. Roughly speaking, Hopf algebras are algebras that are in a precise sense self-dual: whereas an algebra object in a category is equipped with multiplication and unit morphisms, a coalgebra object satisfies the dual diagrams with all arrows reversed, and a Hopf algebra carries compatible algebra and coalgebra structures. In our case, if $G = \spec H$ is an affine algebraic group over a field $k$, then $H$ is already a $k$-algebra, and since the spectrum is a contravariant equivalence, the multiplication map $\mu :G \times G \to G$ gives rise to an opposite map $H \to H \otimes H$, etc. In fact, we presented both the additive and multiplicative groups above in this language. Chasing through all of the conditions, we see that the functor $G\mapsto\mathcal O(G)$ gives a contravariant equivalence between affine algebraic groups over $k$ (in the reduced, finite-type sense used here) and finitely-generated reduced commutative Hopf $k$-algebras; equivalently, this is an equivalence with the opposite category of such Hopf algebras \cite{Waterhouse}.

We hope the reader has been enjoying themselves so far, as we now turn away from looking at algebraic groups directly, and now focus on how they interact with other algebraic varieties.

\begin{definition}[label={GVariety}]{}{}
  A $G$-variety $X$ is a variety with the action of an algebraic group $G$: $\sigma :G \times X \to X$, which is a morphism of varieties, satisfying the following two diagrams:
  \begin{center}
    \begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Compatibility of a group action with multiplication: both routes from G times G times X to X, using mu and sigma, give the same morphism.}]
G \times G \times X \arrow[d, "\mu \times \operatorname{id}_X"] \arrow[r, "\text{id} \times \sigma"] & G \times X \arrow[d, "\sigma"] \\
G \times X \arrow[r, "\sigma"] & X
\end{tikzcd}
  \endgroup
\begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Identity condition for a group action: the identity section followed by sigma gives the canonical isomorphism from Spec k times X to X.}]
\operatorname{Spec} k \times X \arrow[r, "e \times \text{id}"] \arrow[rd, "\cong"'] & G \times X \arrow[d, "\sigma"] \\
 & X
\end{tikzcd}
  \endgroup
  \end{center}
\end{definition}

\noindent Our goal here is of course to see the existence of a quotient by a finite group (with no conditions on the action!). First, note that a $G$-variety comes with an obvious action on its sheaf of functions, in particular if $f$ is a regular function then we can define $gf(x) = f(g^{-1} x)$. This will be important later. 

Let us now try to formulate a correct notion of a quotient of a variety by some action of an algebraic group. This is a notoriously tricky question, but the machinery that we will use mostly appears in \cite{Mumford-GIT} and \cite{Dolgachev-IT}. In general, quotients in algebraic geometry are difficult to get a good grip on, simply because the Zariski topology does not offer us enough control on the orbits of an algebraic group. As such the subject of Geometric Invariant Theory addresses this in the case of a so-called \emph{reductive} algebraic group; by carefully discarding bad orbits, and defining a quotient in terms of the good ones. The more modern approach is to replace the Zariski topology with a Grothendieck topology (usually the \'etale topology) and work with quotient stacks instead, which have nice existence and universal properties. 

For the reader who wants to learn more, the two sources mentioned above are invaluable. Another introductory treatment can be found in \cite{Harris-AG}, but for us, we can at least motivate what the right definition should be. For starters, we need to know what a quotient of a variety needs to satisfy. The beginning definition is as follows.

\begin{definition}{}{}
Let $X$ be a $G$-variety with action $\sigma$. A pair $(Y,\pi:X\to Y)$ is a categorical quotient of $X$ by $G$ if $\pi$ is $G$-invariant (equivalently, the diagram
\begin{center}
  \begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Invariance of the quotient map pi: sigma followed by pi equals projection to X followed by pi.}]
G \times X \arrow[d, "p_2"'] \arrow[r, "\sigma"] & X \arrow[d, "\pi"] \\
X \arrow[r, "\pi"] & Y
\end{tikzcd}
  \endgroup
\end{center}
commutes) and every $G$-invariant morphism $f:X\to Z$ factors uniquely as $f=g\circ\pi$ for some morphism $g:Y\to Z$ in the category under consideration.
\end{definition}

\noindent This universal property still gives a very weak notion of quotient. The fibers $\pi^{-1}(p)$ in general need not be orbits, and the quotient need not have the quotient topology.

We want to define something stronger, typically called the geometric quotient, and the key realization is that we know how to do this as a \emph{set}. We set $X/G$ to be the orbit space, and give it the finest topology such that the canonical projection $\pi:X \to X/G$ is continuous, i.e., $U \subset X/G$ is open if and only if $\pi^{-1}(U)$ is open. Now we want to give this the structure of a ringed space, so choose some class of functions. If $\phi \in \O_{X/G}(U)$, then the pullback $\pi^* \phi = \phi \circ \pi$ must be a function on $\pi^{-1}(U)$, which is obviously $G$-invariant. Using this we can make $X/G$ into a ringed space by setting $\O_{X/G}(U) = \O_X(\pi^{-1}(U))^G$. 
We still want the fibers of $\pi$ to be orbits however, and still in the realm of sets, this is taken care of by requiring that the map $(\sigma,p_2) = \Psi :G \times X \to X \times X$ has $X \times_{X/G} X$ as its image. Indeed, the elements of $X \times_{X/G} X$ are those pairs in $(x,y) \in X \times X$ each map to the same place under the projection, i.e. $\pi(x) = \pi(y)$. This happens precisely when $x$ and $y$ have the same orbit, so this condition then obviously implies that the fibers of $\pi$ are the orbits.

In the land of algebraic geometry things are more complicated, as we cannot describe the topology on the fiber product as simply the product topology, yet the same idea still works.

\begin{definition}{}{}
  A good geometric quotient of a $G$-variety $X$ is a pair $(Y,\pi)$ with $\pi:X \to Y$ a $G$-invariant morphism satisfying:
  \begin{enumerate}
    \item $\pi$ is surjective,
    \item for any subset $U \subset Y$, $U$ is open if and only if $\pi^{-1}(U)$ is open in $X$,
    \item for any open subset $U \subset Y$, the morphism $\O_Y(U) \to ((\pi_*\O_X)(U))^G$ is an isomorphism,
    \item the image of the morphism $\Psi: G \times X \to X \times X$ is $X \times_Y X$.
  \end{enumerate}
\end{definition}
\noindent Of course, one can check directly that a good geometric quotient is automatically a categorical quotient, so we have not lost anything here. To prove the existence of a good geometric quotient in the case of a finite group, we have one more fact that we wish to recall, one from commutative algebra.

\begin{proposition}{}{}
  Let $G$ be a finite group of $\C$-algebra automorphisms of a finitely generated integral domain $A$ over $\C$. Then the subalgebra $A^G$ is finitely generated.
\end{proposition}
\begin{proof}
  We first show that $A$ is integral over $A^G$. Let $b \in A$, and consider the polynomial
  \[p_b(t) = \prod_{g \in G} (t - g\cdot b).\]
  Applying an element of $G$ permutes the factors, so every coefficient of $p_b$ lies in $A^G$. The polynomial is monic, and $p_b(b)=0$ because the factor corresponding to the identity element vanishes at $t=b$.

  Now let $\xi_1,\ldots,\xi_m$ be generators of $A$ as a $\C$-algebra, and let $R$ be the $\C$-subalgebra generated by the elementary symmetric functions of all conjugates of the $\xi_i$. This is a finite set of generators, so $R$ is a finitely generated $\C$-algebra and hence Noetherian. Each $\xi_i$ is integral over $R$, and therefore $A=R[\xi_1,\ldots,\xi_m]$ is a finite $R$-module. Since $R\subseteq A^G\subseteq A$, the invariant ring $A^G$ is an $R$-submodule of the Noetherian $R$-module $A$, and is consequently finite over $R$. Combining finitely many $R$-module generators of $A^G$ with finitely many $\C$-algebra generators of $R$ shows that $A^G$ is a finitely generated $\C$-algebra.
\end{proof}

Finally then we come to the main theorem of this section. The interested reader should seek a more thorough introduction to the subject, as in many places the following theorem is a mere example.

\begin{theorem}{}{Quotient}
  Let $G$ be a finite group acting on an affine variety $X$. Then a good geometric quotient $X/G$ exists and is an affine variety.
\end{theorem}
\begin{proof}
  Let $X = \spec A$, with $G$ regarded as a finite algebraic group. By the preceding proposition, $A^G$ is finitely generated over $\C$. Put $Y=\spec A^G$, and let $\pi:X\to Y$ correspond to the inclusion $A^G\hookrightarrow A$. It is $G$-invariant because the functions in $A^G$ are fixed by $G$. Since $A$ is finitely generated as a $\C$-algebra and integral over $A^G$, it is a finite $A^G$-module. The morphism $\pi$ is surjective by the lying-over theorem for the integral extension $A^G\hookrightarrow A$. Thus $\pi$ is finite and surjective; in particular, it is closed.

  For condition (2), continuity already shows that $\pi^{-1}(U)$ is open whenever $U$ is open. Conversely, suppose that $\pi^{-1}(U)$ is open for a subset $U\subseteq Y$. Surjectivity gives
  \[Y\setminus U=\pi\bigl(X\setminus\pi^{-1}(U)\bigr),\]
  which is closed because $\pi$ is closed. Hence $U$ is open, so $Y$ has the quotient topology.

  For condition (3), we check the standard basis of opens $D(f)$, where $f\in A^G$. Here $\pi^{-1}(D(f))=D(f)\subseteq X$, and there are natural identifications
  \[(\pi_*\O_X)(D(f))=\O_X(\pi^{-1}(D(f)))=A_f.\]
  Since $f$ is invariant, taking $G$-invariants commutes with localization at $f$; explicitly,
  \[(A_f)^G\cong(A^G)_f.\]
  Thus the natural map $\O_Y\to(\pi_*\O_X)^G$ is an isomorphism on every $D(f)$, and therefore an isomorphism of sheaves.

  Finally, we prove transitivity of $G$ on the primes lying over a fixed prime. Let $\mathfrak q,\mathfrak q'\subset A$ satisfy $\mathfrak q\cap A^G=\mathfrak q'\cap A^G=\mathfrak p$. If no $g\mathfrak q'$ equals $\mathfrak q$, prime avoidance gives an element $a\in\mathfrak q$ such that $a\notin g\mathfrak q'$ for every $g\in G$. Then
  \[\prod_{g\in G}g(a)\in\mathfrak q\cap A^G=\mathfrak p.\]
  On the other hand, $g(a)\notin\mathfrak q'$ for every $g$, since $a\notin g^{-1}\mathfrak q'$. Primality of $\mathfrak q'$ therefore implies that the product does not belong to $\mathfrak q'$, contradicting $\mathfrak p\subseteq\mathfrak q'$. Hence the primes over $\mathfrak p$ form one $G$-orbit. Consequently, on the points of the underlying varieties, two points of $X$ have the same image in $Y$ precisely when they lie in the same $G$-orbit, so $\Psi=(\sigma,p_2)$ has the required fiber-product image. This proves that $X/G=Y$ is a good geometric quotient and is an affine variety.
\end{proof}

Now for our purposes, the only things that remain are the rings $\C[x,y]^G$ for the finite subgroups $G$ that we classified above. Now $\operatorname{SL}(2,\C)$ acts on $\C^2$ as usual, and this induces an action on the functions\footnote{In actuality, we should specify that the group acts on the linear homogeneous polynomials, and then higher polynomials are products of these. That way, we get the needed requirement that $g(fh) = (gf) (gh)$} $\C[x,y]$ via $gf(p) = f(g^{-1}p)$. Since $G$ is finite, $\C[x,y]$ is finite over $\C[x,y]^G$, and hence $\dim(\C^2/G)=\dim\C[x,y]^G=\dim\C[x,y]=2$. So now all we need are what the invariant polynomials in each case are.

It so happens that the subalgebra is generated by three invariant polynomials (we do not prove this fact, see \cite{Dolgachev-IT} for details). Consider the resulting surjection $\C[u,v,w]\twoheadrightarrow\C[x,y]^G$. Its kernel is prime because $\C[x,y]^G$ is a domain. Since the polynomial ring has dimension three and $\C[x,y]^G$ has dimension two, this prime has height one. Every height-one prime in the polynomial ring, which is a unique factorization domain, is principal; its generator may be taken  to be irreducible. Therefore
\[\C[x,y]^G \cong \C[u,v,w]/(f(u,v,w)).\]

Computing precisely these invariant polynomials varies in difficulty, and to avoid straying too far from the goal we have taken the liberty to include what form $f$ takes explicitly in each case below. As an easy example, the ring of invariants for cyclic groups is simple to compute. Indeed the group $\Z/n\Z$ acts by $x \mapsto \zeta_n x$ and $y \mapsto \zeta_n^{-1} y$. The three invariant monomials can be seen directly to be exactly $x^n, y^n, xy$, and so we see that \[\C[x,y]^{\Z/n\Z} \cong \C[u,v,w]/(uv-w^n).\]

\begin{figure}[h!]
  \tagpdfsetup{table/header-rows={1}}
  \centering \begin{tabular}{| c | c |}
    \hline
    Group & $f(u,v,w)$ \\ \hline
    Cyclic $\Z/n\Z$ & $uv-w^n$ \\ \hline
    Binary Dihedral $\text{BD}_{4n} \,\, (n\geq 2$) & $w^2+u(v^2 + u^n)$ \\ \hline
    Binary Tetrahedral & $w^2+u^4+v^3$ \\ \hline
    Binary Octahedral & $w^2+u(v^3+u^2)$ \\ \hline
    Binary Icosahedral & $u^2+ v^3+w^5$ \\ \hline
  \end{tabular}
  \caption{Defining relations for the invariant rings of the finite subgroups of $\operatorname{SL}(2,\C)$.}
  \label{TableEqns}
\end{figure}

\subsection{Representation Theory of Finite Groups}
This section is intended to be a convenient resource for the reader who may have forgotten (or doesn't know) much representation theory. Everything in this section can be skipped for now, but will be used when we discuss the equivariant derived category and briefly when we discuss the $G$-Hilbert scheme. 

Here one should assume that the ground field is $\C$. Let $G$ be a finite group throughout. All of this section was taken from various personal notes, as well as \cite{FultonHarris} and \cite{LorenzReps}. Since many results were borrowed from various places, and the original sources overlap, we have decided to omit citations here, instead directing the reader to the two books mentioned above. We have the following definition, which is the start of the entire subject.

\begin{definition}{}{}
  A representation of $G$ is a group homomorphism $\rho:G \to \operatorname{GL}(V)$, where $V$ is some vector space (over $\C$). A finite dimensional representation is a representation where $\dim_\C V <\infty$.
\end{definition}

Strictly speaking, a representation consists of three pieces of data, a group $G$, a vector space $V$, and a group homomorphism $\rho:G \to \operatorname{GL}(V)$. However we will simply refer to a representation as the vector space upon which the group acts, and refer to the morphism explicitly only when needed. As such, the expression $\rho(g)v$ will often simply be denoted $gv$. This trades clarity for convenience; we hope this doesn't lead to excessive confusion. Now that we have defined the objects of study, we should give the morphisms to see how they relate to one another.

\begin{definition}{}{}
  Let $\rho:G \to \operatorname{GL}(V)$ and $\pi:G \to \operatorname{GL}(W)$ be representations. A morphism $f: V \to W$ is a $G$-equivariant map of vector spaces (in older terminology, an intertwining map), i.e., a morphism of vector spaces $f:V \to W$ such that the diagram
  \begin{center}
    \begingroup\MathCollectFalse
  \begin{tikzcd}[alt={Equivariance of f: for every group element g, f followed by pi of g equals rho of g followed by f.}]
V \arrow[d, "\rho(g)"] \arrow[r, "f"] & W \arrow[d, "\pi(g)"] \\
V \arrow[r, "f"]                   & W
\end{tikzcd}
  \endgroup
  \end{center}
  commutes for all $g\in G$. In terms of elements, this means that $\pi(g) f(v) = f(\rho(g) v)$ for all $g \in G$, $v\in V$. An isomorphism of representations is an isomorphism of vector spaces whose inverse is also $G$-equivariant.
\end{definition}

Here is the first example of such a representation. Let $G \to \operatorname{GL}(V)$ be the morphism sending all of $G$ to the identity endomorphism. This representation is called the $n$-\emph{trivial} representation, where $n = \dim_\C V$. If $n=1$, then this representation is also called the \emph{trivial} representation.
More generally, let us consider a one-dimensional representation of our finite group $G$ (this means that we have a group homomorphism $\rho:G \to \C^\times$). Since $G$ is finite, every element has finite order, and so $\rho(g)^n =1$ for some $n$ depending on $g$. This immediately shows that all such representations land among roots of unity.

Another important representation is that of the \emph{regular representation}. To define what this representation is, we first need to define the vector space upon which it acts.

\begin{definition}{}{}
  Let $G$ be a finite group. The group algebra of $G$, $\C[G]$, is the $\C$-vector space with basis elements $g \in G$, and $\C$-bilinear multiplication given by \[(ag_1+bg_2)(cg_3+dg_4) = ac g_1 g_3 + adg_1g_4 +bcg_2g_3 + bd g_2 g_4,\] where the product $g_i g_j$ is computed in $G$.
\end{definition}

\noindent Since $G$ is finite, the group algebra is a finite dimensional vector space of dimension $|G|$. Moreover, any $g \in G$ acts by automorphisms on the left, as given any $x \in \C[G]$, it can be written as \[x = \sum_{g\in G} a_g g,\] where $g$ are regarded as formal basis elements. Then \[g' \cdot x = \sum_{g\in G} a_g g'\cdot g = \sum_{g\in G} a_g (g'g).\] By definition then, we define the regular representation of $G$ to be the representation (up to isomorphism) corresponding to the left multiplicative action on the group algebra $\C[G]$.

Note that by definition, the translates of $1$ in $\C[G]$ are a basis, that is, $\{g \cdot 1 \, | \, g \in G\}$ are a basis for the group algebra. More generally if $v \in V$ is a fixed vector such that $\{\rho_g(v)\}$ form a basis for $V$, then $V \cong \C[G]$. An isomorphism $f:\C[G] \to V$ can be given by simply setting $f(g) = \rho_g(v)$ and extending linearly. More generally, if $G$ acts on a set $A$, denote by $V_A$ the vector space spanned by elements of $A$. Define a representation $\rho:G \to \operatorname{GL}(V_A)$ by $\rho_g(e_a) = e_{ga}$, where $a\in A$ and $ga$ is the assumed action of $G$ on $A$. This is called the permutation action associated to $G$ and $A$. If $A=G$ and $G$ acts by left multiplication, then by definition $V_A \cong \C[G]$.

We would like to relate, in some sense, all representations of $G$ to the regular representation. We can do this in many ways, the perhaps most classical way is using characters, but we are more interested in the related theory of representations of algebras. Similar to that of groups, a representation of an algebra $A$ is an algebra homomorphism $A \to \operatorname{End}V$, where $V$ is some vector space. A morphism of representations is again a morphism of vector spaces commuting with the action. Indeed this gives $V$ the structure of an $A$ module. When $A = \C[G]$, we see that the image of any $g\in G$ is automatically invertible, and so one would suspect that these two notions are equivalent. The following proposition essentially confirms this.

\begin{proposition}{}{}
  Let $\operatorname{Rep}(G)$ be the category of finite dimensional representations of $G$ (where we may drop the assumption that $G$ is finite for now), and $\operatorname{Rep}^+(G)$ be the category of representations of $G$ of arbitrary dimension. Let $\C[G]$-Mod be the category of left $\C[G]$ modules. Then we have an equivalence of categories $\operatorname{Rep}^+(G) \cong \C[G]\text{-Mod}$.
\end{proposition}
\begin{proof}
  This is near tautological, but we will sketch it. Let $\rho:G \to \operatorname{GL}(V)$ be a representation of $G$. Then $V$ is a $\C$-vector space with an action of $G$, so define a $\C[G]$ action by $kg \cdot v =  k\rho(g)v$. This then obviously gives a $\C[G]$ module. Taking a morphism of representations by the identity to a morphism of $\C[G]$-modules is well-defined, as the equivariant condition simply says that the morphism is linear in the $G$-action.

  For the reverse, given a $\C[G]$-module, we in particular have that it is a $\C$-vector space (forgetting the $G$-action), and we can simply define the representation by the $G$-action afforded by the assumption. Since $G$ acts by automorphisms, we are done. The same process as the other direction applies for the morphisms, and we leave it to the reader to show that the composition in both directions is (naturally isomorphic to) the identity.
\end{proof}

In particular for a vector space $V$, there is an isomorphism \[\hom_{\text{Alg}_\C}(\C[G], \operatorname{End}_\C(V)) \cong   \hom_{\text{Grp}}(G,\operatorname{GL}(V)),\] as a linear map is determined by what it does on a basis, and so a representation of a group $G$ is just a representation of the algebra $\C[G]$.
Hence we can discuss representations of groups purely in terms of algebra-theoretic concepts.

As an aside, we can relate representations to a special case of a more general concept, namely that of an equivariant module. For a ring $R$ and an $R$-module $M$, both with a $G$ action, an equivariant module is a module where the multiplication map $R \otimes M \to M$ is equivariant. On elements, this simply means $g(rm) = g(r) g(m)$. Note the special case of $R = \C$ and the action on $\C$ is trivial, we simply get a representation of $G$ on a $\C$-vector space (equivalently, a $\C[G]$ module).
Let us formally denote the definition.

\begin{definition}{}{EqModule}
  Let $G$ be a group acting on a ring $R$. Then a $G$-equivariant $R$-module $M$ is an $R$-module that has an action by $G$, such that the multiplication map $R \otimes M \to M$ is $G$-equivariant: $g(rm) = g(r) g(m)$ for all $r \in R$, $m\in M$, and $g\in G$. A morphism of such modules is a $G$-equivariant morphism of $R$ modules.
\end{definition}

The category of such equivariant modules will be denoted $R\text{-Mod}_G$. In the scenario where $R$ is a $\C$ algebra, we can go further, indeed we can construct a new ring $R\#[G]$, called the skew group ring, as follows. Consider the vector space $R \otimes_\C \C[G]$, with the following product: \[(r' \otimes g') (r \otimes g) = r'g'(r) \otimes g'g.\] This is a noncommutative unital ring, with unity $1\otimes 1$. Then we have the following claim:

\begin{proposition}{}{EqModsAndRngs}
  There is an equivalence $R\text{-Mod}_G \cong R\#[G]\text{-Mod}$.
\end{proposition}
\begin{proof}
  Let $M$ be a $G$-equivariant $R$ module. Now we give $M$ the structure of a $R\#[G]$ module as follows: $(r \otimes g)m = rg(m)$. We check the properties:
  $$\begin{aligned}
  (r'\otimes g')((r\otimes g)m)
  &= (r'\otimes g')(r g(m)) = r' g'(rg(m))\\
  &= r'g'(r)g'g(m)
   = ((r'\otimes g')(r\otimes g))m.
  \end{aligned}$$
  Here we have used that $M$ has the compatibility between $G$ and $R$ actions, and $(1\otimes 1)m = 1\cdot 1(m) = m$, by the definition of an action. Now for morphisms, we check that \[f((r\otimes g)m) = f(rg(m)) = rg(f(m)) =  (r\otimes g) f(m)\] as we have assumed that $f$ is $R$ and $G$ linear.

  This gives a functor from $R\text{-Mod}_G$ to $R\#[G]\text{-Mod}$. It is easy to see that this functor is essentially surjective, as any $R\#[G]$-module has a natural $R$-module structure and $\C[G]$-module structure given by restriction, namely the $R$ action by $rm = (r \otimes 1)m$ and the $\C[G]$ action by $gm = (1\otimes g)m$.
  Now we need to check that this is a $G$-equivariant $R$-module, and for this, we note that $(r\otimes 1)(1\otimes g) = r\otimes g$ in $R\#[G]$. Now \[g(rm) = (1\otimes g) ((r\otimes 1)m) = (g(r) \otimes g) m = g(r) (gm).\] So this functor is essentially surjective. To see that it is fully faithful, reverse the argument for the functor above to see that any morphism of $R\#[G]$ modules gives a morphism of $G$-equivariant $R$ modules.
\end{proof}

Equivariant modules then should be seen as a generalization of representation theory, in some sense they are ``nonlinear" representations of $G$. We will discuss skew group modules in much more detail when we reach the equivariant derived category of the affine plane.

Now that we have thoroughly discussed the fundamental objects at hand, it is time to start discussing how to work with them. Given a group $G$, a common question is to ask what all of its representations are. This seems at first like a naive question, as certainly there are many ways upon which a group acts on a vector space, but the incredibly surprising fact is that they can all be decomposed into a few fundamental pieces, called simple representations. The notion of simple has not yet been defined, so let us do that now.

\begin{definition}{}{}
  Let $\rho:\C[G] \to \operatorname{End}(V)$ be a representation. Viewing $V$ as a $\C[G]$ module, a subrepresentation is a $\C[G]$ submodule of $V$. $V$ is said to be a simple representation if it is simple as a $\C[G]$ module.
\end{definition}

Here is one example: Let $\C[G]$ be the regular representation, and consider the subspace spanned by the vector $\sum_{g\in G}g$. Then clearly this one-dimensional subspace is invariant under the action of $G$, and is isomorphic to the trivial representation. More generally, given any representation $V$, take any collection of vectors, and consider the span of those vectors and all their translates $\rho_g(v)$. This is clearly a subrepresentation of $V$. 
Typically, simple representations do not arise naturally in practice, but in many cases a representation of an algebra or group can be broken down into simple pieces, namely as a direct sum. This is the notion of semisimplicity. 

\begin{definition}{}{}
  Let $\rho: A \to \operatorname{End}_\C(V)$ be a representation of an algebra $A$. We say that $\rho$ is semisimple if \[V \cong \bigoplus_{i \in I} S_i,\] where $S_i \subset V$ are simple representations of $A$. An algebra $A$ is called semisimple if all representations $\rho:A \to \operatorname{End}_\C(V)$ are semisimple.
\end{definition}

For a semisimple representation, no matter how complicated the action may be, it can be written (in an essentially unique way) as a direct sum of representations which are ``building blocks'' for all others. Of course the reader may raise their eyebrows at this, simply because a definition without any examples is worthless (one can define many remarkable properties about the zero ring or empty set for example). But nevertheless the notion of semisimplicity is abundant in math. We will see later that the group algebra of a finite group is semisimple, giving at least one nontrivial example.

An important application of the concept of semisimplicity is a fundamental lemma in representation theory, whose usefulness should not be underestimated due to the simplicity of the proof.

\begin{lemma}{Schur's Lemma}{}
  Let $V$ and $W$ be simple representations of $\C[G]$, and let $\phi:V\to W$ be a morphism of representations. Then $\phi$ is either zero or an isomorphism. In particular, if $V=W$, then $\hom_{\C[G]\text{-Mod}}(V,V)\cong\C$.
\end{lemma}
\begin{proof}
  Both the kernel and image of $\phi$ are subrepresentations. If $\phi$ is nonzero, simplicity therefore gives $\ker\phi=0$ and $\operatorname{im}\phi=W$, so $\phi$ is an isomorphism.

  Now suppose $V=W$. A simple $\C[G]$-module is generated by any nonzero vector, so it is a quotient of the finite-dimensional regular representation and is itself finite-dimensional. Since $\C$ is algebraically closed, $\phi$ has an eigenvalue $\lambda$. Then $\phi-\lambda I$ is $G$-equivariant and has nonzero kernel, so it is not an isomorphism. By the first part, $\phi-\lambda I=0$, and hence $\phi=\lambda I$. Conversely, every scalar gives a $G$-equivariant endomorphism, so $\hom_{\C[G]}(V,V)\cong\C$.
\end{proof}

As an example of the utility of this result, we can give the dimensions of all simple representations of finite abelian groups. Indeed if $\rho : \C[G] \to \operatorname{End} V$ is a simple representation of a finite abelian group $G$, then each endomorphism (isomorphism) $\rho_g$ is a $G$-equivariant map $V \to V$, as $\rho(g)\rho(h)=\rho(h)\rho(g)$ for all $g,h\in G$. Since this morphism is not zero, it must be a scalar multiple of the identity, which shows that $\rho_g = \lambda I$ for some $\lambda \in \C^\times$. This argument of course applies to any $g \in G$, and so $\C[G]$ must act by scalars.
Since $V$ was simple, this gives that $V$ is one-dimensional\footnote{We note that Schur's lemma here isn't strictly necessary. There are several introductory proofs.}. 

Now let us turn back to our original goal in this section, relating the simple representations of $G$ to the group algebra $\C[G]$. In fact, more is true. In a precise sense all simple representations appear in the group algebra.
As such let $A$ be an algebra over $\C$. Then we define the regular representation of $A$ to be the homomorphism $A \to \operatorname{End}_\C(A)$, taking an element $a$ to the operator which multiplies by $a$ on the left. Note that if we take $A = \C[G]$, this is the same regular representation we had defined earlier.

\begin{lemma}{}{}
  For a module $M$, being a direct sum of simple submodules is equivalent to every submodule being a direct summand. Moreover, every submodule and every quotient of a semisimple module is semisimple \cite{Lam-NCRings}.
\end{lemma}
\begin{proof}
  The equivalence is the standard complement characterization of semisimple modules. For the hereditary assertion, if $M$ is semisimple and $N\subseteq M$, then every submodule $L\subseteq N$ is a direct summand of $M$; writing $M=L\oplus K$ gives $N=L\oplus(K\cap N)$, so $N$ is semisimple. If $M=N\oplus K$, then $M/N\cong K$ is a submodule of $M$ and is therefore semisimple.
\end{proof}

\begin{proposition}{}{}
  $A$ is semisimple if and only if its regular representation is semisimple.
\end{proposition}

\begin{proof}
  If $A$ is semisimple, then its regular representation is semisimple by definition. Conversely, suppose that the regular representation is semisimple, and let $V$ be any representation of $A$. Choose generators $\{v_i\}_{i\in I}$ of $V$ and define the surjection
  \[\beta:A^{\oplus I}\longrightarrow V,\qquad (a_i)_{i\in I}\longmapsto\sum_{i\in I}\rho(a_i)v_i.\]
  Since $A^{\oplus I}$ is a direct sum of copies of the regular representation, it is semisimple. By the previous lemma, its quotient by $\ker\beta$ is also semisimple. Thus, for a new index set $J$ and simple modules $S_j$,
  \[V\cong A^{\oplus I}/\ker\beta\cong\bigoplus_{j\in J}S_j.\]
  Hence every representation of $A$ is semisimple.
\end{proof}

\begin{proposition}{}{}
  Let $A$ be a finite-dimensional $\C$-algebra, and let $S_1,\ldots,S_r$ be representatives of the isomorphism classes of simple left $A$-modules. Put $n_i=\dim_\C S_i$. Then the following are equivalent:
  \begin{enumerate}
    \item $A$ is semisimple;
    \item $\sum_{i=1}^r n_i^2 = \dim_\C A$; and
    \item $A \cong \bigoplus_{i=1}^r M_{n_i}(\C)$.
  \end{enumerate}
\end{proposition}
\begin{proof}
  Each $S_i$ is a quotient of $A$ as a left module and is therefore finite-dimensional. If $\phi\in\operatorname{End}_A(S_i)$ and $\lambda$ is an eigenvalue of $\phi$, then $\phi-\lambda I$ is an $A$-module endomorphism with nonzero kernel. Simplicity forces $\phi-\lambda I=0$, so $\operatorname{End}_A(S_i)=\C$. Consider the algebra homomorphism
  $$\rho=(\rho_i):A\longrightarrow B:=\prod_{i=1}^r\operatorname{End}_\C(S_i)
  =\bigoplus_{i=1}^r\operatorname{End}_\C(S_i).$$
  We first show that this map is surjective. Give $B$ the structure of a left $A$-module via $a\cdot(T_1,...,T_r):=(\rho_1(a)T_1,...,\rho_r(a)T_r)$. Fixing a basis $v_{i,1},...,v_{i,n_i}$ of each $S_i$, the evaluation map
  \[\operatorname{End}_\C(S_i)\xrightarrow{\;\sim\;} S_i^{\oplus n_i},\qquad T_i\longmapsto \bigl(T_i(v_{i,1}),...,T_i(v_{i,n_i})\bigr),\]
  is an isomorphism of left $A$-modules because $(\rho_i(a)T_i)(v_{i,j})=a\cdot T_i(v_{i,j})$. Hence $B\cong\bigoplus_{i=1}^r S_i^{\oplus n_i}$ is a semisimple left $A$-module.

  Next, for each $R=(R_1,...,R_r)\in B$, right multiplication $\mu_R:B\to B$ defined by $\mu_R(T_1,...,T_r):=(T_1R_1,...,T_rR_r)$ belongs to $\operatorname{End}_A(B)$, since $\rho_i(a)(T_iR_i)=(\rho_i(a)T_i)R_i$. The linear map $B\to\operatorname{End}_A(B)$, $R\mapsto\mu_R$, is injective because $\mu_R(1_B)=R$, where $1_B=(\operatorname{id}_{S_1},\ldots,\operatorname{id}_{S_r})$. On the other hand, since $\operatorname{Hom}_A(S_i,S_j)=0$ for $i\neq j$ and $\operatorname{End}_A(S_i)=\C$, we have
  \[\dim_\C\operatorname{End}_A(B)=\dim_\C\operatorname{End}_A\!\left(\bigoplus_{i=1}^r S_i^{\oplus n_i}\right)=\sum_{i=1}^r n_i^2=\dim_\C B.\]
  Thus $R\mapsto\mu_R$ is an isomorphism, so every $\pi\in\operatorname{End}_A(B)$ has the form $\pi=\mu_R$ for some $R\in B$.

  Now $\rho(A)$ is a left $A$-submodule of $B$ (as $a\cdot\rho(x)=\rho(ax)$). Because $B$ is semisimple, we may write $B=\rho(A)\oplus C$ for some left $A$-submodule $C\subseteq B$. Let $\pi\in\operatorname{End}_A(B)$ be the projection onto $C$ along $\rho(A)$, and write $\pi=\mu_R$. Since $1_B=\rho(1_A)\in\rho(A)=\ker\pi$, we obtain
  \[0=\pi(1_B)=\mu_R(1_B)=1_B\cdot R=R,\]
  so $\pi=0$, $C=0$, and $\rho(A)=B$. Thus $\rho$ is surjective.

  Now we prove the theorem. Assume first that $A$ is semisimple. If $a\in\ker\rho$, then $a$ kills every simple left $A$-module. Since the regular module is a direct sum of simple modules, $aA=0$, and hence $a=a\cdot1=0$. Thus $\rho$ is an isomorphism $A\cong B$, proving (3); comparing dimensions gives (2).

  Conversely, (3) implies that the regular representation of $A$ is semisimple, because the regular module of $M_{n_i}(\C)$ is a direct sum of copies of its simple column module. By the preceding proposition, this proves (1). Finally, surjectivity of $\rho$ always gives $\sum_i n_i^2\leq\dim_\C A$. If (2) holds, equality of dimensions makes the surjection $\rho$ an isomorphism, so (2) implies (3), and hence (1).
\end{proof}

If $A$ is semisimple, every simple representation of $A$, up to isomorphism, occurs among the simple summands of the regular representation. We however are interested in the case of the group algebra, and the first nontrivial result in representation theory is the following.

\begin{theorem}{Maschke's Theorem}{}
  If $G$ is finite, then $\C[G]$ is semisimple.
\end{theorem}
\begin{proof}
  We use the standard averaging argument. By the proposition on the regular representation, it is enough to show that $V=\C[G]$ is semisimple. By the complement lemma, it suffices in turn to show that every subrepresentation $W\subseteq V$ is a direct summand.

  Since $V$ is finite-dimensional, choose a $\C$-linear projection $p:V\to W$, so $p|_W=I$ and the image of $p$ is $W$. Define
  \[\bar p = \frac{1}{|G|} \sum_{g\in G} \rho_g p \rho_g^{-1}.\]
  Because $W$ is $G$-stable, the image of $\bar p$ lies in $W$, and $\bar p|_W=I$. For every $h\in G$, reindexing the sum gives
  $$\rho_h\bar p\rho_h^{-1}
  =\frac1{|G|}\sum_{g\in G}\rho_{hg}p\rho_{hg}^{-1}=\bar p,$$
  so $\bar p$ is $G$-equivariant and $\bar W=\ker\bar p$ is a subrepresentation. It follows that $V=W\oplus\bar W$ as a representation. Every subrepresentation of the regular representation is therefore a direct summand, which proves that $\C[G]$ is semisimple.
\end{proof}

\noindent A near trivial corollary to this is what our original goal was.
\begin{corollary}{}{}
  Let $G$ be a finite group. Then $\C[G] \cong \oplus_i \operatorname{End}_\C(V_i)$ where the sum runs over all simple representations of $\C[G]$.
\end{corollary}

Strictly speaking, the latter ring in the above corollary should initially be written as a direct product rather than a direct sum. Since $\C[G]$ is finite-dimensional, however, there are only finitely many simple representations up to isomorphism, so the product is finite and the two coincide. To get a better grip on the precise number, we need characters.

\begin{definition}{}{}
  If $\rho: \C[G] \to \operatorname{End}V$ is a finite dimensional representation of $G$, then we define the character of $V$, $\chi_V:G \to \C$, to be the function $\chi_V (g) = \operatorname{Tr}(\rho(g))$.
\end{definition}

It is a classical fact (which can be found in any elementary textbook on the subject) that the characters of simple representations of a group $G$ form a basis in the vector space of $\C$-valued \emph{class functions} on $G$. A class function is a function which is invariant on all conjugacy classes in $G$. Hence we see that there are as many simple representations as there are conjugacy classes.
Take as before the example of a finite abelian group $G$. Then there are exactly $|G|$ distinct conjugacy classes, and every simple is one dimensional. Hence $\C[G]\cong\bigoplus_{i=1}^{|G|}\C$.

\subsubsection{Changing the Group}

We also have a handful of functors which allow us to change the group we are interested in, namely restriction and induction. These will be of import later when we discuss equivariant sheaves and their corresponding derived category. If $H <G$ is a subgroup, and $\rho:G \to \operatorname{GL}(V)$ is a representation of $G$, then there is an obvious restriction functor $\res{G}{H}$, which produces the representation of $H$: $\rho \circ i:H \to \operatorname{GL}(V)$, where $i:H \to G$ is the inclusion. Clearly this functor is exact, and satisfies an obvious transitivity relation. Further, $\res{G}{\mathbbm{1}}$ is the forgetful functor, and $\res{G}{G}$ is the identity.

There is an opposite process to this, namely how to take a representation of $H$ and produce a representation of $G$. This is called the induction functor $\ind{H}{G}$. To define this, let $\rho:H \to \operatorname{GL}(W)$ be a representation of $H$. Then let $G/H$ be the space of left cosets of $H$, and choose some transversal (i.e. a choice of representatives for each coset) $\{g_\sigma\}_{\sigma \in G/H}$. It follows that for any $g \in G$, we can write $g = g_\sigma h$ for some unique $h \in H$ and unique coset $\sigma$. Then we define \[\ind{H}{G}(W) = \bigoplus_{\sigma \in G/H} g_\sigma \otimes W,\]
where $g_\sigma \otimes W = \{ g_\sigma \otimes w \, | \, w \in W\}$.
To check that this indeed inherits the structure of a representation of $G$, we need to check a few things. Recall that the coset space $G/H$ is a transitive $G$-set, where $G$ acts by permuting the cosets by left multiplication. Then given any $w \in \ind{H}{G}(W)$, we can decompose this into $w=\sum_\sigma g_\sigma\otimes w_\sigma$, and define $g w = \sum_\sigma g(g_\sigma \otimes w_\sigma)$ linearly. It remains to define the product $g(g_\sigma \otimes w)$. Since $gg_\sigma \in G$, we can write $gg_\sigma = g_\tau h$ for a unique coset $\tau$ and element $h\in H$,
so define $g(g_\sigma \otimes w) = g_\tau \otimes h w$, and since $H$ already acts on $W$, this product is defined. We are essentially specifying that $g$ acts by permutations on the cosets. Checking that $g'(gw) = (g'g)w$ is left to the reader.

We have one lingering fact to check, namely that the definition does not depend on the choice of representatives for the cosets. Let $\{a_\sigma\}$ and $\{b_\sigma\}$ be two transversals. Since $a_\sigma H=b_\sigma H$, we have
\[h_\sigma:=b_\sigma^{-1}a_\sigma\in H,\qquad a_\sigma=b_\sigma h_\sigma.\]
If $V_a$ and $V_b$ denote the two direct-sum models, define a linear isomorphism $\Phi:V_a\to V_b$ by
\[\Phi(a_\sigma\otimes w)=b_\sigma\otimes h_\sigma w.\]
To check equivariance, for $g\in G$ write $ga_\sigma=a_\tau h$ and $gb_\sigma=b_\tau k$ with $h,k\in H$; the index $\tau$ is the same because $a_\sigma$ and $b_\sigma$ represent the same coset. The relation $a_\sigma=b_\sigma h_\sigma$ then gives $kh_\sigma=h_\tau h$. Consequently,
$$\Phi(g(a_\sigma\otimes w))
=b_\tau\otimes h_\tau hw
=b_\tau\otimes kh_\sigma w
=g\Phi(a_\sigma\otimes w),$$
so the two models are isomorphic as representations of $G$.

There is another construction of the induced representation from the perspective of the group algebra. A representation of $H$ on $W$ makes $W$ a $\C[H]$-module, and $\C[G]$ is a $(\C[G],\C[H])$-bimodule. We may therefore define
\[\ind{H}{G}(W)=\C[G]\otimes_{\C[H]}W.\]
To compare this with the direct-sum model, it suffices to consider basis tensors $g\otimes w$, since a general element is a sum of scalar multiples of these. After choosing a transversal, write $g=g_\sigma h$ with $h\in H$. Then
\[g\otimes w=g_\sigma h\otimes w=g_\sigma\otimes hw,\]
which gives exactly the direct-sum decomposition and the $G$-action defined above. Thus the two constructions are naturally isomorphic as representations of $G$.

\begin{theorem}{Frobenius Reciprocity}{}
  $\ind{H}{G}$ is a left adjoint functor to $\res{G}{H}$. That is, \[\hom_{\C[G]}(\ind{H}{G}(V),W) \cong \hom_{\C[H]}(V,\res{G}{H}(W)).\]
\end{theorem}
\begin{proof}
  By definition and Hom-$\otimes$ adjunction, we see that \[\hom_{\C[G]}(\ind{H}{G}(V),W) \cong \hom_{\C[H]}(V,\hom_{\C[G]}(\C[G],W)).\] Now since $\C[G]$ has a $(\C[G],\C[H])$ bimodule structure, we can define a left $\C[H]$ action on $\hom_{\C[G]}(\C[G],W)$ via $af(b) = f(ba)$. Since $af(1) = f(a)$, one can check that the morphism $f\mapsto f(1)$ is an isomorphism between $\res{G}{H}(W)$ and $\hom_{\C[G]}(\C[G],W)$.
\end{proof}

\noindent We will see this again when we discuss equivariant sheaves.

\section{Kleinian Singularities and Resolutions of Surfaces}

This section and the next form the bulk of these notes. Here we aim to explain many of the geometric features of the quotient $\C^2/G$, mainly through a resolution of singularities. We first give the reader a brief reminder on blow-ups of varieties and resolutions in general before moving on to explain a construction of the resolution which will be important for us later on, the $G$-Hilbert scheme of points. Indeed, Mukai's original idea was to use a ``universal sheaf'' on an abelian variety (called the Poincar\'e sheaf) to induce an equivalence of derived categories, and here the idea is similar: the key step is to realize the resolution as a ``moduli space'' of certain $G$-equivariant modules. Our main goal in this section is to discuss this moduli space in detail.

Let $X$ be a variety. For many reasons, one may wish to find a way of removing the singularities without damaging the geometry of the smooth locus. One reason might be to study the singularities themselves, as one obvious classification of singularities is how hard they are to get rid of. As such, a resolution of singularities is a pair $(\tilde X, \pi)$, with $\tilde X$ a nonsingular variety and $\pi$ a proper birational morphism which is an isomorphism on the regular points of $X$. The set-theoretic pre-image of the singular points of $X$ is called the exceptional locus. This resolution is called minimal if for any other resolution of singularities $Y \to X$, this map factors through a map $Y \to \tilde X$. A priori, it is not obvious that such a resolution exists; if it does, finding one may be highly nontrivial. In the case of surfaces, however, which is what we are dealing with, there are several positive results. It is important to separate the general existence theorem from the minimal-resolution statement for complex surfaces.

\begin{theorem}{\cite{LipmanDesingularization}}{LipmanDesingularization}
  Let $X$ be an excellent, reduced, Noetherian two-dimensional scheme. Then $X$ admits a resolution of singularities, obtained by a finite sequence of normalizations and blow-ups.
\end{theorem}

\begin{theorem}{}{}
  Let $X$ be a normal complex surface. A minimal resolution exists and is unique up to isomorphism over $X$. A resolution $\tilde X\to X$ is minimal precisely when its exceptional locus contains no smooth rational curve of self-intersection $-1$.
\end{theorem}

\noindent This gives us some hope. Lipman's result gives a method to find a resolution, while Castelnuovo's contraction criterion gives a method to test whether a surface resolution is minimal. Hardly something to sneeze at.

The important step for us in \ref{theorem:LipmanDesingularization} is the blow-up. Recall that if $X = \spec A$ is an affine scheme, a closed subscheme $Z$ defines an ideal $I \subset A$. We construct the \emph{blow-up along $Z$} as
\[B_Z(X)=\proj\left(\bigoplus_{m\geq 0}I^m\right),\]
where $I^0=A$ (this graded algebra is often called the \emph{Rees algebra}). The blow-up has a natural morphism $\pi:B_Z(X)\to X$, induced by $A\to A\oplus I\oplus I^2\oplus\cdots$, and so is naturally an $X$-scheme. This morphism is proper and is an isomorphism over $X\setminus Z$ \cite{Hartshorne-AG}. When $X$ is integral and $Z$ contains no irreducible component of $X$, it is also birational. Thus, in the integral-surface examples below, where the center is proper and contains the singular locus, smoothness of $B_Z(X)$ gives a resolution. If the blow-up is not smooth, we may need to repeat the process.

The scheme-theoretic inverse image of $Z$ is cut out not by the pullback $\pi^*I$, but by the image of $\pi^* I\to\O_{B_Z(X)}$, namely the inverse-image ideal $I\O_{B_Z(X)}$ (here we are conflating ideals of $A$ and ideal sheaves on $X$). It is a Cartier divisor $E_Z$, which we call the \emph{exceptional divisor} and
\[I\O_{B_Z(X)}=\O_{B_Z(X)}(1)=\O_{B_Z(X)}(-E_Z),\qquad \O_{B_Z(X)}(E_Z)=\O_{B_Z(X)}(-1).\]
The divisor $E_Z$ retains its multiplicities; its reduced support $(E_Z)_{\mathrm{red}}$ is the reduced exceptional locus.

Computing the blow-up can be hard, but if we stick to blowing up at a smooth subscheme, we get a good characterization of the Rees algebra. If $I=(g_1,\ldots,g_n)$ is generated by a regular sequence, then $\bigoplus_{m\geq 0}I^m\cong A[a_1,\ldots,a_n]/\tilde I$, where $\tilde I$ is generated by the $2\times2$ minors of
\[\begin{pmatrix}g_1&\cdots&g_n\\a_1&\cdots&a_n\end{pmatrix}.\]
This is illustrated in the following example.

\begin{example}{}{}
Consider the blow-up of $\mathbb A^n=\spec k[x_1,\ldots,x_n]$ at the origin, defined by $I=(x_1,\ldots,x_n)$. If $S=\bigoplus_{m\geq0}I^m$, the blow-up is $\proj S$. Set $A=k[x_1,\ldots,x_n]$, and consider the map of graded rings\footnotemark\ $A[a_1,\ldots,a_n]\to S$ sending $a_i\mapsto x_i\in I$. The kernel is generated by $x_ia_j-x_ja_i$ for $i,j=1,\ldots,n$. Projection gives $\pi:\proj S\to\mathbb A^n$.

Now consider $\pi^{-1}(0)$. In the chart where $a_i=1$, the relations are $x_j=a_jx_i$, and hence the inverse-image ideal is $(x_i)$, which is principal.
\end{example}
\footnotetext{This realizes the blow-up as a subset of $\mathbb P^{n-1}\times\mathbb A^n$.}

So then the reader may ask, if blowing up at smooth points is easier, how do we tackle the singular cases? This is the notion of embedded resolution. While a given variety $X$ may be singular at some point $x\in X$, it may happen that $X$ lives inside a larger ambient space, where $x$ (regarded as a point in the ambient space) is a smooth point. The idea is then to blow up this larger space at $x$, and see what happens to $X$ under this birational map. This is called the strict transform of $X$, and the following proposition guarantees its existence.
\begin{proposition}{\cite{Hartshorne-AG}}{}
  Let $f:Z \to X$ be a closed immersion and $\mathcal{I}$ be a sheaf of ideals on $X$, and $\mathcal{J} = f^{-1} \mathcal{I} \O_Z$ the inverse image ideal sheaf on $Z$. Let $\tilde X$ be the blow-up of $X$ along $\mathcal{I}$ and $\tilde Z$ be the blow-up of $Z$ along $\mathcal{J}$. Then there is a unique map $\tilde f$, which is a closed immersion, making the diagram commute:
  \begin{center}
    \begin{tikzcd}[alt={Commutative blow-up square: the strict transform Z tilde maps to X tilde by f tilde and down to Z by pi sub Z; X tilde maps down to X by pi sub X; and Z maps to X by the closed immersion f.}]
\tilde Z \arrow[d, "\pi_Z"] \arrow[r, "\tilde f"] & \tilde X \arrow[d, "\pi_X"] \\
Z \arrow[r, "f"] & X
\end{tikzcd}
  \end{center}
\end{proposition}

\noindent This is of particular interest to us, as in our context $Z$ will be our singular surface $\C^2/G$, and $X=\mathbb A^3$. In this case we call $\tilde Z$ the strict transform of $Z$ in $\tilde X$. To illustrate this, consider $G=\Z/n\Z$ below.

\begin{example}{}{}
Consider the surface $X = \bbC^2/G$ as a subset of $\bbA^3$, where $G = \bbZ/n\bbZ$. We have seen before that this has defining equation
\[
  xy - z^n = 0 \qquad (n \ge 2).
\]
The Jacobian of $xy - z^n$ vanishes only at the origin, so $X$ has a unique isolated singularity there. Now let $\pi \colon \tilde \bbA^3 \to \bbA^3$ be the blow-up of $\mathbb{A}^3$ at the origin:
\[
  \pi \colon \proj \frac{\C[x,y,z][a,b,c]}{(xb-ya,\, xc-za,\, yc-zb)} \longrightarrow \bbA^3,
\]
where $x,y,z$ have degree $0$ and $a,b,c$ have degree $1$. Its exceptional divisor is $E = \pi^{-1}(0) \simeq \P^2_{[a:b:c]}$. To find the strict transform $\tilde X$ of $X$, we compute in the three standard affine charts of $\tilde \bbA^3$:
\begin{enumerate}
  \item In the chart $a=1$, the blow-up is
  \[
    \spec\frac{\C[x,y,z][b,c]}{(xb-y,\, xc-z)} = \spec\C[x,b,c],
  \]
  with $y=bx$, $z=cx$, and $E$ defined locally by $x=0$. Substituting into $xy - z^n$ gives
  \[
    x(bx) - (cx)^n = x^2(b - c^n x^{n-2}).
  \]
  Thus the strict transform $\tilde X$ is defined by $b - c^n x^{n-2} = 0$. Since its partial derivative with respect to $b$ is $1$, $\tilde X$ is smooth everywhere in this chart. Setting $x=0$, its intersection with $E$ is given by $b = c^2$ when $n=2$, and by $b = 0$ when $n \ge 3$.

  \item In the chart $b=1$, we have $\spec\C[a,y,c]$ with $x=ay$, $z=cy$, and $E$ defined by $y=0$. The total transform is $y^2(a - c^n y^{n-2}) = 0$, so the strict transform is $a - c^n y^{n-2} = 0$. By symmetry with the first chart, $\tilde X$ is smooth here, and $\tilde X \cap E$ is given by $a = c^2$ when $n=2$, and by $a = 0$ when $n \ge 3$.

  \item In the chart $c=1$, we have $\spec\C[a,b,z]$ with $x=az$, $y=bz$, and $E$ defined by $z=0$. The total transform is $z^2(ab - z^{n-2}) = 0$, so the strict transform is $ab - z^{n-2} = 0$, and $\tilde X \cap E$ is given by $ab = 1$ when $n=2$, and by $ab = 0$ when $n \ge 3$.
\end{enumerate}

In every chart, the local equation of $E$ factors out of the total transform to the second power, so as divisors on $\tilde \bbA^3$ we have $\pi^*X = \tilde X + 2E$. As $\tilde X$ is already smooth in the charts $a=1$ and $b=1$, any remaining singularities must lie in the chart $c=1$, where $\tilde X$ is cut out by $ab - z^{n-2} = 0$:
\begin{itemize}
  \item For $n=2$, the equation is $ab - 1 = 0$, which is smooth everywhere and does not pass through the chart origin. Globally in $E \simeq \P^2_{[a:b:c]}$, the exceptional locus $\tilde X \cap E$ is the single smooth, reduced conic $ab - c^2 = 0$. The resolution terminates in one step.
  \item For $n=3$, the equation is $ab - z = 0$, whose Jacobian never vanishes, so $\tilde X$ is smooth. Globally in $E$, the exceptional locus $\tilde X \cap E$ is defined by $ab = 0$, consisting of two smooth lines meeting transversely at the chart origin. Again, the resolution terminates.
  \item For $n \ge 4$, the Jacobian of $ab - z^{n-2}$ vanishes only at the chart origin, which is a residual $A_{n-3}$ singularity. The two exceptional lines $a=0$ and $b=0$ in $E$ both pass through this singular point.
\end{itemize}

When $n \ge 4$, we repeat the same blow-up at the origin of the $c=1$ chart. Each blow-up lowers the exponent $n$ by $2$, separates the two exceptional lines from the previous stage, and introduces new exceptional components between them. Letting $N(n)$ denote the total number of irreducible exceptional curves in the final resolution $f \colon Y \to X$, we have $N(2) = 1$, $N(3) = 2$, and $N(n) = 2 + N(n-2)$ for $n \ge 4$. By induction, the process terminates with $N(n) = n-1$ irreducible exceptional curves, forming a chain corresponding to the $A_{n-1}$ Dynkin diagram.

Finally, we check that this resolution is minimal. At each ambient blow-up $\pi \colon \tilde \bbA^3 \to \bbA^3$ of a smooth $3$-fold at a point, the canonical divisor satisfies $K_{\tilde \bbA^3} = \pi^*K_{\bbA^3} + 2E$, while the strict transform satisfies $\tilde X = \pi^*X - 2E$. By adjunction, the $2E$ terms cancel, giving
\[
  K_{\tilde X} = (K_{\tilde \bbA^3} + \tilde X)\big|_{\tilde X} = \pi^*(K_{\bbA^3} + X)\big|_{\tilde X} = \pi^*K_X
\]
(if $\tilde X$ is still singular, this makes sense as a reflexive canonical class - see below). Composing all blow-ups, the final resolution $f \colon Y \to X$ is \emph{crepant}: $K_Y = f^*K_X$. For every irreducible exceptional curve $C \subset Y$, the projection formula yields $K_Y \cdot C = 0$. Combining this with negative definiteness and adjunction via Lemma \ref{lemma:MinusTwoCurves} below gives $C \simeq \P^1$ and $C^2 = -2$. Since $Y$ contains no exceptional $(-1)$-curves, Castelnuovo's criterion implies that $f \colon Y \to X$ is the \emph{minimal} resolution.
\end{example}

\subsection{Hilbert Schemes}

Now we will pause the discussion of birational geometry to discuss the Hilbert scheme of points. This is a fundamental object in algebraic geometry for many reasons, and in our case forms a very interesting example of a resolution of singularities.

The Hilbert scheme of points is a scheme which parametrizes collections of points with multiplicities via a universal property. For a quasi-projective variety $X$ over $\C$, its functor is
$$\operatorname{Hilb}_X^n(B)=\left\{\begin{array}{@{}c@{}}
\text{closed subschemes $\mathcal Z\subset X\times B$, proper and flat over $B$,}\\
\text{whose fibers $\mathcal Z_b$ are zero-dimensional of length $n$}
\end{array}\right\}.$$
For any family $p:\mathcal Z\to B$, flatness and the length condition imply that $p_*\O_{\mathcal Z}$ is locally free of rank $n$ on $B$. On a reduced base, flatness is equivalent to constancy of the fiberwise Hilbert polynomial in the usual finite-family setting \cite{Hartshorne-AG}.

\begin{theorem}{Grothendieck}{}
  If $X$ is quasi-projective of finite type over $\C$, then $\operatorname{Hilb}_X^n$ is represented by a quasi-projective scheme $\hilb^nX$. If $X$ is projective, then $\hilb^nX$ is projective.
\end{theorem}

Representability means that $B$-points of $\hilb^nX$ are in bijection with families in $\hilb^n_X(B)$. In particular, $\hilb^nX(\C)=\hom(\spec\C,\hilb^nX)$ is in bijection with zero-dimensional closed subschemes $Z\subset X$ of length $n$, where length means that of $\Gamma(Z,\O_Z)$. The functor has a universal object $\mathcal Z_n\in\hilb^n_X(\hilb^nX)$: every family is its pullback. Thus $p:Z\subset X\times B\to B$ corresponds to a unique $f:B\to\hilb^nX$, as in the diagram:

\begin{center}
  \begin{tikzcd}[alt={Universal-family pullback square: the family Z inside X times B projects to B and pulls back along f from the universal family Z sub n; the universal family projects to Hilb n of X, and B maps to that Hilbert scheme by f.}]
Z \subset X  \times B \arrow[r, "f"] \arrow[d, "p"] & \mathcal{Z}_n \arrow[d, "\pi"] \\
B \arrow[r, "f"] & \operatorname{Hilb}^n X
\end{tikzcd}
\end{center}

\noindent Then there is a unique morphism $f^*:Z\to\mathcal Z_n$ making the diagram commute, and $Z\cong\mathcal Z_n\times_{\hilb^nX}B$. This universal object plays an essential role in the proof of the derived McKay correspondence.

If we are on an affine variety, then we can describe the Hilbert scheme of points as a set in a more explicit manner.

\begin{definition}{}{}
  If $X=\spec A$ is an affine algebraic variety, the closed points of $\hilb^nX$ are
  \[\hilb^nX(\C)=\{J\subset A\mid J\text{ is an ideal and }\dim_\C A/J=n\}.\]
\end{definition}

\noindent Such an ideal defines a zero-dimensional subscheme of total length $n$; over a closed point it is primary to the corresponding maximal ideal, and globally it can have several components. The weighted sum of points with multiplicities equals $n$. The Hilbert scheme of one point is the collection of maximal ideals. The Hilbert scheme of two points parametrizes distinct pairs and length 2 subschemes supported at one point, equivalently a point with a tangent direction (a ``velocity''). Closed points are zero-dimensional subschemes of length $n$, while general points and subschemes of the Hilbert scheme encode families.

We sketch quasi-projectivity for $X=\C^2$ following \cite{Haiman-Hilbert}, whose proof is very different from the usual one (see, for example, \cite{FGAexplained}). We first describe an open cover. Choose a partition $\mu$ of $n$ and its Ferrers diagram. For $n=12$ and $\mu=(1,2,2,3,4)$, it is
\begin{center}
\begingroup
\MathCollectFalse
\begin{tikzpicture}[alt={Ferrers diagram for the partition (1,2,2,3,4): from top to bottom, the rows contain 1, 2, 2, 3, and 4 boxes.}]
\node {$\young(~,~~,~~,~~~,~~~~)$};
\end{tikzpicture}
\endgroup
\end{center}
Give each box $x,y$-coordinates, with the bottom-left square at $(0,0)$, and set $B_\mu=\{x^iy^j\mid(i,j)\in\mu\}$. Here
\[B_{(1,2,2,3,4)}=\{1,x,x^2,x^3,y,xy,x^2y,y^2,xy^2,y^3,xy^3,y^4\}.\]
Define $U_\mu=\{I\in\hilb^n\mathbb A^2\mid B_\mu/I\text{ spans }\C[x,y]/I\}$.

We get for free that $B_\mu/I$ is actually a basis\footnote{By $B_\mu/I$, we mean the set of images of the elements of $B_\mu$ under the canonical projection $\C[x,y] \to \C[x,y]/I$.}, as the $\C$-dimension of $\C[x,y]/I$ is $n$, and $|B_\mu|=n$. So then for any monomial $x^h y^k$, we can write
\[ x^h y^k = \sum_{(i,j)\in \mu} f^{hk}_{ij} (I) x^i y^j \text{ mod }I\]  for some functions $ f^{hk}_{ij}$ which depend on $I$.

\begin{proposition}{Proposition 2.1, \cite{Haiman-Hilbert}}{}
  The sets $U_\mu$ are open affine varieties which cover $\hilb^n \C^2$. The structure sheaf of each $U_\mu$ is generated as a $\bbC$-algeba by the functions $f^{hk}_{ij}$ for all $(i,j) \in \mu$ and all $(h,k)$.
\end{proposition}

\noindent The key step uses a fixed monomial order. For an ideal $I$, let $\operatorname{in}(I)$ be its initial ideal and let $B$ be the monomials not in $\operatorname{in}(I)$. Gr\"obner-basis theory says that their images form a $\C$-basis of $\C[x,y]/I$. The set $B$ is divisor-closed: every monomial divisor of a member of $B$ also lies in $B$. In two variables, a finite divisor-closed monomial set of cardinality $n$ is $B_\mu$ for a partition $\mu$ of $n$. Hence every length-$n$ ideal lies in some $U_\mu$.

Since $\C[x,y]/I$ has some $B_\mu$ as a basis, monomials of total degree at most $n$ span it. Thus $I$ determines an $n$-dimensional quotient of the corresponding finite-dimensional monomial space. Grothendieck's construction shows that this map to a Grassmannian is injective and locally closed, giving the quasi-projective structure.

We now introduce the symmetric product. Let $X=\spec A$ be affine over $\C$. Its $n$-th symmetric power is $S^nX=X^n/S_n=\spec(A^{\otimes n})^{S_n}$. For $X=\spec\C[x]$, the standard theory of symmetric functions gives
$$\begin{aligned}
S^nX&=\spec\C[x_1,\ldots,x_n]^{S_n}\\
&=\spec\C[s_1,\ldots,s_n]=\mathbb A^n.
\end{aligned}$$
In general the symmetric power can be singular, and it is closely related to the Hilbert scheme of points, as stated in the following theorems.

\begin{theorem}{Theorem 11.2, \cite{Kirillov-Quiver} or the discussion in \cite{ItoNakamura}}{}
  Let $X=\spec A$ be affine over $\C$.
  \begin{enumerate}
    \item There is a canonical projective Hilbert-Chow morphism $\pi:\hilb^nX\to S^nX$, sending
    \[J\mapsto\sum_{p\in\operatorname{supp}(A/J)}\dim_\C(A/J)_{\mathfrak m_p}\cdot p.\]
    Here $\operatorname{supp}M=\{\mathfrak p\mid M_{\mathfrak p}\neq0\}$.
    \item Let $S_0^nX$ parametrize $n$ distinct points and let $\hilb_0^nX$ be its inverse image. Then $\pi:\hilb_0^nX\to S_0^nX$ is an isomorphism. If $X$ is also an irreducible nonsingular surface, then $\hilb_0^nX$ is dense in $\hilb^nX$.
  \end{enumerate}
\end{theorem}
\begin{proof}
  \leavevmode
  \begin{enumerate}
    \item The cycle formula describes the closed fibers. Construction of the morphism and projectivity are left to the literature (for example, \cite{Mumford-GIT}).
    \item A subscheme whose cycle consists of $n$ distinct points is reduced, so its ideal is uniquely the intersection of the maximal ideals. This gives a bijection on closed points. Now note that the union of the tautological sections of $S_0^nX \to X^n /\Delta$ descend, via $S_n$-equivariance, to a flat family over $S_0^nX$. This induces the inverse morphism $S_0^nX \to \hilb_0^nX$. For an irreducible nonsingular surface, Fogarty's theorem (below) makes $\hilb^nX$ smooth and connected, hence irreducible. The nonempty open $\hilb_0^nX$ is therefore dense. 
  \end{enumerate}
\end{proof}

Note that for $n\geq1$, $\hilb^n\C^2$ is not projective: Hilbert-Chow is surjective and nonconstant onto positive-dimensional affine $S^n\C^2$, whereas a map from a connected projective variety to an affine variety is constant. Fogarty's theorem below shows that it is smooth and irreducible. Nonreduced Hilbert schemes, including Mumford's example, occur for other ambient spaces and Hilbert polynomials; that pathology does not occur for points on the affine plane.

We also have the following important result due to Fogarty \cite{Fogarty-Hilbert} as we have alluded to:
\begin{theorem}{Fogarty}{Fogarty}
  If $X$ is a connected nonsingular quasi-projective surface over $\C$ and $n\geq1$, then $\hilb^nX$ is nonsingular and connected, and $\pi:\hilb^nX\to S^nX$ is a resolution of singularities.
\end{theorem}

For projective $X$, \cite{Qin-Hilbert} has a readable proof. More general proofs appear in \cite{Nakajima-Hilbert} and the original \cite{Fogarty-Hilbert}. A complete and readable affine proof is given in \cite{Dolgachev-McKay}. We examine $X=\mathbb A^2$, exactly the setting needed below.

\begin{example}{}{}
Let $X = \mathbb{A}^2$, and realize $X^2$ as $\spec\C[\lambda_1,\mu_1,\lambda_2,\mu_2]$, where a point of $X^2$ is an ordered pair of points $p_1 = (\lambda_1,\mu_1)$ and $p_2 = (\lambda_2,\mu_2)$ in the plane, and $S_2$ acts by swapping $p_1 \leftrightarrow p_2$ (that is, $\lambda_1 \leftrightarrow \lambda_2$ and $\mu_1 \leftrightarrow \mu_2$). The symmetric square $S^2X$ is the spectrum of the $S_2$-invariant ring.

To separate the $S_2$-invariant and anti-invariant coordinates, we introduce the \emph{sum} and \emph{difference} coordinates
\[
  x_1 = \lambda_1 + \lambda_2, \quad y_1 = \mu_1 + \mu_2, \quad x_2 = \lambda_1 - \lambda_2, \quad y_2 = \mu_1 - \mu_2.
\]
Geometrically, this decomposes the pair $(p_1,p_2)$ into its \emph{center} and \emph{difference}:
\[
  c = \frac{p_1 + p_2}{2} = \left(\frac{x_1}{2},\, \frac{y_1}{2}\right), \qquad d = p_1 - p_2 = (x_2, y_2),
\]
so that $p_1 = c + \frac{1}{2}d$ and $p_2 = c - \frac{1}{2}d$. Swapping $p_1 \leftrightarrow p_2$ leaves the center $c$ fixed and negates the difference vector $d \mapsto -d$. Consequently, the invariant ring splits as
\[
  \C[\lambda_1,\mu_1,\lambda_2,\mu_2]^{S_2}
  = \C[x_1,y_1] \otimes_\C \C[x_2,y_2]^{\Z/2\Z},
\]
where $\Z/2\Z$ acts by negation on $(x_2,y_2)$. The invariants in the second factor are generated by $u = x_2^2$, $v = y_2^2$, and $w = x_2 y_2$, satisfying $uv = w^2$, so
\[
  \C[x_2,y_2]^{\Z/2\Z} \cong \C[u,v,w]/(uv - w^2).
\]
Hence $S^2X = \mathbb{A}^2 \times Q$, where $\mathbb{A}^2$ records the center $c$ and $Q = \spec\C[u,v,w]/(uv - w^2)$ is the quadric cone (an $A_1$ surface singularity) recording the unordered pair $\pm d$. The vertex of $Q$ corresponds to $d = 0$, i.e., $p_1 = p_2$.

We now describe the Hilbert-Chow morphism $\hilb^2X \to S^2X$. For distinct points $t_1, t_2 \in X$, the unique ideal of colength $2$ supported at $\{t_1, t_2\}$ is
\[
  J = \mathfrak{m}_{t_1} \cap \mathfrak{m}_{t_2} = \mathfrak{m}_{t_1}\mathfrak{m}_{t_2}.
\]
By comaximality and the Chinese Remainder Theorem, $\C[x,y]/J \cong \C \oplus \C$, with support precisely $\{\mathfrak{m}_{t_1}, \mathfrak{m}_{t_2}\}$. Thus the Hilbert-Chow morphism is an isomorphism over the open locus $S_0^2X = \mathbb{A}^2 \times (Q \setminus \{0\})$ of distinct unordered pairs.

Over a doubled point, say $t_1 = t_2 = (0,0)$, a length $2$ quotient supported at the origin corresponds to choosing a line through the origin in the Zariski tangent space $T_0\mathbb{A}^2$. Explicitly, every such quotient has the form
\[
  \C[x,y]/(x^2, y^2, xy, ax + by)
\]
for $(a,b) \neq (0,0)$, uniquely determined up to nonzero scaling of $(a,b)$. Thus the fiber over $(0,0)$ is isomorphic to $\P^1$.

Finally, we obtain the global product decomposition of $\hilb^2X$ directly from the center-and-difference coordinates. Translating the plane by $-c$ shifts any length $2$ subscheme $Z \subset \mathbb{A}^2$ with center $c$ to a length $2$ subscheme $Z - c$ whose center lies at the origin:
\begin{itemize}
  \item If $Z = \{p_1, p_2\}$ consists of two distinct points, then $Z - c = \{\frac{1}{2}d, -\frac{1}{2}d\}$, which depends only on the class of $\pm d$ in $Q \setminus \{0\}$.
  \item If $Z$ is a length $2$ subscheme supported at a single point $c$ (a point together with a tangent direction), then $Z - c$ is supported at the origin with the same tangent direction, giving a point of the fiber $\P^1$.
\end{itemize}
Thus translation identifies every fiber of the center map $\hilb^2X \to \mathbb{A}^2$ with the \emph{centered fiber} $\hat{Q}$ (the locus of length $2$ subschemes with center at the origin), yielding a global isomorphism
\[
  \hilb^2X \xrightarrow{\;\sim\;} \mathbb{A}^2 \times \hat{Q}, \qquad Z \longmapsto (c,\, Z - c).
\]
The centered fiber $\hat{Q}$ is smooth, maps birationally to $Q$ via the Hilbert-Chow morphism, and has $\P^1$ as its fiber over the vertex of $Q$; hence $\hat{Q} \to Q$ is the minimal resolution of the quadric cone. 
\end{example}

\subsubsection{$G$-Hilbert Schemes}

Our original goal was to construct a resolution of $\C^2/G$, using a scheme closely related to the Hilbert scheme, the \emph{$G$-Hilbert scheme}. From now on $G\subset\operatorname{SL}(2,\C)$ is finite and $n=|G|$.

The action of $G$ induces actions on $\hilb^n\C^2$ and $S^n\C^2$. We denote the fixed locus of this action by
\[\hilb^G\C^2:=(\hilb^n\C^2)^G.\]
The corresponding fixed locus of $S^n\C^2$ is $(S^n\C^2)^G$. For a finite group acting on a smooth variety over $\C$, the fixed locus is smooth (see Lemma \ref{lemma:FixedSymplectic}).

\begin{proposition}{}{GHilbSmooth}
  The full fixed locus $\hilb^G\C^2$ is nonsingular, and hence so is every connected component.
\end{proposition}
\noindent See \cite{Dolgachev-McKay}, Lemma 6.2.3, for a proof in this setting.

For $J\in\hilb^G\C^2$, the quotient $\C[x,y]/J$ is a $G$-representation and decomposes into simples by Maschke's theorem. Representation type is locally constant, so these types determine open-and-closed subschemes \cite{Kirillov-Quiver}. We are interested in precisely when this representation is the regular representation. By definition the regular representation is the action of $G$ on $\C[G]$ by left multiplication. Note that if $gz=z$ for $z\neq0$, then $1$ is an eigenvalue of $g$. Since $\det g=1$, so is the other eigenvalue. That $g$ has finite order implies $g$ is diagonalizable, hence $g=I$. So $G$ acts freely on $\C^2\setminus\{0\}$. Conversely, for $z\neq0$, the ideal $J_z$ vanishing on $O_G(z)$ therefore has $|G|$ distinct points in its zero locus, and $\C[x,y]/J_z$ is regular, with $G$ permuting point evaluations. Note that $\C[x,y]/J$ being the regaular representation does not necessarily imply the orbit is free. Indeed the ideals supported at the origin constitute counterexamples.

Define $\hilb^G_{\mathrm{reg}}\C^2$ to be the irreducible component of $\hilb^G\C^2$ containing the free-orbit ideals; it is their closure and lies in the regular-representation stratum. This component of the fixed locus is our candidate for a resolution. It is called the $G$-Hilbert scheme.

\begin{proposition}{\cite{Kirillov-Quiver}}{SymAndQuot}
  With the fixed locus taken in its reduced induced structure, $(S^n\C^2)^G\cong\C^2/G$, where $n=|G|$.
\end{proposition}
\begin{proof}
  Write $F=(S^n\C^2)^G_{\mathrm{red}}$. Freeness shows that a nonzero $G$-fixed $n$-cycle is one free orbit $O_G(z)$; the only other fixed cycle is the origin. The orbit-cycle morphism $\C^2/G\to F$, $[z]\mapsto\sum_{g\in G}[gz]$, is consequently surjective on closed points, so the reduced finite-type scheme $F$ is integral. The standard cycle-to-orbit construction gives the inverse morphism, $\Psi:F\to\C^2/G$, and gives an isomorphism over $(\C^2\setminus\{0\})/G$ (see the cited proposition for these standard morphisms). In particular, $\Psi$ is bijective, quasi-finite, and birational between integral finite-type schemes. Since $\C^2/G$ is normal, Zariski's main theorem gives us the isomorphism.
\end{proof}

From now on, we will always endow the symmetric product $S^n X$ with its induced reduced subscheme structure.

Restricting and base-changing Hilbert-Chow to $G$-fixed loci gives
\[\hilb^G\C^2\longrightarrow(S^n\C^2)^G\cong\C^2/G.\]
Restricting further gives $\pi_G:\hilb^G_{\mathrm{reg}}\C^2\to\C^2/G$.

The next lemma supplies the minimality step here and in the $A_{n-1}$ calculation above.
\begin{lemma}{}{MinusTwoCurves}
  Let $f:Y\to X$ resolve a normal surface singularity, and let $C\subset Y$ be a reduced irreducible exceptional curve. If $K_Y\cdot C=0$, then $C\simeq\P^1$ and $C^2=-2$.
\end{lemma}
\begin{proof}
  Negative definiteness of exceptional curves gives $C^2<0$. Adjunction and $K_Y\cdot C=0$ give
  \[2p_a(C)-2=C^2+K_Y\cdot C=C^2<0.\]
  Since $p_a(C)\geq0$, this forces $p_a(C)=0$ and $C^2=-2$, so $C\simeq\P^1$.
\end{proof}

\begin{theorem}{Theorem 12.7, \cite{Kirillov-Quiver} or Theorem 9.3, \cite{ItoNakamura}}{HilbertResolution}
    The $G$-Hilbert-Chow morphism $\pi_G : \hilb^G_{\mathrm{reg}}\C^2 \to \C^2/G$ is a crepant resolution of singularities.
\end{theorem}

The theorem has a qualitative geometric interpretation. Away from the singular point, the quotient parametrizes free $G$-orbits, whose projections to $\P^1 \cong S^2$ exhibit the symmetries of regular polygons or polyhedra. Points of $\hilb^G_{\mathrm{reg}}\C^2$ replace an orbit, when necessary, by a length-$|G|$ subscheme whose coordinate ring is still regular. As the support collapses to the origin, the Hilbert scheme retains tangent and directional data, accounting for the exceptional locus.

\subsection{Generalized Divisors and Crepant Resolutions}

Let $X$ be an irreducible normal variety. A Weil divisor is a formal linear combination of codimension-one irreducible subvarieties. Two Weil divisors are linearly equivalent if their difference is $\operatorname{div}(f)$ for a nonzero rational function $f$ on $X$; $\operatorname{div}(f)$ records zeros and poles. A principal divisor need not be the zero locus of a global regular function. We have another notion of divisors, namely Cartier divisors which are given in terms of invertible sheaves. For the two notions of divisors to coincide, we need the variety to be factorial, i.e. all local rings should be unique factorization domains. We immediately have a problem though, namely that while factorial rings are normal, the converse is not true. So it is possible to have a normal variety where the notions of Weil and Cartier divisors do not coincide. This is troubling for many reasons, as the calculus of sheaves provides an enormous number of tools which simplify calculations and allow great flexibility in constructions. Thankfully we are able to combine the two notions of sheaves into what are called \emph{divisorial} sheaves, which are able to capture both notions of divisors simultaneously, and still provide nice functorial properties.

Given a coherent sheaf $\F$ on a quasi-projective variety (actually any scheme works for this definition), we can define the dual sheaf\footnote{Not to be confused with the \emph{derived dual}, which will arise when we discuss derived categories.} to be $\F^\vee = \shom_{\O_X}(\F,\O_X)$. As a consequence of the definition, there is a natural map from $\F$ to the double dual $\F^{\vee\vee}$, which sends a section to the evaluation morphism which evaluates morphisms on that section. If this map is an isomorphism, we say that the sheaf $\F$ is \emph{reflexive}. 
Note that a reflexive sheaf is automatically torsion-free, and further coherent sheaves (on reasonable schemes) always have a nonempty open subset upon which the restriction is locally free. Thus we can talk about the \emph{rank} of these sheaves, defined as the rank of their restrictions to these open subsets. Further, in the case of torsion-free (and a normal variety) we can actually guarantee that the complement of this open set has codimension at least 2.  We state for convenience the following result; for the proof one should consult \cite{Ishii-Sing}.

\begin{proposition}{Theorem 5.1.11 \cite{Ishii-Sing}}{Divisorial-criteria}
  For a torsion-free coherent $\O_X$-module $\mathcal{L}$ on a normal variety, the following are equivalent.
  \begin{enumerate}
    \item $\mathcal{L}$ is reflexive;
    \item if a torsion-free $\O_X$-module $\mathcal{M}$ satisfies $\mathcal{L} \subset \mathcal{M}$ and $\operatorname{codim}_X (\operatorname{supp}\mathcal{M}/\mathcal{L}) \geq 2$, then $\mathcal{M} = \mathcal{L}$;
    \item if $X_0$ is an open subset such that $\operatorname{codim}_X(X\setminus X_0) \geq 2$, and $\mathcal{L}|_{X_0}$ is locally free, then $j_*(\mathcal{L}|_{X_0}) = \mathcal{L}$, where $j:X_0 \to X$ is the inclusion.
  \end{enumerate}
\end{proposition}

Let us then propose our definition of a divisorial sheaf, which should capture both Weil divisors and Cartier divisors.

\begin{definition}{}{}
  A reflexive sheaf of rank 1 is called a divisorial sheaf.
\end{definition}

\noindent Every invertible sheaf is divisorial. Weil divisor classes, rather than individual divisors, also correspond to divisorial sheaves.

\begin{theorem}{}{DivisorialClassCorrespondence}
  Let $X$ be irreducible and normal. For a Weil divisor $D$, define $\O_X(D)\subset\mathcal K_X$ by
  \[\Gamma(U,\O_X(D))=\{f\in K(X)\mid f=0\text{ or }(\operatorname{div}(f)+D)|_U\geq0\}.\]
  Then $D\mapsto\O_X(D)$ induces a group isomorphism
  $$\operatorname{Cl}(X)\simeq\left\{\begin{array}{@{}c@{}}
  \text{isomorphism classes of coherent reflexive}\\
  \text{rank-one $\O_X$-modules}
  \end{array}\right\},$$
  where the product on the right is $(L,M)\mapsto(L\otimes M)^{\vee\vee}$.
\end{theorem}

Multiplication by $f$ identifies $\O_X(D+\operatorname{div}(f))$ with $\O_X(D)$, so linearly equivalent divisors give isomorphic sheaves. Conversely, a nonzero rational section of a reflexive rank-one sheaf determines a Weil divisor on an open where it is invertible, hence a divisor class by extension across a codimension-at-least-two complement. Changing the section changes the divisor only by a principal divisor. This gives the inverse at the level of classes.

We follow \cite{Ishii-Sing}, Theorem 5.2.7, with the extension statement made explicit. Choose $X_0$ with complement of codimension at least two on which $\O_X(D)$ is invertible. Restriction and Zariski closure identify prime divisors on $X$ and $X_0$, and similarly prime divisors meeting an open $U$ and those meeting $U\cap X_0$. The section conditions therefore agree on $U$ and $U\cap X_0$. Normality gives extension across the remaining set, so $j_*(\O_X(D)|_{X_0})=\O_X(D)$. Proposition \ref{proposition:Divisorial-criteria} proves reflexivity; rank one is clear away from $\operatorname{supp}D$. 

\begin{example}{}{}
Consider $X=\operatorname{Spec} A$, $A=\mathbb{C}[x,y,z]/(xy+z^2)$, with vertex $p$ and ruling $D=V(y,z)$. If $D$ were Cartier at $p$, then $\mathfrak{p}=(y,z)$ would be principal in $A_{\mathfrak m}$, where $\mathfrak m=(x,y,z)$. Write $\mathfrak{p}A_{\mathfrak m}=(f)$, so $y=af$ and $z=bf$ in $A_{\mathfrak m}$. Since $f\in\mathfrak{m}A_{\mathfrak m}$ while $y,z\notin\mathfrak m^2 A_{\mathfrak m}$, neither $a$ nor $b$ lies in $\mathfrak{m}A_{\mathfrak m}$, so both are units in $A_{\mathfrak m}$. Modulo $\mathfrak m^2 A_{\mathfrak m}$, $y$ and $z$ would then be nonzero scalar multiples of $f$, contradicting that the images of $x,y,z$ form a basis of $\mathfrak m/\mathfrak m^2\cong \mathfrak m A_{\mathfrak m}/\mathfrak m^2 A_{\mathfrak m}$. Thus $D$ is not Cartier at $p$, although $\mathcal{O}_X(D)$ is divisorial.

For $D'=V(x,z)$, note that $A/(y,z)\cong\C[x]$ and $A/(x,z)\cong\C[y]$, so $\mathfrak p=(y,z)$ and $\mathfrak p'=(x,z)$ are height-one primes. Set-theoretically, $xy+z^2=0$ implies $V(y)=D$, $V(x)=D'$, and $V(z)=D\cup D'$. Localizing at $\mathfrak p$, the element $x$ becomes a unit and $y=-x^{-1}z^2$, so the maximal ideal $\mathfrak p A_{\mathfrak p}=(z)$ is generated by the uniformizer $z$; hence $v_D(z)=1$ and $v_D(y)=2$. By symmetry, $v_{D'}(z)=1$ and $v_{D'}(x)=2$ in $A_{\mathfrak p'}$. Therefore,
\[\operatorname{div}(y)=2D,\qquad\operatorname{div}(x)=2D',\qquad\operatorname{div}(z)=D+D'.\]
Together with standard generation of the class group of an $A_1$ hypersurface by a ruling \cite{Hartshorne-AG}, these identify $\operatorname{Cl}(\O_{X,p})$ with $\Z/2\Z$. Thus $2D$ is principal while $D$ is not Cartier, and $(\O_X(D)^{2})^{\vee\vee}\cong\O_X$.
\end{example}

\noindent On a locally factorial variety, divisorial and invertible sheaves coincide; see \cite{Hartshorne-RefSheaves}. Addition corresponds to
\[\O_X(D_1+D_2)\simeq(\O_X(D_1)\otimes\O_X(D_2))^{\vee\vee}.\]
Ordinary pullback does not always work, as the result need not be reflexive and need not record a divisor class. In general however, we can define a similar operation as above: \[f^{[*]}\O_X(D) = (f^* \O_X(D))^{\vee\vee}.\] We will not need this however, as the $\bbQ$-Cartier version suffices. Recall that a (Weil) divisor $D$ is $\bbQ$-Cartier if $rD$ is Cartier for some $r\in \bbZ_{>0}$.

Now any smooth variety $X$ has a distinguished class of divisors which are intrinsic to the variety: the canonical divisors. On such a smooth variety, these are defined to be the divisors corresponding to the highest exterior power of the sheaf of differentials, $\Omega^{\dim X}_X = \omega_X$, which is invertible as $X$ was assumed smooth. On a singular variety there is a corresponding notion of a dualizing complex, as developed by Grothendieck, but this is not quite the same object. When $X$ is simply normal, we can make an elementary definition for what the canonical sheaf should be.

\begin{definition}{}{}
  Let $X$ be normal and $j:U\to X$ the smooth locus, whose complement has codimension at least two. Set $\omega_{U/\C}=\bigwedge^{\dim U}\Omega^1_{U/\C}$ and $\omega_X=j_*\omega_{U/\C}$. This is the canonical sheaf on $X$.
\end{definition}
It is divisorial by the third criterion in Proposition \ref{proposition:Divisorial-criteria}, and defines the canonical Weil divisor class $K_X$.

\begin{definition}{}{}
  A normal variety $X$ has canonical singularities if:
  \begin{enumerate}
    \item For some positive integer $r$, $rK_X$ is Cartier near the singularity; equivalently, $\omega_X^{[r]}=(\omega_X^{\otimes r})^{\vee\vee}$ is invertible there.
    \item For every resolution $f:Y\to X$, with exceptional prime divisors $E_i$, the discrepancies defined by
    \[rK_Y=f^*(rK_X)+\sum_i a_iE_i\]
    satisfy $a_i\geq0$. 
  \end{enumerate}
\end{definition}
The minimal positive $r$ with $rK_X$ Cartier is the index. Write
\[K_Y=f^*K_X+\Delta,\qquad\Delta=\frac1r\sum_i a_iE_i.\]
We may have to choose our open sets carefully so that this makes sense (see \ref{proposition:Divisorial-criteria}). Regardless, the $\Q$-Weil divisor $\Delta$ is the discrepancy divisor, and the individual discrepancies are $d_i=a_i/r$.
\begin{definition}{}{}
  If $\Delta=0$, the resolution $f$ is crepant.
\end{definition}

The first condition of the definition of canonical singularities is $r$-Gorensteinness (with index dividing $r$). A $1$-Gorenstein Cohen-Macaulay singularity is Gorenstein. A local ring is Gorenstein precisely when it has finite self-injective dimension, equivalently when its minimal injective resolution is finite. For a normal Cohen-Macaulay variety, Gorensteinness is equivalent to $K_X$ being Cartier \cite{Matsumura-CommRing,Eisenbud-CommAlg,KollarMori-Birational}. Normal surfaces are automatically Cohen-Macaulay.

For a linearly reductive group acting on a regular ring, the invariant ring is Cohen-Macaulay \cite{HochsterRoberts}, but need not be Gorenstein merely in characteristic zero. If $\zeta$ is a primitive cube root of unity and $G=\langle\operatorname{diag}(\zeta,\zeta)\rangle$, then
\[R=\C[x,y]^G=\C[x^3,x^2y,xy^2,y^3],\]
is the non-Gorenstein third Veronese ring. For finite subgroups of $\operatorname{SL}(V)$, Watanabe's theorem supplies the necessary determinant condition \cite{Watanabe-Gorenstein}.
\begin{theorem}{}{}
  If $G\subset\operatorname{SL}(2,\C)$ is finite, then $\C[x,y]^G$ is Gorenstein.
\end{theorem}

\noindent For the entertainment of the reader, we also include the following, which roughly is the content of the classical McKay correspondence. For more characterizations see the source, and also \cite{Durfee}.

\begin{theorem}{Theorem 7.5.1, \cite{Ishii-Sing}}{}
  Let $(X,x)$ be the germ of a normal surface at a singular point. The following are equivalent:
  \begin{enumerate}
    \item $(X,x)$ is a quotient singularity and a Gorenstein singularity.
    \item If $f:Y\to X$ is the minimal resolution, then $f^*K_X=K_Y$ locally over the germ.
    \item The minimal-resolution exceptional curves are smooth rational curves of self-intersection $-2$, meeting transversely with normal crossings. Their intersection graph is $A_n$, $D_n$, $E_6$, $E_7$, or $E_8$.
    \item $(X,x)$ is analytically isomorphic to the germ at the origin of an ADE hypersurface in Table \ref{TableEqns}.
  \end{enumerate}
\end{theorem}

\subsection{Symplectic Algebraic Geometry}

For smooth $X$ over $\C$, the cotangent sheaf is $\Omega^1_X$. A symplectic structure is a global algebraic $2$-form $\omega$ which is closed and nondegenerate. As a reminder, nondegeneracy means that contraction gives an isomorphism
\[T_X=(\Omega^1_X)^\vee\longrightarrow\Omega^1_X,\qquad v\mapsto\iota_v\omega.\]
At a closed point, $\omega_x$ lies in $\Omega^2_{X,x}$; its fiber lies in $\bigwedge^2(\mathfrak m_x/\mathfrak m_x^2)$, since
\[\Omega^1_{X,x}\otimes_{\O_{X,x}}\C\simeq\mathfrak m_x/\mathfrak m_x^2.\]
Thus $\dim X$ is even, and $\omega^{\dim X/2}$ trivializes $\omega_X$.

\begin{example}{}{}
The first and only example that we need of such a structure is given by $\C^2$, with the 2-form being given by \[\omega = dx \wedge dy,\] which is also a top form for the canonical sheaf on $\C^2$. Hence $\omega_{\C^2} \cong \O_{\C^2}$.
\end{example}
\begin{theorem}{Theorem 6.7, \cite{ItoNakamura} and references therein}{}
  $\hilb^n \C^2$ admits a symplectic structure.
\end{theorem}

If $X$ is a symplectic algebraic variety, we say that a finite group $G$ acts symplectically if $g^* (\omega) = \omega$ for all $g \in G$. We then have the following key result.

\begin{lemma}{}{FixedSymplectic}
  Let a finite group $G$ act symplectically on a smooth symplectic variety $(X,\omega)$ over $\C$. Then $X^G$ is a smooth symplectic subvariety.
\end{lemma}
\begin{proof}
  A short sketch for the first claim is as follows. A finite-group fixed locus on a smooth variety in characteristic zero is smooth. At a fixed point, complete the local ring and choose an equivariant linearization of the finite action; the fixed locus is cut out by non-invariant linear coordinates, hence is regular.

  Let $F=X^G$ and $x\in F$. Maschke's theorem gives
  \[T_xX=T_xF\oplus N,\qquad T_xF=(T_xX)^G,\]
  with no trivial summand in $N$. Since $\omega$ is invariant,
  \[T_xF\longrightarrow(T_xX)^*\longrightarrow N^*,\qquad v\longmapsto\iota_v\omega_x,\]
  is $G$-equivariant. As $N^*$ has no trivial summand, this map is zero by Schur's lemma. Nondegeneracy on $T_xX$ now implies nondegeneracy on $T_xF$. Restriction also preserves closedness, so $\omega|_F$ is symplectic.
\end{proof}

We are now in a position to prove Theorem \ref{theorem:HilbertResolution}:

\begin{proof}[Proof of Theorem \ref{theorem:HilbertResolution}]
  Write $X=\hilb^G_{\mathrm{reg}}\C^2$. The symplectic form on $\hilb^n\C^2$ comes from $\omega=dx\wedge dy$ on $\C^2$ and is preserved by the diagonal $G$-action because
  \[g^*(dx\wedge dy)=\det(g)\,dx\wedge dy=dx\wedge dy.\]
  Theorem \ref{theorem:Fogarty} and Lemma \ref{lemma:FixedSymplectic}, restricted to $X$, makes $X$ a smooth symplectic surface.

  The affine-plane Hilbert-Chow morphism is proper: $\hilb^n\C^2$ is the inverse image of $S^n\C^2\subset S^n\P^2$ under projective Hilbert-Chow $\hilb^n\P^2\to S^n\P^2$, hence a base change of a proper morphism. Base-changing to fixed loci, $\hilb^G_{\mathrm{reg}} \bbC^2$ is a closed subscheme of the fiber product, hence restricting makes
  \[\pi_G:X\to(S^n\C^2)^G\cong\C^2/G\]
  proper, using Proposition \ref{proposition:SymAndQuot}.

  Let $U=(\C^2\setminus\{0\})/G$. Over $U$, the unique reduced fiber is the free-orbit ideal $J_z$, so the base change $X_U\to U$ is an isomorphism. Free-orbit ideals are dense in $X$ by definition, so $\pi_G$ is birational; properness also gives surjectivity.

  The invariant form descends to a nowhere-vanishing form on the smooth locus of $\C^2/G$ and, since the singular locus has codimension two, to a trivialization of its reflexive canonical sheaf. Hence $\omega_{\C^2/G}\cong\O_{\C^2/G}$. The symplectic form gives $\omega_X\cong\O_X$. Compatibility of these trivializations gives crepancy:
  \[\pi_G^*\omega_{\C^2/G}\simeq\pi_G^*\O_{\C^2/G}\simeq\O_X\simeq\omega_X.\] Explicitly, over $U \subset \C^2/G$, Beauville's symplectic form on $\hilb_0^n\C^2 \cong S_0^n\C^2$ is induced by $\sum_{i=1}^n p_i^*(dx \wedge dy)$, which pulls back along the orbit map $z \mapsto \{gz\}_{g\in G}$ to $\vert{}G\vert{}\, dx \wedge dy$; thus the canonical pullback of the descended form extends as $\frac{1}{\vert{}G\vert{}}\omega\vert{}_X$, which is nowhere-vanishing on $X$, giving $\Delta = 0$.

  Finally, $K_X=0$. Lemma \ref{lemma:MinusTwoCurves} gives $C\simeq\P^1$ and $C^2=-2$ for every reduced irreducible exceptional curve. There is no exceptional $(-1)$-curve, and Castelnuovo's criterion proves minimality.
\end{proof}

There are two lessons here. First, the group $G\subset\operatorname{SL}(2,\C)$ preserves $dx\wedge dy$ and hence the induced symplectic and canonical trivializations. But this is not the only use of this fact; it also proved freeness away from zero and entered via Watanabe's theorem above.

Second, uniqueness of minimal resolutions over the base shows that $\hilb^G_{\mathrm{reg}}\C^2$ is isomorphic to a suitable iterated blow-up of $\C^2/G$ (one can also obtain a minimal resolution by blow-ups; see Lipman's result and the $A_{n-1}$ calculation above).

\section{Derived Categories}

\ifdefined\MathCollectFalse
  \AddToHook{env/tikzcd/begin}[derivedcats-accessibility]{\MathCollectFalse}
\fi

Homological algebra is perhaps one of the most important mathematical developments of the past century, and has extended its reach far into many subfields of algebra, topology, geometry, and even into more distant fields like analysis and beyond. The fundamental definition is that of a derived functor, pioneered by Grothendieck in his T\^ohoku paper \cite{Grothendieck-Tohoku}; classically, derived functors are computed using a resolution and form a sequence of objects of the target category. In some sense this is an axiomatization of the idea of homological algebra, and the notion and existence of derived functors are the fundamental objects from this viewpoint.

However, a lingering question remains: what kind of resolution should we take? Indeed there are resolutions by injectives and projectives, flat objects, free objects, etc., and a remarkable and deep fact is that whenever two such resolutions are both applicable, they give the same result for the derived functors. Grothendieck (and his student Verdier, who developed most of the theory below at Grothendieck's direction) saw this as evidence that the notion of a derived functor was not actually the central idea. Rather, the resolution should be the object of focus. Following this line of thought, it becomes desirable to pursue a setting where the various resolutions of an object can be thought of as isomorphic, which, as we are sure the reader is aware, is a strictly stronger statement than saying that the (co)homology agrees.

Moreover, there are good reasons why one would prefer to work with resolutions rather than with the (co)homology directly. A complex can retain more information than its list of cohomology groups, but the relevant additional data must be specified correctly. For example, the Poincar\'e homology sphere and $S^3$ have the same integral homology but different fundamental groups. Whitehead's theorem asserts that a map between connected CW complexes inducing isomorphisms on all homotopy groups is a homotopy equivalence; it does not assert that ordinary chain complexes detect $\pi_1$. In a homological version one must retain additional data, such as $\pi_1$ and equivariant chains on universal covers. Similarly, passage to a derived category retains information carried by differentials and extensions that is lost by taking cohomology alone. The natural place this leads is the derived category of an abelian category. Originally it was developed as a tool for working with sheaves on a scheme, and provided the natural place to formulate Grothendieck's duality theory, which we will briefly discuss later. Since then, it has become an important tool in its own right as an invariant of schemes, and many current results hint that the derived category of a scheme contains far more data than we had previously thought. For some examples of these results, see \cite{Huybrechts-DC}. 

As a motivating example, let $X$ and $Y$ be varieties and $f:X \to Y$ a morphism. If $\F$ is a quasi-coherent sheaf on $X$, choose an injective resolution \[0 \to \F \to \mathcal{I}^0 \to \mathcal{I}^1 \to \cdots,\] which we know exists as the category of quasi-coherent sheaves has enough injectives.

Applying $f_*$ and taking cohomology, we get the higher direct images $R^i f_* \F$. If we did this again for another morphism, say $g:Y \to Z$, and took higher direct images, there would be a spectral sequence comparing the composition:
\[E_2^{p,q}=R^p g_*(R^q f_*\F) \implies R^{p+q}(g\circ f)_*\F.\]
In the derived category, derived functors return complexes rather than individual cohomology objects. Under the hypotheses ensuring that these derived functors and their composition exist, there is a canonical natural isomorphism $\R g_* \circ \R f_* \cong \R (g \circ f)_*$. This is just one of the many ``magic formulas" which hold in the derived category but not in the ordinary setting of homological algebra.

Let us again look at an injective resolution of a sheaf $\F$ on a variety: $ \F \overset{\epsilon}{\to} \mathcal{I}^\bullet$. We can rephrase this in terms of a chain map of complexes, given by
\begin{center}
  \begin{tikzcd}[alt={Chain map from the sheaf F in degree zero to a bounded-below injective resolution I, with zero complexes to the left and zero maps on the inactive terms.}]
\cdots \arrow[r] & 0 \arrow[r] \arrow[d, "0"] & \mathcal{F} \arrow[r] \arrow[d, "\epsilon"] & 0 \arrow[r] \arrow[d, "0"] & 0 \arrow[r] \arrow[d, "0"] & \cdots \\
\cdots \arrow[r] & 0 \arrow[r] & \mathcal{I}^0 \arrow[r] & \mathcal{I}^1 \arrow[r] & \mathcal{I}^2 \arrow[r] & \cdots
\end{tikzcd}
\end{center}
so then regarding $\F$ as a complex of sheaves, concentrated solely in degree zero, and $\mathcal{I}^\bullet$ as an abstract complex not associated to $\F$ which is bounded below, we see that the map $\F \overset{\epsilon}{\to} \mathcal{I}^\bullet$ is a chain map. By definition this map is a quasi-isomorphism, i.e. a chain map which induces an isomorphism on cohomology. Then what we desire is a category where $\F \cong \mathcal{I}^\bullet$, for some appropriate notion of isomorphism.

\begin{definition}{}{}
  Let $\A$ be an abelian category and $C(\A)$ its category of cochain complexes. That is, objects are cochain complexes of objects in $\A$ and morphisms are chain maps. 
\end{definition}

We denote by $C^*(\A)$, where $* = \{\phantom{bl},+,-,b\}$, the bounded below, bounded above, and bounded versions of this category respectively. It is an easy fact that $C^*(\A)$ is also an abelian category, and we define the cohomology of a complex to be the ordinary definition (i.e., kernel modulo image). This category is perfectly fine, and indeed much of homological algebra can be done in this setting, but for our purposes we want to first pass to a slightly different category.

We say a morphism of complexes is a quasi-isomorphism if it induces an isomorphism on cohomology. A morphism $f:A \to B$ is homotopic to zero if there are morphisms $h^i:A^i\to B^{i-1}$ such that $f^i=d_B^{i-1}h^i+h^{i+1}d_A^i$ for every $i$.

\begin{definition}{}{}
  The homotopy category $K^*(\A)$ has the same objects as $C^*(\A)$ (where $* = \{+,-,b\}$), but morphisms are homotopy classes of chain maps.
\end{definition}

A priori, it is not obvious at all that this category is well-defined. However recall that $\hom_{C^*(\A)}(A,B)$ (we omit $\bullet$ signs on objects, but they should always be interpreted as complexes) is an abelian group, and it is not hard to see that the subset $\hom_{C^*(\A)}^0(A,B)$ of chain maps homotopic to zero is a subgroup. Then we can just define $\hom_{K^*(\A)}(A,B) = \hom_{C^*(\A)}(A,B)/\hom_{C^*(\A)}^0(A,B)$. Note further that since homotopic maps induce the same maps on cohomology,  each cohomology functor induces a well-defined functor on $K^*(\A)$. Hence the notion of a quasi-isomorphism makes sense here. Some notational changes: we will occasionally abbreviate quasi-isomorphism by ``qis".

While the homotopy category $K^*(\A)$ is not abelian, it carries a related structure, namely that of a triangulated category. The idea is to replace exact sequences by so-called \emph{exact triangles}. To define these, first note that there is an endofunctor $(-)[1]$ on $K^*(\A)$, known as the shift functor, defined as follows: given some object $A$, $A[1]$ is the complex obtained by shifting the indices up by one and changing the sign of the differential. That is, $(A[1])^i=A^{i+1}$ and $d_{A[1]}^i=-d_A^{i+1}$\footnote{Somewhat confusingly, shifting the degree upwards by one actually causes the entire complex to move to the leftby one.}. An exact triangle (sometimes exact is omitted) is a subset of all diagrams of the form \[A \overset{f}{\to} B \overset{g}{\to} C \overset{h}{\to} A[1],\] and a morphism of triangles is a triple of morphisms $u,v,w$ such that 
\begin{center}
  \begin{tikzcd}[alt={Morphism of exact triangles: the rows A to B to C to A[1] and A-prime to B-prime to C-prime to A-prime[1] are connected by u, v, w, and u[1].}]
    A \arrow[r, "f"] \arrow[d, "u"] & B \arrow[r, "g"] \arrow[d, "v"] & C \arrow[r, "h"] \arrow[d, "w"] & {A[1]} \arrow[d, "{u[1]}"] \\
    A' \arrow[r, "f'"]              & B' \arrow[r, "g'"]              & C' \arrow[r, "\rev{h'}"]              & {A'[1]}                   
    \end{tikzcd}
\end{center}
commutes. In the case where $u,v,w$ are isomorphisms, this is called an isomorphism of triangles. Diagrammatically triangles are also represented as
\begin{center}
  \begin{tikzcd}[alt={Triangular representation of an exact triangle: f goes from A to B, an arrow goes from B to C, and the degree-one arrow returns from C to A.}]
  A \arrow[rr, "f"] &                          & B \arrow[ld] \\
                    & C \arrow[lu, "{[1]}"] &
  \end{tikzcd}
\end{center}
and can be visualized as a ``spiral staircase" where $C \to A[1]$ is a ``step" upwards.

If we forget that we are dealing with the homotopy category briefly, and let $(-)[1]$ represent any additive autoequivalence, we can state the full definition of a triangulated category.
\begin{definition}{}{}
Let $\mathcal{K}$ be an additive category with an additive autoequivalence $(-)[1]$. By a triangle in $\mathcal{K}$ we mean a sequence \[X \to Y \to Z \to X[1].\] Such an additive category $\mathcal{K}$ is called a triangulated category if it is in addition equipped with a family of distinguished triangles, satisfying
\begin{enumerate}
  \item \begin{enumerate}
    \item $X \overset{\text{id}}{\to} X \to 0 \to X[1]$ is distinguished.
    \item Any morphism $f : X \to Y$ can be extended to a distinguished triangle.
    \item Any triangle isomorphic to a distinguished triangle is distinguished.
  \end{enumerate}
  \item The triangle $X \overset{f}{\to} Y \overset{g}{\to} Z \overset{h}{\to} X[1]$ is distinguished if and only if $Y \overset{g}{\to} Z \overset{h}{\to} X[1] \overset{-f[1]}{\to} Y[1]$ is distinguished.
  \item If, in the diagram below:
  \begin{center}
  \begin{tikzcd}[alt={Completion of a morphism of distinguished triangles: u and v map X, Y, Z and X[1] to their primed counterparts; a dashed arrow from Z to Z-prime is asserted to exist.}]
    X \arrow[r] \arrow[d,"u"] & Y \arrow[r] \arrow[d,"v"] & Z \arrow[r] \arrow[d,dashed, "\exists"] & X[1] \arrow[d,"{u[1]}"] \\
    X' \arrow[r] & Y' \arrow[r] & Z' \arrow[r] & X'[1]
  \end{tikzcd}
  \end{center}

  the horizontal rows are distinguished and the left square commutes, then there exists an arrow $Z \to Z'$ (possibly non-unique) making the entire diagram commute.

  \item 
``The Octahedral Axiom". We don't use it here and so we won't discuss it, but the statement can be found in \cite{Huybrechts-DC} or \cite{Weibel-HA}. Intuitively, given composable maps $A\xrightarrow{f}B\xrightarrow{g}C$, the octahedral axiom relates the triangles determined by $f$, $g\circ f$, and $g$ by another distinguished triangle.
\end{enumerate}
\end{definition}

Note again that the exact triangles giving the triangulated structure may not be all diagrams of the form \[A \overset{f}{\to} B \overset{g}{\to} C \overset{h}{\to} A[1].\] Rather, we should call these diagrams ``candidate triangles''; the distinguished triangles are typically some subset of these.

Here are some formal properties:
\begin{proposition}{}{TriComplex}
  Let $\mathcal{K}$ be a triangulated category and $A \overset{f}{\to} B \overset{g}{\to} C \overset{h}{\to} A[1]$ a distinguished triangle. Then the composition of any two consecutive morphisms is zero.
\end{proposition}
\begin{proof}
  Since we are free to ``rotate'' any triangle, it is enough to show that $g \circ f = 0$. Further, since shifting is an autoequivalence, it is also enough to show that $(g \circ f)[i] = g[i] \circ f[i] =0$ for some $i \in \Z$. We will show it for $i=1$. As such consider the morphism of triangles
  \begin{center}
    \begin{tikzcd}[alt={Proof diagram rotating a distinguished triangle: the upper row is B, C, A[1], B[1], and the lower row is C, C, 0, C[1], with vertical maps g, identity, and g[1].}]
      B \arrow[d, "g"] \arrow[r, "g"] & C \arrow[d, "\text{id}"] \arrow[r, "h"] & {A[1]} \arrow[r, "{-f[1]}"] & {B[1]} \arrow[d, "{g[1]}"] \\
      C \arrow[r, "\text{id}"]        & C \arrow[r, "0"]                        & 0 \arrow[r, "0"]           & {C[1]}                    
      \end{tikzcd}
  \end{center}
  where we can fill in the missing arrow by a morphism $A[1] \to 0$ making the diagram commute (by the axioms). Hence in the right-most commutative square, we have $(g \circ f)[1] = 0$, which is the claim.
\end{proof}

\begin{proposition}{}{}
  Let $\mathcal{K}$ be a triangulated category and $A \overset{f}{\to} B \overset{g}{\to} C \overset{h}{\to} A[1]$ a distinguished triangle. Then for any object $T$ there is a long exact sequence of abelian groups \[ \cdots \to \hom (T,A[i]) \to \hom (T,B[i]) \to \hom (T, C[i]) \to \hom (T,A[i+1]) \to \cdots.\]
\end{proposition}
\begin{proof}
  Again by rotation, it is enough to show that \[\hom(T,A[i]) \to \hom (T,B[i]) \to \hom (T,C[i])\] is an exact sequence. By Proposition \ref{proposition:TriComplex}, we have $g[i] \circ f[i] = 0$, and hence the induced morphisms (not to be confused with the pushforward functor later on) $g_*[i] \circ f_*[i]: \hom(T,A[i]) \to \hom (T,C[i])$ is zero also. Hence the triple above is a complex, but now we must show it is exact.

  Take $u$ in the kernel of $g_*[i]$. Consider the following diagram of triangles
  \begin{center}
    \begin{tikzcd}[alt={Hom exactness proof: a distinguished triangle beginning T[-i], 0, T[-i+1] maps to B, C, A[1], B[1] using shifts of u and the induced filler.}]
      {T[-i]} \arrow[d, "{u[-i]}"] \arrow[r, "0"] & 0 \arrow[d, "0"] \arrow[r, "0"] & {T[-i+1]} \arrow[r, "-\text{id}"] & {T[-i+1]} \arrow[d, "{u[-i+1]}"] \\
      B \arrow[r, "g"]                            & C \arrow[r, "h"]                & {A[1]} \arrow[r, "{-f[1]}"]       & {B[1]}                          
      \end{tikzcd}
  \end{center}
  and by assumption on $u$, the left square is commutative. Hence we can fill in the remaining slot with a morphism $v: T[-i+1] \to A[1]$ making the diagram commute, but this is exactly what we needed to show.
\end{proof}

\noindent Further, there is a notion of a ``triangulated 5-lemma" and a notion of ``split triangle'' (as in a split exact sequence). We leave these straightforward generalizations to the reader. Alternatively, any book which discusses triangulated categories at any length will have explicit statements (for example, \cite{Huybrechts-DC}). 

One may wonder what the relationship between abelian and triangulated categories is in general. Recall that an abelian category is said to be semisimple if all short exact sequences split. One example of this is of course $\C[G]$-Mod if $G$ is a finite group. 

\begin{theorem}{}{}
  Let $\mathcal{K}$ be a triangulated category which is also abelian. Then $\mathcal{K}$ is semisimple.
\end{theorem}

\noindent While we won't discuss generalities any further, the proof of the above is surprisingly simple once one has the notion of a split triangle.

Given all of this, we now want to expand on our remark that the homotopy category $K^*(\A)$ is a triangulated category. For this purpose an important construction will be that of the cone of a morphism. Recall that given a morphism $f:A \to B$ between two complexes, one can construct a complex called the cone of $f$ as $C(f) = A[1] \oplus B$, with differential given by \[d_{C(f)} = \begin{pmatrix}-d_A & 0 \\ f & d_B \end{pmatrix}.\] We then claim that triangles isomorphic in $K^*(\A)$ to triangles of the form \[A \to B \to C(f) \to A[1]\] will be the distinguished triangles in our triangulated structure.

There is an obvious short exact sequence in $C(\A)$: $0 \to B \to C(f) \to A[1] \to 0$, which induces a long exact sequence in cohomology, where the boundary map $H^{i+1}(A) = H^i(A[1]) \to H^{i+1}(B)$ is exactly $f_*$ (the induced map on cohomology). This shows that $C(f)$ is acyclic if and only if $f$ is a quasi-isomorphism. Further, this sequence splits if and only if $f$ is homotopic to zero (this is actually a more general fact).

\begin{theorem}{}{}
  Let $\A$ be an abelian category. Then $K^*(\A)$ is triangulated.
\end{theorem}

We will not prove this, since at the very least, we have not given the full definition of a triangulated category. But we can say something about the other axioms. Clearly the shift functor gives an autoequivalence, and clearly $K^*(\A)$ is an additive category. Note that 1(b) and 1(c) in the axioms are straightforward, using the mapping cone and our definition of the triangles respectively. Now let $A$ be any complex. For $f=\operatorname{id}_A$, the definition of $C(\operatorname{id}_A)$ gives \[d_{C(\operatorname{id}_A)}^n = \begin{pmatrix}-d_A^{n+1} & 0 \\ \operatorname{id} & d_A^n \end{pmatrix}: A^{n+1}\oplus A^n\to A^{n+2}\oplus A^{n+1}.\] Put \[h^n=\begin{pmatrix}0&\operatorname{id}\\0&0\end{pmatrix}.\] Then $dh+hd=\operatorname{id}_{C(\operatorname{id}_A)}$, so the identity on $C(\operatorname{id}_A)$ is null-homotopic. Hence $C(\operatorname{id}_A)\cong0$ in $K(\A)$, and the standard cone triangle is isomorphic to $A\xrightarrow{\operatorname{id}}A\to0\to A[1]$, proving axiom 1(a).

For axiom 2, one needs to show that for a triangle \[A \overset{f}{\to} B \overset{g}{\to} C(f) \overset{h}{\to} A[1],\] the rotated triangle \[B \overset{g}{\to} C(f) \overset{h}{\to} A[1] \overset{-f[1]}{\to} B[1]\] is actually isomorphic to \[B \to C(f) \to C(g) \to B[1].\] We will not say anything about the other axioms. A complete proof can be found in \cite{Weibel-HA}.

The inspiration for these specific triangles comes from the fact that if $0 \to A \overset{f}{\to} B \overset{g}{\to} C \to 0$ is a short exact sequence, then the map $C(f) \to C$ by first projecting to $B$, then applying $g$ is a quasi-isomorphism. This naturally leads one to consider the sequence \[A \overset{f}{\to} B \to C(f) \to A[1]\] where the maps to and from the cone are inclusion and projection respectively. Applying $\hom(T,-)$ to a distinguished triangle gives a long exact sequence of abelian groups; applying $H^0$ gives a long exact cohomology sequence in $\A$. Emulating this fact, any additive functor which takes any exact triangle to a long exact sequence in any abelian category is said to be a (contravariant or covariant) \emph{cohomological} functor. 

The essential reason that we have followed this path so far is that of structure. The goal is of course to find a category with the same objects as $C^*(\A)$, yet the quasi-isomorphisms are actually isomorphisms. The process of inverting a class of maps is known as localization and in general it can be non-trivial. While there is always a large category such that any class of morphisms is invertible, it is not true that this category always has a good description, and even in well-behaved cases, it can destroy the structure of the original category. If however we enforce the condition that our class of morphisms which we invert satisfy some reasonable criteria, then it is plausible (and indeed possible) that the localized category has some useful structure. The solution in our case is to give up some of the abelian structure to obtain a triangulated category (this was passing to $K^*(\A)$), then inverting the triangulated category in such a way that the resulting category is also triangulated. This was done by Verdier, and as such has the name ``Verdier Localization". The criteria that we enforce on our morphisms mimics the notion of a multiplicatively closed subset for the standard commutative algebra process of localizing rings.

\begin{theorem}{}{localclass}
  The family of quasi-isomorphisms is a localizing class in the homotopy category $K^*(\A)$, i.e. if we denote by $S$ the class of quasi-isomorphisms, then
  \begin{enumerate}
    \item $S$ is closed under composition and contains the identities;
    \item for any quasi-isomorphism $s: Z \to X$ and morphism $f:Z \to Y$, there exist $g:X \to W$ and a quasi-isomorphism $t:Y\to W$ such that $g\circ s=t\circ f$. Dually, for any quasi-isomorphism $s:X\to Z$ and morphism $f:Y\to Z$, there exist $g:W\to X$ and a quasi-isomorphism $t:W\to Y$ such that $s\circ g=f\circ t$:
    \begin{center}
      \begin{tikzcd}[alt={Two localizing-class diagrams: quasi-isomorphisms and arbitrary maps are completed by dashed maps to common objects W, giving left and right fraction compatibility.}]
 & Z \arrow[ld, "s"'] \arrow[rd, "f"] &  &  & W \arrow[ld, "g"', dashed] \arrow[rd, "t", dashed] &  \\
X \arrow[rd, "g"', dashed] &  & Y \arrow[ld, "t", dashed] & X \arrow[rd, "s"'] &  & Y \arrow[ld, "f"] \\
 & W &  &  & Z &
\end{tikzcd}
    \end{center}
    \item for any $f,g: A \to B$, the existence of a quasi-isomorphism $s:B\to B'$ such that $s \circ f = s \circ g$ is equivalent to the existence of a quasi-isomorphism $t:A'\to A$ such that $f \circ t = g \circ t$.
  \end{enumerate}
\end{theorem}

\noindent These axioms are chosen so that when we invert quasi-isomorphisms, the process of manipulating morphisms mimics that of fraction arithmetic. Indeed if $s$ is a quasi-isomorphism, and its ``inverse" is $s^{-1}$, then we can denote the composition $f \circ s^{-1}$ as $f/s$. Then the first condition is simply saying that the unit is invertible and that the product of invertible elements is invertible (this is the condition which is analogous to multiplicatively closed). The second is a statement about common denominators, and the third about the equality of ``left" and ``right" fractions. A key point here is that quasi-isomorphisms form a localizing class in the homotopy category, but \emph{not} in the category of chain complexes (another reason why we pass to $K^*(\A)$ first). That this gives a triangulated category, and agrees with the construction we loosely sketched above is due to Verdier. Then we can define the derived category as the following:

\begin{theorem}{\cite{Verdier}}{}
  Let $\A$ be an abelian category and $K^*(\A)$ its homotopy category. Then there is a category $\D^*(\A)$, the derived category of $\A$, and a functor $Q:K^*(\A) \to \D^*(\A)$ such that
  \begin{enumerate}
    \item if $f$ is a quasi-isomorphism, then $Q(f)$ is an isomorphism;
    \item if $F: K^*(\A) \to C$ is any functor satisfying the first condition, then there is a unique functor $G: \D^*(\A) \to C$ such that $F = G \circ Q$.
  \end{enumerate}
  Moreover the derived category $\D^*(\A)$, where $* \in \{\phantom{bl},+,-,b\}$, is the category with objects the same as $K^*(\A)$ (the same as $C^*(\A)$), and
  morphisms are defined as \[\hom_{\D^*(\A)}(A,B) = \lim_{\underset{I_A^{\mathrm{op}}}{\rightarrow}} \hom_{K^*(\A)}(A',B),\] where $I_A$ is the category whose objects are quasi-isomorphisms $s:A' \to A$ and morphisms are commutative diagrams
  \begin{center}
    \begin{tikzcd}[alt={Commutative triangle in the index category I_A: f maps A-prime to A-double-prime, while s-prime and s-double-prime map both objects to A.}]
    A' \arrow[rd, "s'"'] \arrow[rr, "f"] &   & A'' \arrow[ld, "s''"] \\
                                         & A &
    \end{tikzcd}
  \end{center}
\end{theorem}

We can explain the morphism spaces a bit more. For a morphism \[u:(A'\xrightarrow{s'}A)\to(A''\xrightarrow{s''}A)\] in $I_A$, precomposition gives \[u^*:\hom_{K^*(\A)}(A'',B)\to\hom_{K^*(\A)}(A',B).\] This assignment is contravariant, so the direct limit above is taken over $I_A^{\mathrm{op}}$ (equivalently, over this contravariant diagram on $I_A$). All it is really saying is that the morphisms are equivalence classes of ``roofs":
  \begin{center}
    \begin{tikzcd}[alt={A roof morphism from A to B: the left leg from C to A is a quasi-isomorphism and the right leg from C to B is arbitrary.}]
 & C \arrow[ld, "qis"'] \arrow[rd] &  \\
A &  & B
\end{tikzcd}
  \end{center}

\noindent where the left map is a quasi-isomorphism and the right map is an arbitrary homotopy class of chain maps. Two such roofs are considered equivalent if there is a larger roof above both of them. Explicitly:

\begin{center}
  \begin{tikzcd}[alt={Equivalence of roofs: D refines C_1 and C_2; downward quasi-isomorphisms and maps to A and B exhibit the common larger roof.}]
 & D \arrow[ld, "qis"'] \arrow[rd] &  \\
C_1 \arrow[d, "qis"'] \arrow[rrd] &  & C_2 \arrow[lld, near start, "qis"'] \arrow[d] \\
A &  & B.
\end{tikzcd}
\end{center}

\noindent where the diagram must commute in $K^*(\cA)$.

To show completely that this is a category we should show that there is an associative composition law. While we leave the associativity to the reader (it is similar), we will instead show that the category is additive. Take two roofs $A \to B$ and $B \to C$. We can then form the diagram:
\begin{center}
  \begin{tikzcd}[alt={Composition of two roofs: D lies over A and B with a quasi-isomorphism on the left, and E lies over B and C with a quasi-isomorphism on the left.}]
 & D \arrow[ld, "qis"'] \arrow[rd] &  & E \arrow[ld, "qis"'] \arrow[rd] &  \\
A &  & B &  & C.
\end{tikzcd}
\end{center}
It is then an axiom of the localizing class that we can ``fill in" the middle to form a larger roof, with the left map being a quasi-isomorphism, i.e.
\begin{center}
  \begin{tikzcd}[alt={Common refinement for roof composition: F lies above D and E, with dashed quasi-isomorphisms completing the roofs over A, B, and C.}]
 &  & F \arrow[ld, "qis"'] \arrow[rd] &  &  \\
 & D \arrow[ld, "qis"'] \arrow[rd] &  & E \arrow[ld, "qis"'] \arrow[rd] &  \\
A &  & B &  & C
\end{tikzcd}
\end{center}
and so the composition of the two maps is defined as the larger roof. To add morphisms, take two maps in the derived category between $A$ and $B$
\begin{center}
  \begin{tikzcd}[alt={Addition of roof morphisms: solid and dashed arrows from Z through X and Y provide common quasi-isomorphism denominators over A and B.}]
   & Z \arrow[ld, red, dashed] \arrow[rd, red, dashed] &  \\
  X \arrow[d,red] \arrow[rrd] &  & Y \arrow[lld,red] \arrow[d] \\
  A &  & B
  \end{tikzcd}
\end{center}
where we have ``filled in'' the roof corresponding to the two quasi-isomorphisms (the solid red arrows) with two more quasi-isomorphisms (the dashed red arrows). By the axioms for a localizing class (Theorem \ref{theorem:localclass}), this red square is commutative, and hence we can replace it by a single morphism $Z \to A$. Now we have the diagram:
\begin{center}
  \begin{tikzcd}[alt={Refinement for addition of morphisms: Z maps to X and Y and then to A and B, giving two comparable representatives over a common denominator.}]
 & Z \arrow[rd, dashed] \arrow[d, dashed] \arrow[ldd,red] &  \\
 & X \arrow[rd] & Y \arrow[d] \\
A &  & B
\end{tikzcd}
\end{center}
where the red arrow comes from the commutative square, yielding two morphisms $Z \to B$. Denoting the morphisms (which factor through $X$ and $Y$ respectively) by $g,g'$, we can add them since they are genuine morphisms in $K^*(\A)$. Hence the sum is defined to be
\begin{center}
  \begin{tikzcd}[alt={Sum of two derived-category morphisms represented by one roof: the left leg is Z to A and the right leg from Z to B is g plus g-prime.}]
 & Z \arrow[ld] \arrow[rd, "g+g'"] &  \\
A &  & B
\end{tikzcd}
\end{center}

This addition is independent of the chosen common denominator and of the roof representatives. Indeed, any two common refinements admit a further common refinement by the localizing-class axioms; pulling back the right legs to that refinement leaves the two roof classes unchanged and makes their sums agree. Replacing either original roof by an equivalent representative likewise only requires refining the common denominator. The zero morphism is represented by any roof with zero right leg, and the negative of $(s,f)$ is $(s,-f)$. Associativity and commutativity follow by the same common-refinement argument, and composition is bilinear because, after choosing common denominators, both operations reduce to addition and composition of morphisms in $K^*(\A)$.

It remains to see that quasi-isomorphisms are invertible; however this is easier than the additivity of the category, and so we enourage the reader to check this fact themselves, as it's an excellent exercise to get familiar with the techniques we exhibited above. While you're at it, you may as well go ahead and check that cohomology is well-defined on this category (hint: quasi-isomorphisms induce isomorphisms on cohomology).

We can also exhibit the triangulated structure on $\D^*(\A)$. This is defined similarly to the homotopy category: given an object $A$, we define $A[1]$ as before, and for a morphism represented by a roof $(s,f)$, the shift is represented by $(s[1],f[1])$. A triangle in $\D^*(\A)$ is distinguished precisely when it is isomorphic to the image under $Q$ of a distinguished triangle in $K^*(\A)$.

\subsection{Derived Functors}

Let $F:\A \to \mathcal{B}$ be a functor of abelian categories. If $F$ is not exact, then it does not carry acyclic complexes to acyclic complexes (recall an acyclic complex is one where all cohomology objects are zero), and hence the extension to a functor $\D(\A) \to \D(\mathcal{B})$ does not make sense. If $F$ does preserve acyclic complexes, then still it is not obvious that it extends. However, we have the following.
\begin{proposition}{Lemma 2.44, \cite{Huybrechts-DC}}{}
  An exact (triangulated) functor $F:K^*(\A) \to K^*(\mathcal{B})$ induces a functor $\D^*(\A) \to \D^*(\mathcal{B})$ whenever at least one of the following is true:
  \begin{enumerate}
    \item under $F$ a quasi-isomorphism is mapped to a quasi-isomorphism, or
    \item the image of an acyclic complex is again acyclic.
  \end{enumerate}
\end{proposition}

However there are many situations where we would want a functor between derived categories which may be associated to some functor which satisfies neither. As an illustration, if $f:X \to Y$ is a morphism of varieties, we would want a ``derived'' pushforward $\R f_*$. It turns out that there is such a functor, which can be understood as an approximation to $f_*$, or perhaps more accurately as an extension of $f_*$.

As above let $F:\A \to \mathcal{B}$ be an additive left exact functor of abelian categories, and assume that $\A$ has enough injectives. The localization functor $Q$ induces an equivalence
\[K^+(\operatorname{Inj}(\A))\xrightarrow{\sim}\D^+(\A).\]
Essential surjectivity follows from the existence of bounded-below injective resolutions, while full and faithfulness uses standard homological-algebra facts; see Proposition 2.40 of \cite{Huybrechts-DC} for details. Choose once a quasi-inverse $\iota:\D^+(\A)\to K^+(\operatorname{Inj}(\A))$, described on objects by choosing quasi-isomorphic bounded-below complexes of injective objects, and let $K(F):K^+(\A)\to K^+(\mathcal{B})$ be the functor induced by applying $F$ termwise.

Applying $K(F)$ to these injective resolutions and then the localization functor $Q_{\mathcal{B}}$ gives the desired functor. Diagrammatically:
\begin{center}
  \begin{tikzcd}[alt={Construction of the right derived functor: D-plus of A maps via iota to K-plus of injectives, and the composite Q_B with K(F) maps to D-plus of B.}]
\D^+(\A) \arrow[d, dashed, bend left,"\iota"] \arrow[rr, "\R F"] &  & \D^+(\mathcal{B}) \\
K^+(\operatorname{Inj}(\A)) \arrow[u, "\cong"] \arrow[rru, "Q_{\mathcal{B}} \circ K(F)"'] &  &
\end{tikzcd}
\end{center}
We therefore define the right derived functor by
\[\R F=Q_{\mathcal{B}}\circ K(F)\circ\iota:\D^+(\A)\longrightarrow\D^+(\mathcal{B}).\]
The quasi-inverse $\iota$ is chosen once as a functor, not independently for each computation. There is a canonical natural transformation
\[\epsilon_F:Q_{\mathcal{B}}\circ K(F)\longrightarrow\R F\circ Q_{\A},\]
and $\R F$ is triangulated.

Explicitly, to compute $\R F$ on an object of $\D^+(\A)$, we choose its injective resolution $I$, apply $K(F)$, and then localize in $\mathcal{B}$. Since localization does not alter objects, the resulting object is represented by $K(F)(I)$. For an object $A\in\A$, regarded as a complex concentrated in degree zero, the classical higher derived functors satisfy $R^iF(A)=H^i(\R F(A))$; for a general complex, these are the hyper-derived functors. Analogously, if the source category has enough projectives, one constructs the left derived functor of an additive right exact functor using bounded-above projective resolutions.

However, we have so far assumed enough injective or projective objects in our categories, which in general is far from true. To remedy this we will need the more general notion in which derived functors can be constructed, that of an \emph{adapted class} (see \cite{Hartshorne-RD}).

\begin{definition}{}{}
  Let $F:\A\to\mathcal{B}$ be an additive left exact functor. A full additive subcategory $\mathcal{R}$ of $\A$ is left adapted to $F$ if the following hold:
  \begin{enumerate}
    \item every $A\in\A$ admits a monomorphism $A\hookrightarrow R$ with $R\in\mathcal{R}$;
    \item $\mathcal{R}$ is closed under finite direct sums; and
    \item $F$ sends every acyclic complex in $K^+(\mathcal{R})$ to an acyclic complex in $K^+(\mathcal{B})$.
  \end{enumerate}
  The inclusion then induces an equivalence of triangulated categories
  \[K^+(\mathcal{R})[\mathrm{Qis}^{-1}]\xrightarrow{\sim}\D^+(\A),\]
  and $\R F$ is computed by applying $F$ termwise to an $\mathcal{R}$-resolution.

  Dually, a full additive subcategory $\mathcal{S}$ of $\A$ is right adapted to an additive right exact functor $F$ if every object admits an epimorphism $S\twoheadrightarrow A$ with $S\in\mathcal{S}$, if $\mathcal{S}$ is closed under finite direct sums, and if $F$ sends every acyclic complex in $K^-(\mathcal{S})$ to an acyclic complex. Then $K^-(\mathcal{S})[\mathrm{Qis}^{-1}]\to \D^-(\A)$ is an equivalence, and termwise application to an $\mathcal{S}$-resolution computes $\L F$.
\end{definition}

For a construction on $\D^b(\A)$, one must additionally assume that every bounded complex admits a bounded adapted resolution, as follows for instance under suitable finite-homological-dimension hypotheses; bounded-below or bounded-above resolutions alone do not give this assertion.

Once an adapted class is established, the construction of the derived functor proceeds exactly as with injective or projective resolutions. Once it exists, the derived functor is independent of the choice of adapted class up to natural isomorphism \cite{Hartshorne-RD}. If $\A$ has enough injectives, the injective objects form a left adapted class for every additive left exact functor. This captures the classical fact that any two applicable resolutions of an object give the same derived functors.

\begin{example}{}{}
Since we have not given an example in a while, let us now pause to discuss $\R\hom$. Assume that $\A$ has enough injectives, fix $A\in\A$, and consider $F=\hom_\A(A,-):\A\to\mathrm{Ab}$. It is elementary that this functor is left exact but need not be exact. Nevertheless, its induced functor on complexes sends acyclic bounded-below complexes of injective objects to acyclic complexes. Its right derived functor is denoted $\R\hom(A,-):\D^+(\A)\to \D^+(\mathrm{Ab})$.

For arbitrary complexes $A$ and $B$, the total Hom complex has terms and differential
\[\hom^n(A,B)=\prod_p\hom_\A(A^p,B^{p+n}),\qquad d(f)=d_B\circ f-(-1)^n f\circ d_A.\]
With our fixed object $A$ concentrated in degree zero, the degree-$n$ cochain group reduces to $\hom_\A(A,B^n)$, but this is not generally the same as a homotopy class of chain maps. The correct relation is
\[\hom_{K(\A)}(A,B^\bullet[i])=H^i(\hom^\bullet(A,B^\bullet)).\]
Thus one must impose the cocycle condition and quotient by null-homotopies, not merely take the individual Hom groups.

Now let $B\in \D^+(\A)$ and choose a quasi-isomorphism $B\to I$ with $I$ bounded below and injective termwise. Then $\R\hom(A,B)$ is represented by $\hom^\bullet(A,I)$, and
$$
\begin{aligned}
H^i(\R\hom(A,B))&\cong H^i(\hom^\bullet(A,I))\\
&=\hom_{K^+(\A)}(A,I[i])\\
&\cong\hom_{\D^+(\A)}(A,I[i])\cong\hom_{\D^+(\A)}(A,B[i]).
\end{aligned}
$$
For objects $A,B\in\A$, these groups are $\operatorname{Ext}^i_\A(A,B)$; in particular, $\operatorname{Ext}^i_\A(A,B)\cong\hom_{\D^+(\A)}(A,B[i])$.
\end{example}

Derived categories also provide a fertile ground for spectral sequences. See for example the following result.

\begin{theorem}{Proposition 2.58, \cite{Huybrechts-DC}}{CompDerived}
  Let $F:\A\to\mathcal{B}$ and $G:\mathcal{B}\to\mathcal{C}$ be left exact functors of abelian categories. Suppose $\A$ has a left adapted class $\mathcal K_F\subset\A$ for $F$, and that $F(\mathcal K_F)$ is contained in a left adapted class $\mathcal K_G\subset\mathcal B$ for $G$. Then there is a natural isomorphism of functors $\R(G \circ F) \simeq \R G \circ \R F$ on $\D^+(\A)$.
\end{theorem}
\begin{proof}
  For $A\in\D^+(\A)$, choose a quasi-isomorphism from a representing complex to a complex $I$ all of whose terms lie in $\mathcal K_F$. By construction, $\R F(A)$ is computed by $F(I)$. Since all terms of $F(I)$ lie in $\mathcal K_G$, the same complex computes both $\R G(\R F(A))$ and $\R(G\circ F)(A)$, namely as $G(F(I))$. The roof calculus shows that the resulting isomorphism is independent of the chosen adapted resolution and is natural in $A$.
\end{proof}

To compute the classical derived functors, one uses a spectral sequence. We shall use the following bounded, convergent form of the definition.

\begin{definition}{}{}
  A cohomological spectral sequence in an abelian category consists of bigraded objects $E_r^{p,q}$ for $r\geq r_0$, differentials
  \[d_r^{p,q}:E_r^{p,q}\longrightarrow E_r^{p+r,q-r+1},\qquad d_r\circ d_r=0,\]
  and isomorphisms with the preceding homology,
  $$\alpha_r^{p,q}:E_{r+1}^{p,q}\xrightarrow{\;\cong\;}
  \frac{\ker\!\left(d_r^{p,q}:E_r^{p,q}\to E_r^{p+r,q-r+1}\right)}
  {\im\!\left(d_r^{p-r,q+r-1}:E_r^{p-r,q+r-1}\to E_r^{p,q}\right)}.$$
  A bounded convergence to objects $H^n$ consists of a finite decreasing filtration $F^pH^n$ on each $H^n$, stable values $E_\infty^{p,q}$ obtained when the incoming and outgoing differentials have vanished, and isomorphisms
  $$E_\infty^{p,q}\cong\operatorname{gr}_F^pH^{p+q}
  =F^pH^{p+q}/F^{p+1}H^{p+q}.$$
  We write $E_r^{p,q}\Longrightarrow H^{p+q}$. The spectral sequence \emph{degenerates at $E_{r_1}$} if $d_r=0$ for every $r\geq r_1$.
\end{definition}

Pointwise vanishing of the incoming and outgoing differentials gives stabilization; degeneration requires the simultaneous vanishing in the definition above. The filtration and the associated graded object are part of convergence. In the examples below the complexes and filtrations are bounded, so convergence is the standard finite-filtration convergence. Thus, under the hypotheses of Theorem \ref{theorem:CompDerived}, an adapted resolution whose image remains $G$-adapted, followed by a version of the hyperderived spectral sequence below, gives for an object $A$ of $\A$ the Grothendieck spectral sequence
\[E_2^{p,q}=R^pG(R^qF(A))\Longrightarrow R^{p+q}(G\circ F)(A),\]
with the same boundedness qualifications as in that construction.

\begin{example}{}{}
Let us consider an example from complex differential geometry, the Fr\"olicher spectral sequence (also called the Hodge-de Rham spectral sequence). Let $X$ be a compact complex manifold, and write $\mathcal A_X^{p,q}$ for the sheaf of $(p,q)$-forms. The de Rham complex decomposes as
\[\mathcal A_X^n=\bigoplus_{p+q=n}\mathcal A_X^{p,q},\qquad d=\partial+\overline\partial,\]
where $\partial:\mathcal A_X^{p,q}\to\mathcal A_X^{p+1,q}$ and $\overline\partial:\mathcal A_X^{p,q}\to\mathcal A_X^{p,q+1}$. With vertical differential $(-1)^p\overline\partial$, these sheaves form a double complex whose total complex is $(\mathcal A_X^\bullet,d = \partial + (-1)^p \overline{\partial})$.

For each fixed $p$, the Dolbeault complex is a fine resolution
$$0\longrightarrow\Omega_X^p\longrightarrow\mathcal A_X^{p,0}
\xrightarrow{\overline\partial}\mathcal A_X^{p,1}
\xrightarrow{\overline\partial}\cdots,$$
and Dolbeault's theorem gives $H^q(X,\Omega_X^p)\cong H_{\overline\partial}^{p,q}(X)$. The complex Poincar\'e lemma identifies the total smooth de Rham complex with a fine resolution of the constant sheaf $\underline{\C}_X$, so its hypercohomology computes $H^{p+q}(X,\C)$.

Filter the total complex $A_X^\bullet : = \Gamma(X,\cA_x^\bullet)$ by the first degree:
\[F^pA_X^n=\bigoplus_{\substack{r\geq p\\r+s=n}} A_X^{r,s}.\]
Then $\operatorname{gr}_F^pA_X^\bullet$ is the Dolbeault complex $A_X^{p,\bullet-p}$. The zeroth differential is $\overline\partial$, and the differential on the first page is induced by $\partial$. Consequently,
\[E_1^{p,q}=H^q(X,\Omega_X^p)\Longrightarrow H_{\mathrm{dR}}^{p+q}(X;\C)\cong H^{p+q}(X,\C).\]
If $X$ is compact K\"ahler, the $\partial\overline\partial$-lemma gives degeneration at $E_1$ and the Hodge decomposition
\[H^n(X,\C)\cong\bigoplus_{p+q=n}H^q(X,\Omega_X^p).\]
\end{example}

\begin{example}{}{}
For an example closer to algebraic geometry, let $A$ be a bounded complex in an abelian category with enough injectives and let $F$ be left exact. A Cartan--Eilenberg resolution $C$ of $A$ has $C^{p,q}=0$ for $q<0$, is an injective resolution of $A^p$ in each horizontal degree $p$, and induces injective resolutions of the boundary, cycle, and cohomology objects. More precisely, the boundary--cycle--cohomology short exact sequences, including $0\to B^p\to Z^p\to H^p\to0$ and $0\to Z^p\to A^p\to B^{p+1}\to0$, lift to short exact sequences which are split in each fixed vertical degree $q$. Applying $F$ termwise and filtering the total complex gives the convergent hyperderived spectral sequence
\[E_1^{p,q}=R^qF(A^p)\Longrightarrow H^{p+q}(\R F(A)).\]

We apply this to a smooth connected complex projective curve $X$ which is the complete intersection of a quadric and a cubic hypersurface in $\P^3$. Write $i:X\hookrightarrow\P^3$ for the inclusion. Since $X$ is a curve, Serre duality reduces the calculation of its Hodge numbers to the cohomology of $\O_X$. The Koszul resolution is
$$0\longrightarrow\O_{\P^3}(-5)\longrightarrow\O_{\P^3}(-2)\oplus\O_{\P^3}(-3)
\longrightarrow\O_{\P^3}\longrightarrow i_*\O_X\longrightarrow0.$$
Let $A$ be the three-term Koszul complex, with $A^0=\O_{\P^3}$, $A^{-1}=\O_{\P^3}(-2)\oplus\O_{\P^3}(-3)$, $A^{-2}=\O_{\P^3}(-5)$, and all other terms zero. Thus $A\simeq i_*\O_X$ in the derived category, where $i_*\O_X$ is viewed as a sheaf on $\P^3$ (the extension by zero).

For $F=\Gamma(\P^3,-)$, the hyperderived spectral sequence is
$$E_1^{p,q}=H^q(\P^3,A^p)\Longrightarrow
\mathbb H^{p+q}(\P^3,A)\cong H^{p+q}(X,\O_X).$$
The line-bundle cohomology needed for the calculation is
\[H^q(\P^3,\O(-2))=H^q(\P^3,\O(-3))=0\qquad(0\leq q\leq3),\]
\[H^0(\P^3,\O)=\C,\qquad H^q(\P^3,\O)=0\quad(q>0),\]
and, by Serre duality,
\[\dim H^3(\P^3,\O(-5))=\dim H^0(\P^3,\O(1))=4,\]
with the other cohomology groups of $\O(-5)$ zero. Hence the only nonzero entries are in bidegrees $(0,0)$ and $(-2,3)$, of dimensions $1$ and $4$ and total degrees $0$ and $1$, respectively. The resulting $E_1$ page is as follows (entries not listed are zero).

  \begin{center}
    \begin{sseqdata}[ name = completeintersection, cohomological Serre grading, classes = {draw = none }]
  \class["1"](0,0)
  \class["0"](0,1)
  \class["0"](0,2)
  \class["0"](0,3)
  \class["0"](-1,0)
  \class["0"](-1,1)
  \class["0"](-1,2)
  \class["0"](-1,3)
  \class["0"](-2,0)
  \class["0"](-2,1)
  \class["0"](-2,2)
  \class["4"](-2,3)
  \d1(-1,0)
  \d1(-2,0)
  \d1(-1,1)
  \d1(-2,1)
  \d1(-1,2)
  \d1(-2,2)
  \d1(-1,3)
  \d1(-2,3)
  \end{sseqdata}
  {\ifdefined\MathCollectFalse\MathCollectFalse\fi
  \tikzset{alt={First page of the hyperderived spectral sequence for the complete-intersection curve. The only nonzero entries are 1 at (0,0) and 4 at (-2,3); all differentials vanish for degree reasons.}}
  \printpage[ name = completeintersection, page = 1 ]}
  \end{center}

All differentials vanish for degree reasons, not only the arrows drawn on this page. For example, $d_2$ out of $(-2,3)$ has target $(0,2)=0$, and every other differential of degree $r\geq1$ has either its source or its target outside the support. Thus the spectral sequence degenerates at $E_1$. Summing along total degrees gives
\[h^0(X,\O_X)=1,\qquad h^1(X,\O_X)=4.\]
Adjunction gives $\omega_X\cong\O_X(1)$, so $X$ has arithmetic genus $4$. Serre duality and the Hodge decomposition then yield
\[h^{0,0}=h^{1,1}=1,\qquad h^{1,0}=h^{0,1}=4,\]
as expected for a non-hyperelliptic canonical curve of genus $4$ in its canonical embedding.
\end{example}

Now let $X$ be a scheme, and let $\Gamma(X,-):\O_X\text{-Mod} \to \Gamma(X,\O_X)\text{-Mod}$ be the global sections functor. We know that the injective sheaves are an adapted class, and so we can derive this to get the right derived functor $\R\Gamma(X,-)$, along with $H^n(X,\F) = R^n \Gamma(X,\F) = H^n (\R\Gamma(X,\F))$.

\begin{example}{}{}
Let $f: X \to Y$ be a morphism of schemes. Then the composition of functors is $\Gamma(Y,-) \circ f_*(-) = \Gamma(X,-)$, and we find that the composition of derived functors, by the previous theorem, is \[\R\Gamma(Y,-) \circ \R f_*(-) \cong \R\Gamma(X,-).\] The corresponding spectral sequence to compute both sides is \[E_2^{p,q} = H^p(Y,R^qf_* \F) \implies H^{p+q}(X,\F),\] and this is a special case of the Leray spectral sequence.
\end{example}

\subsection{Derived Categories of Sheaves}

Now let us specialize to the situation that we are interested in. $X$ is now a smooth quasi-projective variety, and we will focus on the abelian categories of coherent and quasi-coherent sheaves. In general however we will mostly be interested in the coherent case, as $\D(\qcoh X)$ is usually too big. Specifically, we would like to work with $\D^b(\coh X)$, the bounded derived category of coherent sheaves; for convenience let us introduce the shorthand $\D^b(\coh X) = \D^b(X)$. There are a few immediate problems however, namely injective objects are typically quasi-coherent\footnote{They might not even be quasi-coherent actually, and so a completely rigorous treatment would have us prove Proposition \ref{proposition:DCEmbedding} below in the context of quasi-coherent sheaves. That is, the fully faithful inclusion $\D^b(\qcoh X) \to \D (\O_X\text{-Mod})$ is an equivalence with the subcategory of complexes of $\O_X$-modules with bounded quasi-coherent cohomology sheaves.}, and we cannot take unbounded injective resolutions. For this reason we will first work with $\D(\qcoh X)$, the unbounded derived category of quasi-coherent sheaves. The idea is then to ``approximate" the category of coherent sheaves by a particularly nice subcategory of $\D(\qcoh X)$, denoted $\D^b_{\mathrm{coh}}(\qcoh X)$ where an object is a complex of quasi-coherent sheaves, and each cohomology sheaf $\mathscr{H}^i(\F)$ is coherent and $\mathscr{H}^i(\F) =0$ for $|i| \gg 0$. There is a natural triangulated functor $\D^b(\coh X) \to \D^b_{coh}(\qcoh X)$. On a noetherian scheme this is fully faithful and, by Proposition \ref{proposition:DCEmbedding}, an equivalence.

\begin{proposition}{Proposition 3.5, \cite{Huybrechts-DC}}{DCEmbedding}
  Let $X$ be a noetherian scheme. The natural functor $\D^b(X) \to \D^b(\qcoh X)$ is a fully faithful triangulated functor. It defines an equivalence with the full triangulated subcategory $\D^b_{coh}(\qcoh X)$ of complexes with bounded coherent cohomology sheaves.
\end{proposition}

\noindent Note that the cohomology sheaves $\mathscr{H}^i(A^\bullet)$, which are the cohomology of a complex of sheaves, are not the same as the \emph{sheaf cohomology} of a scheme $X$, $H^i(X,A)$.
\begin{proof}
  First note that by truncation, we may treat a complex in $\D(\qcoh X)$ with bounded cohomology as a complex which is actually bounded. Thus we assume such a complex in $\D^b(\qcoh X)$ as such.

  For full faithfulness, represent a morphism in the larger derived category by a roof. The quasi-isomorphism in the roof has bounded coherent cohomology, so the approximation argument below replaces its source by a bounded coherent complex and gives a roof in $\D^b(\coh X)$. Applying the same replacement to a common refinement of two roofs proves fullness and faithfulness. We therefore need to prove essential surjectivity onto $\D^b_{coh}(\qcoh X)$.

  We first use the following fact: if $\mathcal G\to\F$ is a surjection from a quasi-coherent sheaf to a coherent sheaf, there is a coherent subsheaf $\mathcal G'\subseteq\mathcal G$ whose image is still all of $\F$.

  Let $\mathcal G$ be a bounded complex of quasi-coherent sheaves with coherent cohomology sheaves. Since $\mathcal G$ is bounded, $\mathcal G^i=0$ for $i$ sufficiently large. Inductively, suppose $\mathcal G^i$ is coherent for all $i>r$. Then $\im d^r\subseteq\mathcal G^{r+1}$ is coherent. Choose a coherent subsheaf $\F_1^r\subseteq\mathcal G^r$ with $d^r(\F_1^r)=\im d^r$. The surjection $\ker d^r\to\mathscr H^r(\mathcal G)$ likewise gives a coherent subsheaf $\F_2^r\subseteq\ker d^r$ mapping onto $\mathscr H^r(\mathcal G)$.

  Now take the \emph{internal sum}
  \[\F^r:=\F_1^r+\F_2^r\subseteq\mathcal G^r,\]
  which is coherent. Form a subcomplex $\widetilde{\mathcal G}\subseteq\mathcal G$ by replacing only the two terms
  $$\widetilde{\mathcal G}^r=\F^r,\qquad
  \widetilde{\mathcal G}^{r-1}=(d^{r-1})^{-1}(\F^r),$$
  with the restricted differentials; all other terms remain unchanged. The terms in degrees greater than $r-1$ are now coherent; in this way, we replace $\cG$ by a complex of coherent sheaves.

  The inclusion $\widetilde{\mathcal G}\hookrightarrow\mathcal G$ is a quasi-isomorphism. In degree $r-1$ the cycles and boundaries are unchanged, since a cycle in $\mathcal G^{r-1}$ automatically lies in the preimage of $\F^r$. In degree $r$, the sheaf $\F_2^r$ gives surjectivity on cohomology, while the preimage construction gives injectivity: a cycle in $\F^r$ which is a boundary from $\mathcal G^{r-1}$ is also a boundary from $(d^{r-1})^{-1}(\F^r)$. In degree $r+1$ the cycles are unchanged and the boundaries are unchanged because
  \[d^r(\F^r)=d^r(\F_1^r)+d^r(\F_2^r)=\im d^r.\]
  All other cohomology sheaves manifestly agree. Induction therefore produces a bounded complex of coherent sheaves quasi-isomorphic to $\mathcal G$.
\end{proof}

On a regular finite-dimensional scheme, every bounded complex with coherent cohomology is perfect. More generally, a \emph{perfect complex} is one which is Zariski-locally isomorphic (in the derived category) to a bounded complex of locally free sheaves of finite rank. If it is globally isomorphic to such a complex, we say it is \emph{strictly perfect}. In our regular quasi-projective setting, finite locally free resolutions exist globally, so the bounded coherent complexes used later have strictly perfect representatives. On general schemes, especially singular ones, the full subcategory $\D_{\mathrm{perf}}(X)$ of perfect complexes is often preferable to $\D^b(\coh X)$.

\begin{proposition}{}{}
  On an affine variety $X$, the category $\qcoh X$ has both enough projectives and injectives.
\end{proposition}
\begin{proof}
  It is well known (see for example Corollary II.5.5 in \cite{Hartshorne-AG}) that on an affine scheme $X = \spec A$, $\qcoh X$ is equivalent to the category $A$-Mod. Since this category always has enough projectives and injectives (see \cite{Weibel-HA}), we are done.
\end{proof}

The above result will help us only to some extent as we will later focus on the (equivariant) derived category of $\C^2$, but it is not true that the resolution of $\C^2/G$ is affine. So we will still need to worry about finding appropriate adapted classes to derive all of our functors.

\paragraph{Direct Images (Pushforward)}

Throughout this paragraph, let $f:X\to Y$ be a quasi-compact, quasi-separated (qcqs) morphism, and assume $X$ is noetherian of finite dimension. Then $f_*$ preserves quasi-coherent sheaves, and injective resolutions give
\[\R f_*:\D^+(\qcoh X)\longrightarrow\D^+(\qcoh Y).\]
For a quasi-coherent sheaf $\F$, the higher direct image $R^if_*\F$ is the sheafification of the presheaf
\[V\longmapsto H^i(f^{-1}V,\F),\qquad V\subseteq Y\ \text{open}.\]
Grothendieck vanishing gives $R^if_*\F=0$ for $i>\dim X$. This applies to complexes as well, as for a bounded complex $A$, the spectral sequence
\[E_1^{p,q}=R^qf_*(A^p)\Longrightarrow R^{p+q}f_*(A)\]
has only finitely many nonzero rows and columns. Hence $\R f_*$ restricts to bounded derived categories:
\[\R f_*:\D^b(\qcoh X)\longrightarrow\D^b(\qcoh Y).\]

If, in addition, $f$ is proper and $Y$ is locally noetherian, then each $R^if_*\F$ is coherent for every coherent sheaf $\F$ (\href{https://stacks.math.columbia.edu/tag/02O5}{Stacks (02O5)}). Together with the boundedness argument above, this gives
\[\R f_*:\D^b(X)\longrightarrow\D^b(Y).\]

Another useful adapted class on the category of $\O_X$-modules is the class of flasque sheaves. It is preserved by pushforward and satisfies the adapted-class axioms for $f_*$. Applying this to the structure morphism, $f:X\to\spec\C$, we recover the Leray spectral sequence \[\R\Gamma(Y,-) \circ \R f_*(-) \cong \R\Gamma(X,-).\] The corresponding spectral sequence to compute both sides is \[E_2^{p,q} = H^p(Y,R^qf_* \F) \implies H^{p+q}(X,\F),\] as we saw in the previous section.

\paragraph{Hom}
For an $\O_X$-module $\F$, the internal hom $\shom(\F,-)$ is left exact on $\O_X$-modules, so its right derived functor exists on bounded below derived categories of $\O_X$-modules, with cohomology sheaves
$$\mathscr H^i(\R\shom(\F,\E))=
\sext^i_{\O_X}(\F,\E).$$
If $X$ is noetherian and $\F$ is coherent, sheaf hom preserves quasi-coherence and we retain the functor
\[\R\shom(\F,-):\D^+(\qcoh X)\longrightarrow\D^+(\qcoh X).\]
For coherent $\F$ and $\E$, the sheaves $\sext^i(\F,\E)$ are coherent. For arbitrary quasi-coherent $\F$, the derived target need not have coherent cohomology.

If $X$ is a regular variety of dimension $n$, its local rings have global dimension at most $n$, so for coherent sheaves
\[\sext^i_{\O_X}(\F,\E)=0\qquad(i>n).\]
On a smooth quasi-projective variety, finite locally free resolutions combine this vanishing with coherence to give, for $\F\in\D^b(X)$,
\[\R\shom(\F,-):\D^b(X)\longrightarrow\D^b(X).\]
The derived dual is $\F^\vee=\R\shom(\F,\O_X)$.

\paragraph{Tensor}
For any two bounded complexes $\mathcal M$ and $\mathcal N$ in $C^b(\qcoh X)$, their tensor product has
$$(\mathcal M\otimes\mathcal N)^i=\bigoplus_{j+k=i}\mathcal M^j\otimes\mathcal N^k,\qquad
d^i(x^j\otimes y^k)=d_{\mathcal M}(x^j)\otimes y^k+(-1)^j x^j\otimes d_{\mathcal N}(y^k).$$
This is the standard Koszul sign convention.

On a smooth quasi-projective variety, every coherent sheaf has a finite locally free resolution. Since locally free sheaves are flat, these resolutions give the derived tensor product
\[\tens{\L}:\D^b(X)\times\D^b(X)\longrightarrow\D^b(X).\]
The (negative) higher cohomology sheaves of this construction are the Tor sheaves. The standard total-complex resolutions also give its commutativity and associativity isomorphisms.

\paragraph{Pullback}

The functor $f^*:\coh Y\to\coh X$ is $\F\mapsto f^{-1}\F\otimes_{f^{-1}\O_Y}\O_X$. Since $f^{-1}$ is exact, only the tensor product must be derived. When $Y$ is regular and quasi-projective, finite locally free resolutions therefore give
\[\L f^*:\D^b(Y)\longrightarrow\D^b(X).\]
On derived categories of $\O$-modules, and on quasi-coherent derived categories with the usual qcqs conventions, the derived adjunction is $\L f^*\dashv\R f_*$. In our smooth quasi-projective setting, if $f$ is proper then both functors preserve the bounded coherent categories: regularity of $Y$ supplies the finite locally free resolutions for $\L f^*$, and the proper-coherence argument above supplies the preservation for $\R f_*$. Thus the same adjunction restricts to these bounded coherent categories.

\subsubsection{Compatibilities}
There are many compatibilities between all of the derived functors we have given so far; indeed many of these are referred to as ``magic formulas" of the derived category. Of all, by far the most important ones are that of cohomological flat base change, the projection formula, and Grothendieck-Verdier duality. In this section we will simply give their statements; any proofs will be delayed until we discuss the equivariant setting (as the results there generalize these by taking the trivial group). As such this section is mainly intended as a reference, but we have tried to be clear as to how one would use these compatibilities in practice.

\begin{proposition}{Cohomological flat base change}{FlatBaseChange}
  Consider a cartesian square of algebraic varieties
  \begin{center}
    \begin{tikzcd}[alt={Cartesian base-change square: X times_S S-prime maps by f-bar to S-prime and g-bar to X; the right and bottom maps are f from X to S and g from S-prime to S.}]
X \times_S S' \arrow[d, "\bar f"] \arrow[r, "\bar g"] & X \arrow[d, "f"] \\
S' \arrow[r, "g"] & S
\end{tikzcd}
  \end{center}
  with $f$ qcqs. For $\mathcal M\in\D_{\mathrm{qcoh}}(\O_X)$, the derived category of complexes with quasi-coherent cohomology, there is a natural base-change morphism
  \[\L g^*\R f_*\mathcal M\longrightarrow\R\bar f_*\L\bar g^*\mathcal M.\]
  It is an isomorphism when the square is Tor independent over $S$; in particular, this holds if either $f$ or $g$ is flat.
\end{proposition}

We will not prove this here. The canonical arrow and the Tor-independent isomorphism are proved in \href{https://stacks.math.columbia.edu/tag/08IB}{Stacks (08IB)}. 

\begin{proposition}{Projection formula}{ProjectionFormula}
  Let $f:X\to Y$ be qcqs. For $\mathcal M\in\D_{\mathrm{qcoh}}(\O_X)$ and $\mathcal N\in\D_{\mathrm{qcoh}}(\O_Y)$, there is a functorial morphism
  $$\R f_*\mathcal M\tens{\L}\mathcal N\longrightarrow
  \R f_*(\mathcal M\tens{\L}\L f^*\mathcal N),$$
  and it is an isomorphism.
\end{proposition}

For a proof in these hypotheses, see \href{https://stacks.math.columbia.edu/tag/08EU}{Stacks (08EU)}. The more familiar version in which $\mathcal N$ is perfect also follows by reduction to the classical projection formula.

Let us illustrate these compatibilities with the product over $\spec\C$,
\[X\xleftarrow{\pi_X}X\times Y\xrightarrow{\pi_Y}Y,\]
with structure maps $s_X:X\to\spec\C$ and $s_Y:Y\to\spec\C$. The projections are flat, so ordinary pullback agrees with derived pullback; nevertheless, we retain the derived notation. For $\F\in\D^b(X)$ and $\E\in\D^b(Y)$, the exterior tensor product is $\L\pi_X^*\F\tens{\L}\L\pi_Y^*\E$. Both factors have quasi-coherent cohomology, and the cartesian square relating $\pi_X,\pi_Y,s_X,s_Y$ is Tor independent. The projection formula followed by base change therefore gives
$$\R\pi_{Y*}(\L\pi_X^*\F\tens{\L}\L\pi_Y^*\E)
\simeq\R\pi_{Y*}\L\pi_X^*\F\tens{\L}\E
\simeq\L s_Y^*\R s_{X*}\F\tens{\L}\E.$$
Applying $\R s_{Y*}$ and using the projection formula for $s_Y$ now gives the K\"unneth isomorphism
$$\R\Gamma(X\times Y,\L\pi_X^*\F\tens{\L}\L\pi_Y^*\E)
\simeq\R\Gamma(X,\F)\tens{\L}\R\Gamma(Y,\E).$$
Since these values lie in $\D(\mathrm{Vect}_{\C})$, the derived tensor product on the right is the ordinary tensor product of complexes of vector spaces.

As we mentioned earlier, there are many other compatibilities between  derived functors (the interested reader can consult \cite{Huybrechts-DC} for more), but the last result we want to discuss is that of duality. Recall the classical statement of Serre duality:

\begin{theorem}{Serre Duality, \cite{Hartshorne-AG}, Theorem III.7.6}{}
  Let $X$ be a projective scheme of dimension $n$ over an algebraically closed field $k$, let $\omega^{\circ}_X$ be a dualizing sheaf on $X$, and $\O_X(1)$ a very ample sheaf on $X$. For all $i \geq 0$ and $\F$ coherent on $X$, there are natural functorial maps
  \[\theta^i:\operatorname{Ext}^i(\F,\omega^\circ_X)\longrightarrow H^{n-i}(X,\F)^*\]
  such that the following are equivalent:
  \begin{enumerate}
    \item $X$ is Cohen--Macaulay and equidimensional,
    \item for any locally free sheaf $\F$ on $X$, $H^i(X,\F(-q))=0$ for $i<n$ and $q$ large enough, and
    \item the maps $\theta^i$ are isomorphisms for all $i\geq0$ and $\F$ coherent.
  \end{enumerate}
\end{theorem}

Now let us put Serre duality in derived form. Let $X$ be a smooth projective $k$-variety of dimension $n$, with canonical sheaf $\omega_X$, and let $\F\in\D^b(X)$. Since $\F$ is perfect, derived hom--tensor adjunction gives
$$\R\shom_{\O_X}(\F,\omega_X[n])\simeq
\F^\vee\tens{\L}\omega_X[n].$$
Taking global sections and using Serre duality gives
\[\hom_{\D^b(X)}(\F,\omega_X[n])\cong\mathbb H^0(X,\F)^*,\]
where $\mathbb H^i$ denotes hypercohomology. For a complex, $\hom_{\D^b(X)}(\O_X,\F[i])=\mathbb H^i(X,\F)$; for a sheaf concentrated in degree zero, this is ordinary sheaf cohomology. More generally, shifting the preceding isomorphism yields
$$\mathbb H^i(X,\F^\vee\tens{\L}\omega_X)
\cong\mathbb H^{n-i}(X,\F)^*.$$
If $\F$ is a coherent sheaf in degree zero, the right-hand side is $H^{n-i}(X,\F)^*$. Compactly, and without any index ambiguity,
$$\R\Gamma(X,\F^\vee\tens{\L}\omega_X[n])\simeq
\R\hom_k(\R\Gamma(X,\F),k).$$
Note in this last line, the dualizing complex $\omega_X^\bullet = \omega_X[n]$ is distinct from the dualizing sheaf.

A vast generalization of this is due to Grothendieck and Verdier. At the time there was great interest in formulating a relative version of Serre duality. Indeed the absolute version looks a little like an adjunction, and if you forget the indices and treat Ext as Hom, then it \emph{looks like} an isomorphism \[\hom (\R f_* \F, \E) \to \hom (\F, f^! \E).\] The trouble is of course to make this intuition meaningful. Grothendieck announced at his ICM talk that such a thing could be done, but the necessary homological algebra had not yet been developed. This was the original motivation for the derived category. There is a lot to say here, so we will just give the result and refer to \cite{Neeman} for a modern proof.

\begin{theorem}{Grothendieck--Verdier duality}{GrothDual}
  Let $f:X\to Y$ be a proper morphism of schemes of finite type over a field. Assume that $f$ has finite Tor-dimension. Then $\R f_*$ has a right adjoint $f^!$ on the bounded derived categories with coherent cohomology. Thus, for $\F\in\D^b(X)$ and $\E\in\D^b(Y)$, there is a natural isomorphism
  $$\hom_{\D^b(Y)}(\R f_*\F,\E)\cong
  \hom_{\D^b(X)}(\F,f^!\E).$$
  Moreover, the sheafified comparison morphism
  $$\R f_*\R\shom_{\O_X}(\F,f^!\E)\longrightarrow
  \R\shom_{\O_Y}(\R f_*\F,\R f_*f^!\E)$$
  composed with the morphism induced by the counit $\R f_*f^!\E\to\E$,
  $$\R\shom_{\O_Y}(\R f_*\F,\R f_*f^!\E)\longrightarrow
  \R\shom_{\O_Y}(\R f_*\F,\E),$$
  is an isomorphism, functorially in $\F$ and $\E$.
\end{theorem}

The counit $\R f_*f^!\E\to\E$ is the relative trace map in this formulation. For example, if $f$ is smooth and proper of relative dimension $n$, then
\[f^!\E\simeq\L f^*\E\tens{\L}\omega_{X/Y}[n],\]
where $\omega_{X/Y}$ is the relative canonical sheaf; see \href{https://stacks.math.columbia.edu/tag/0BRT}{Stacks (0BRT)}.

\subsubsection{DG Categories}
A triangulated derived category need not have arbitrary limits or colimits; kernels and cokernels need not exist, cones are not functorial, and the triangulated structure alone does not encode homotopy-coherent gluing data. This does not prohibit local derived computations: many things are computed locally. The missing information is instead higher coherence, and dg enhancements provide one way to retain it.

Naively, we went too far in our construction of the derived category. By passing to the homotopy category $K^*(\cA)$, the quotient of null-homotopic maps essentially kills this requisite higher coherent data. Specifically, recall that for complexes $A$ and $B$ in an abelian category $\A$, define the morphism complex by
\[\hom^n(A,B)=\prod_m\hom_{\A}(A^m,B^{m+n}),\]
with differential on a degree $n$ morphism $f = (f^i:A^i \to B^{i+n})$ given by
\[d(f)=d_B\circ f-(-1)^n f\circ d_A.\]
Its degree $n$ cycles are degree $n$ chain morphisms and its boundaries give chain homotopies, so
\[H^n(\hom^\bullet(A,B))\cong\hom_{K(\A)}(A,B[n]).\]
In particular, $H^0$ is $\hom_{K(\A)}(A,B)$. The idea of a DG enhancement of the derived category is to keep this morphism complex in its entirety, rather than just $H^0$. 

A dg category over a commutative ring is a category enriched over complexes of modules over that ring. It has an associated homotopy category $H^0(C)$ with the same objects and morphism groups $H^0(C(A,B))$. If $C=\mathcal C(R\text{-Mod})$ is the dg category of complexes, then $H^0(C)=K(R\text{-Mod})$. A dg \emph{enhancement} of a triangulated category $T$ is a pretriangulated dg category $C$ together with a triangulated equivalence $H^0(C)\simeq T$.

Quasi-coherent and coherent derived categories on schemes possess natural dg enhancements. For quasi-projective schemes, Lunts--Orlov prove uniqueness results, under the hypotheses of their theorem, for the unbounded quasi-coherent derived category, perfect complexes, and the bounded coherent derived category \cite{LuntsOrlov-Uniqueness}. Such uniqueness does not say that an arbitrary triangulated functor lifts to a dg functor. Recent results of Canonaco, Neeman, and Stellari \cite{CanNeeStell-UniquenessEnhancements} have extended uniqueness to all variants of derived categories of abelian categories.

Let us examine some more details. Let $\mathcal C(\qcoh X)$ be the dg category of unbounded complexes. Write $\mathcal A(\qcoh X)$ for its full dg subcategory of acyclic complexes. The Keller--Drinfeld dg quotient is
\[\mathcal D(\qcoh X):=\mathcal C(\qcoh X)/\mathcal A(\qcoh X).\]
This quotient is an enhancement of $\D(\qcoh X)$: its $H^0$ is the derived category \cite{Keller-DerivingDG,Drinfeld-DGQuotients}. Within the dg setting, derived Morita theory describes suitable continuous dg functors by bimodules, and in geometric situations by kernels \cite{Toen-DerivedMorita}. There is also Orlov's triangulated representability theorem (which we will see later) with stronger hypotheses: a fully faithful exact functor between the bounded coherent derived categories of smooth projective varieties is an integral transform, with kernel unique up to isomorphism \cite{Orlov}; see also Theorem 5.14 of \cite{Huybrechts-DC}.

By contrast, an arbitrary exact triangulated functor need not come from a kernel. Rizzardo--Van den Bergh--Neeman constructed such a non-Fourier--Mukai functor between bounded derived categories of smooth projective varieties \cite{RizzardoVdBNeeman-NonFM}. Thus enhancements give homotopy-coherent formulations and derived Morita tools, but neither their existence nor their uniqueness justifies representability for every triangulated functor.

\section{Equivariant Sheaves}

\AddToHook{env/tikzcd/begin}{\MathCollectFalse}

We would now like to turn our attention to the equivariant setting.

There are several references to this material. An introduction to this material, on which the first part of the following discussion is based, can be found in \cite{Bartocci-FM}. A more serious introduction in the topological case with constructible sheaves can be found in \cite{BernLunts}, and a good introduction to equivariant sheaves can be found in the introduction to Chapter 5 in \cite{ChrissGinzburg}; we use all of these resources heavily. In perhaps more modern language one would use quotient stacks here, but we have elected to stay as concrete as possible, at the expense of a bit of tedium in some instances.

Let $G$ be an algebraic group (see Definition \ref{definition:AlgGroup}) and let $X$ be a smooth quasi-projective complex variety. We denote by $m:G \times G \to G$ and $e:\spec \C \to G$ the multiplication and identity maps, respectively, and by $s:X \to \spec \C$ the structure map. Now endow $X$ with a $G$-action, so that it is a $G$-variety in the sense of Definition \ref{GVariety}. If $g \in G$ is a closed point, we also regard it as the composition $X \cong \{g\} \times X \to G \times X \overset{\sigma}{\to}X$.

We now want to discuss what it means for a sheaf to be equivariant. Typically when one wants to study equivariant objects on a space $X$, it is equivalent to studying the corresponding non-equivariant objects on $X/G$ (or $[X/G]$). In our case however, with $X$ a variety and $G$ an algebraic group, such a quotient may not exist or be nice. So in order to try and capture this, we need to be more creative. Let us try to motivate equivariant sheaves in terms of descent theory \cite{FGAexplained}.

Consider the following problem: given an algebraic variety $X$, and an open affine cover $U_i$, with sheaves $\mathcal{S}_i$ on each $U_i$, when is there a global sheaf $\F$ on $X$ such that $\F|_{U_i} \cong \mathcal{S}_i$? Suppose for a moment that such a sheaf existed. Then on the intersections, $\F|_{U_i \cap U_j} \cong \F|_{U_j \cap U_i}$, and so it is certainly a necessary condition that we are equipped with isomorphisms $\phi_{ij}:\mathcal{S}_i|_{U_i \cap U_j} \to \mathcal{S}_{j}|_{U_i\cap U_j}$.

This by itself isn't enough to furnish such an $\F$ however, as the definition of a sheaf requires one to factor restrictions through two maps. In addition the isomorphisms above should be transitive with respect to triple intersections (so that if we were to specify an equivalence relation, we would actually get one). Hence another issue lies in the triple intersections. On $U_{ijk} = U_i \cap U_j \cap U_k$, we see that $\mathcal{S}_i|_{U_{ijk}}$, $\mathcal{S}_j|_{U_{ijk}}$, and $\mathcal{S}_k|_{U_{ijk}}$ are all pairwise isomorphic, forming the triangle:

\begin{center}
  \begin{tikzcd}[alt={Descent cocycle triangle: the restrictions of S_i, S_j, and S_k to the triple overlap are connected by phi_ij, phi_ik, and phi_jk; composition of phi_ij with phi_jk equals phi_ik.}]
\mathcal{S}_i|_{U_{ijk}} \arrow[rr, "\phi_{ij}"] \arrow[rd, "\phi_{ik}"'] &                                              & \mathcal{S}_j|_{U_{ijk}} \arrow[ld, "\phi_{jk}"] \\
                                                                 & \mathcal{S}_k|_{U_{ijk}} &
\end{tikzcd}
\end{center}

We would like this triangle to commute, i.e., $\phi_{jk} \circ \phi_{ij} = \phi_{ik}$ on $U_{ijk}$. Then once we have these two conditions enforced, it is a straightforward exercise to show that $\F$ can be constructed (see for example, \cite{Hartshorne-AG}).

Let's now try to rephrase these conditions in a more relative setting. Consider the variety (no longer irreducible), $X' = \coprod U_i$, and let $\pi:X' \to X$ be the map which is the inclusion on each $U_i$. Now it should be clear that to give a sheaf $\mathcal{S}_i$ on each $U_i$ as above, this is the same as giving a single sheaf $\mathcal{S}$ on $X'$. The question can now be rephrased as: does there exist a sheaf (of say, $\O_X$-modules) $\F$ on $X$, such that $\pi^*\F \cong \mathcal{S}$. Now the fiber product $X' \times_X X' = \coprod U_i \cap U_j$, and so if $p_1$ and $p_2$ are the respective projections, the double intersection property can be rephrased as a given isomorphism $\phi:p_1^*\mathcal S\xrightarrow{\sim}p_2^*\mathcal S$. Similarly, the triple product is $X' \times_X X' \times_X X' = \coprod U_i \cap U_j \cap U_k$. Denoting by $p_{ij}$ the projection onto the $i$th and $j$th factors, the triple intersection property asks that
\[p_{13}^*\phi=p_{23}^*\phi\circ p_{12}^*\phi,\]
where the upper asterisk indicates pullback on sheaves. This condition is called the cocycle condition.

A pair $(\mathcal S,\phi)$, where $\mathcal S$ is quasi-coherent on $X'$ and $\phi$ satisfies the cocycle condition, is called a sheaf with descent data. A morphism $(\mathcal S,\phi)\to(\mathcal T,\psi)$ is a morphism $\mathcal S\to\mathcal T$ compatible with $\phi$ and $\psi$ on $X'\times_XX'$. Grothendieck's theorem generalizes this beyond simple gluing applications: for an fpqc cover $f:X'\to X$, the category of quasi-coherent sheaves on $X$ is equivalent to the category of quasi-coherent sheaves on $X'$ equipped with descent data. For an equivariant sheaf, the idea is to mimic this procedure. If we now let $\F$ be a sheaf of $\O_X$-modules, then we have the following definition.

\begin{definition}{}{EqSheaf}
  Let $G$ be an algebraic group acting on a variety $X$ via the action map $\sigma:G \times X \to X$, and consider the following diagram:
  \begin{center}
    \begin{tikzcd}[alt={Equivariant-sheaf action diagram: G times G times X maps to G times X by m times identity, by the projection pi_23, and by identity times sigma; G times X then maps to X by sigma and by the projection pi_2.}]
G \times G \times X \arrow[rr, "m \times \text{id}", bend left] \arrow[rr, "\pi_{23}", bend right] \arrow[rr, "\text{id} \times \sigma"] &  & G \times X \arrow[r, "\sigma", bend left] \arrow[r, "\pi_2"', bend right] & X.
\end{tikzcd}
  \end{center}
  Then an equivariant sheaf $\F$ is a pair consisting of a sheaf $\F$ of $\O_X$-modules on $X$ and an isomorphism $\psi: \sigma^* \F \to \pi_2^* \F$ subject to the cocycle condition \[(m \times \text{id})^*(\psi) = \pi_{23}^*(\psi) \circ (\text{id} \times \sigma)^*(\psi).\]
  If $\F$ is coherent, then this is referred to as a $G$-equivariant coherent sheaf, and we call the resulting category of $G$-equivariant coherent sheaves $\coh_G X$ (or $\qcoh_G X$ if we are dealing with quasi-coherent sheaves).
\end{definition}

The structure sheaf $\O_X$ and canonical sheaf $\omega_X$ (when defined) are always $G$-equivariant, for the simple reason that $G$ acts by automorphisms, and both $\O_X$ and $\omega_X$ are intrinsic to the variety itself. The situation in general can be complex, so to greatly simplify the discussion let us now assume that the group $G$ is finite (in practice many of the things we discuss work when the group scheme is \emph{discrete}), made algebraic as a constant group scheme. In this case, denote by $g \times \operatorname{id}$ the composition $X \cong \{g\} \times X \to G \times X$, and note that per our notation above, $\sigma \circ (g \times \operatorname{id}) = g$ and $\pi_2 \circ (g \times \operatorname{id})= \operatorname{id}$.
Hence for a $G$-equivariant sheaf $\F$, pulling back along $(g \times \text{id})$ yields (for the inverse isomorphism) $(g \times \text{id})^* \psi^{-1}: \F \to g^* \F$. This is a family of isomorphisms denoted by $\psi_g:\F \to g^* \F$. This family of course needs to satisfy a few requirements. By the definition of an action by an algebraic group, the morphism $\psi_e$ must be the identity, and since \[\psi_{gh} : \F \to (gh)^* \F = h^* (g^*) \F,\] we see that $\psi_{gh} = h^*(\psi_g) \circ \psi_h$.

From now on, we will understand that an equivariant sheaf is a sheaf with the extra datum of a family of morphisms satisfying the above (for example, written $(\F,\psi)$). This takes care of the objects, but to actually define the category completely we need to give the morphisms.
\begin{definition}{}{}
  Let $(\F,\psi)$ and $(\E,\phi)$ be two $G$-equivariant sheaves. Then a morphism of equivariant sheaves $f:(\F,\psi)\to(\E,\phi)$ is a morphism of sheaves such that
  \begin{center}
    \begin{tikzcd}[alt={Commutative square for an equivariant morphism f from F with linearization psi to E with linearization phi: the vertical maps are psi_g and phi_g, the targets are g-star F and g-star E, and the bottom horizontal map is g-star f.}]
\F \arrow[r, "f"] \arrow[d, "\psi_g"'] & \E \arrow[d, "\phi_g"] \\
g^*\F \arrow[r, "g^*f"'] & g^*\E
\end{tikzcd}
  \end{center}
  commutes. Thus $\phi_g\circ f=g^*f\circ\psi_g$, or equivalently $f=\phi_g^{-1}\circ g^*f\circ\psi_g$.
\end{definition}
Equivalently, we can define a left $G$-action on the morphism sets $\hom_{\O_X}(\F,\E)$ via  $g \cdot f = \phi^{-1}_{g^{-1}} \circ (g^{-1})^*(f) \circ \psi_{g^{-1}}$. Then a morphism of $G$-equivariant sheaves is simply a morphism of sheaves that is \emph{invariant} with respect to this action. Hence we see that \[\hom_{G}((\F,\psi),(\E,\phi)) =  \hom_{\O_X}(\F,\E)^G,\] where we take invariants with respect to the action detailed above. This completes the definition of the category of equivariant sheaves, and we denote the category of quasi-coherent (coherent) equivariant sheaves by $\qcoh_G X$ ($\coh_G X$ respectively).

\begin{proposition}{Proposition 5.1.2, \cite{Grothendieck-Tohoku}}{EquivariantInjectives}
  $\qcoh_G X$ is an abelian category and has enough injectives.
\end{proposition}

\begin{example}{}{}
  Let $\mathbbm{1}$ denote the trivial group scheme. Then we have the following equivalences $\qcoh_{\mathbbm{1}} X \cong \qcoh X$ and $\coh_{\mathbbm{1}} X \cong \coh X$. The (almost tautological) proof of this is left to the reader.
\end{example}

An important and relevant example of this is where the action of  a finite group $G$ is trivial on $X$. Although at first glance this might seem boring, this is a surprisingly rich case, and is worth examining more fully.

\paragraph*{Trivial Actions}
If $G$ acts trivially on $X$, so that $\sigma:G\times X\to X$ is projection, then a $G$-equivariant sheaf $\E$ is an $\O_X$-module equipped with an $\O_X$-linear representation $G\to\operatorname{Aut}_{\O_X}(\E)$. Indeed, the standard base-ring expression is \[g^*\E=g^{-1}\E\otimes_{g^{-1}\O_X}\O_X.\] For a trivial action, $g=\operatorname{id}_X$ and this is canonically $\E$. In general, $g^{-1}\E$ is the sheaf associated to $U\mapsto\varinjlim_{V\supseteq g(U)}\E(V)$; in the trivial case this returns $\E(U)$. Thus the maps $\psi_g^\E:\E\to g^*\E\cong\E$ are precisely an action of $G$ on $\E$, not morphisms of equivariant sheaves. Every sheaf can be given the trivial equivariant structure by choosing each $\psi_g$ to be the identity under these identifications.

We pause to distinguish the notions of \emph{invariant} and \emph{equivariant}; confusing them is a common misconception. Let $\E$ be locally free and let $\mathbb V(\E)=\underline{\spec}(\operatorname{Sym}(\E^\vee))\to X$ be its associated vector bundle. Applying $\mathbb V$ to $\psi_g:\E\to g^*\E$ gives
\[\mathbb V(\psi_g):\mathbb V(\E)\longrightarrow\mathbb V(g^*\E)\cong g^*\mathbb V(\E).\]
Consequently the geometric maps in the opposite direction are
\[\widetilde\psi_g:=\mathbb V(\psi_g)^{-1}=\mathbb V(\psi_g^{-1}):g^*\mathbb V(\E)\longrightarrow\mathbb V(\E).\]
With pullback identifications suppressed, the cocycle for $\psi$ gives $\widetilde\psi_{gh}=\widetilde\psi_h\circ h^*\widetilde\psi_g$. These maps are linear isomorphisms of vector spaces on fibres and the projection $\mathbb V(\E)\to X$ is compatible with the actions, hence there may be nontrivial actions on sheaves even when the action on the space is trivial. Conversely, the sheaf of sections of $\mathbb V(\E)$, with the induced linearization, recovers $\E$ and its equivariant structure. The lesson is that invariance is intrinsic once an action has been fixed, whereas an equivariant structure is an extra datum added ``by hand''. It need not be unique, and it can be nontrivial even when the action on $X$ is trivial. When $G$ is trivial, an equivariant structure adds nothing, but in general $\qcoh_GX$ is very rarely equivalent to $\qcoh X$. 

There are two functors from equivariant sheaves to ordinary sheaves: the forgetful functor and, for a trivial action on $X$, the invariants functor $[-]^G$. The latter is well-defined on both quasi-coherent and coherent sheaves, and the induced linearization of $\E^G$ is trivial. Under the trivial-group identification, $\E^G$ is simply an ordinary sheaf.

Over $\C$, invariants are exact. Indeed, using the canonical identifications $g^*\E\cong\E$ for the trivial action, define the morphism of sheaves
\[\mathsf{av}_{\E}=\frac1{|G|}\sum_{g\in G}\psi_{g}:\E\longrightarrow\E.\]
A direct computation gives $\mathsf{av}_{\E}^2=\mathsf{av}_{\E}$, with image $\E^G$ and with $\mathsf{av}_{\E}$ fixing $\E^G$. Thus averaging splits the inclusion $\E^G\hookrightarrow\E$ functorially, which proves exactness. Away from characteristic zero, the same argument applies whenever $|G|$ is invertible.

\begin{example}{The Representation Category}{}
  Consider when $X = \spec \C$. Then since this variety is affine, $\coh X = \text{Vect}_\C$, namely finite dimensional vector spaces over $\C$. Since this variety is just a point, every sheaf is constant, equal to its stalk at the unique point. Hence by the above discussion, the structure of a $G$-equivariant sheaf $\tilde V$ on $X$ is the same thing as a representation of $G$ on a vector space $V$, where $V = \Gamma(X,\tilde V)$. To see that the morphisms are the same, note that by the definition of $\hom_{\coh_G X}((\F,\psi),(\E,\phi))$,
  any morphism must satisfy \[\phi_g \circ f = f \circ \psi_g\] as the action is trivial (hence $g^*(f) = f$). But taking global sections, this is precisely the condition that $f$ be a morphism of representations. Since $X$ is a point, this is clearly fully faithful.

  Altogether, we have shown that $\coh_G(\spec\C)\cong\operatorname{Rep}(G)$, the category of finite-dimensional representations of $G$. The corresponding description in terms of modules over the group algebra $\C[G]$ is immediate.
\end{example}

Let $s:X \to \spec \bbC$ be the structure map. For each representation $\eta$ of $G$, we obtain a functor $(-)\otimes s^*\eta:\qcoh X\to\qcoh_GX$ (and similarly on coherent sheaves when $\eta$ is finite-dimensional). Here $\eta:G\to\operatorname{GL}(V)$ is viewed as an equivariant sheaf on $\spec\C$, and $s^*\eta$ is its pullback. For an ordinary sheaf $\E$ on $X$, the tensor product $\E\otimes s^*\eta$ has the diagonal linearization: $\E$ carries its trivial linearization and $s^*\eta$ carries the linearization induced by $\eta$ (described below, but it is also not hard to work out). This defines the required $G$-equivariant structure.

Let $U:\qcoh_GX\to\qcoh X$ be the forgetful functor and let $\rho_{\mathrm{reg}}$ be the left regular representation. If $\F$ is given its trivial equivariant structure, then tensoring with $s^*\rho_{\mathrm{reg}}$ gives an adjunction:
$$U\dashv(-)\otimes s^*\rho_{\mathrm{reg}},\qquad
\hom_{\qcoh_GX}(\E,\F\otimes s^*\rho_{\mathrm{reg}})\cong\hom_{\qcoh X}(U\E,\F).$$
Evaluation at the identity basis vector of $\C[G]$ gives the map from left to right. Conversely, an ordinary morphism $T:U\E\to\F$ is sent locally to $v\mapsto\sum_{a\in G}a\otimes T(\psi_{a^{-1}}(v))$, which is $G$-equivariant. For invariants, their is an adjunction with the trivial-structure functor:
\[\hom_{\qcoh_GX}(\F_{\mathrm{triv}},\E)\cong\hom_{\qcoh X}(\F,\E^G).\]

Maschke's theorem gives a decomposition of sheaves into those indexed by simple representations. Let $\rho$ range over the irreducible complex representations of $G$, with characters $\chi_\rho$, and define the idempotents
\[e_\rho=\frac{\dim\rho}{|G|}\sum_{g\in G}\chi_\rho(g^{-1})g\in\C[G].\]
These idempotents act by $\O_X$-linear endomorphisms on every equivariant sheaf for the trivial action. Set $\E_\rho=\shom_G(s^*\rho,\E)$, which is an ordinary sheaf with trivial $G$-structure. Evaluation and the identities $1=\sum_\rho e_\rho$ and $e_\rho e_\sigma=\delta_{\rho\sigma}e_\rho$ yield
\[\E=\bigoplus_\rho e_\rho\E\cong\bigoplus_\rho\E_\rho\otimes_\C\rho.\]
Desipte $\rho$ being a simple representation, the sheaves $\E_\rho$ need not be simple. However a related identity is
\[(\E\otimes_\C\C[G])^G\cong\E,\qquad v\longmapsto\sum_{a\in G}a\,v\otimes a,\]
where the tensor product has its diagonal $G$-structure. Finally, for a trivial action, equivariant sheaves are modules over $\O_X[G]:=\O_X\otimes_\C\C[G]$, and $s^*\rho_{\mathrm{reg}}$ is precisely $\O_X\otimes_\C\C[G]$. 

For a nontrivial action on $X$, things are more complicated. We would like equivariant sheaves to be modules over some sort of sheaf skew-group ring $\cO_X\#G$, however elements $g \in G$ do not act as ring automorphisms of $\cO_X(U)$ for an arbitrary open set $U \subseteq X$, because $g$ transports sections from $U$ to $g \cdot U$. Thus, one cannot form a skew-group sheaf $\cO_X \# G$ directly on $X$; instead, the construction takes place on the quotient $X/G$.

Consider the geometric quotient $\pi : X \to X/G$. Because $\pi$ is a finite morphism, the pushforward $\cA := \pi_* \cO_X$ is a coherent sheaf of commutative $\cO_{X/G}$-algebras on $X/G$. For any open subset $V \subseteq X/G$, its preimage $\pi^{-1}(V) \subseteq X$ is $G$-invariant, so $G$ acts by $\C$-algebra automorphisms on $\cA(V) = \cO_X(\pi^{-1}(V))$ via pullback: \[ (g \cdot f)(x) = f(g^{-1}x) \qquad \text{for } f \in \cA(V),\; g \in G,\; x \in \pi^{-1}(V). \] We may therefore define the \emph{skew-group sheaf of algebras} on $X/G$ by \[ \cA \# G := (\pi_* \cO_X) \# G,\] whose sections over $V$ form the orfinary skew-group ring $\cA(V) \#G$. As an $\cO_{X/G}$-module, $\cA \# G \cong \pi_* \cO_X \otimes_{\C} \C[G]$, with local multiplication on sections $f_1, f_2 \in \cA(V)$ and $g_1, g_2 \in G$ determined by the twisted product rule \[ (f_1 \otimes g_1)(f_2 \otimes g_2) = f_1 (g_1 \cdot f_2) \otimes g_1 g_2. \]

\begin{theorem}{}{}
  Let $X$ be a complex $G$-variety, where $G$ is a finite group and $\pi:X \to X/G$ is a geometric quotient. Then the functor $\pi_*$ gives an equivalence of categories \[\qcoh_G(X) \cong \qcoh (\cA\#G).\] Moreover, this restricts to an equivalence of the appropriate categories of coherent sheaves.
\end{theorem}
\begin{proof}
  Because $G$ is finite, the quotient map $\pi : X \to X/G$ is a finite morphism. Since finite maps are affine, the pushforward already gives an exact equivalence of abelian categories \[\pi_* : \qcoh(X) \xrightarrow{\;\sim\;} \qcoh(\mathcal{A}).\] It therefore suffices to show that, for any $\mathcal{F} \in \qcoh(X)$, giving a $G$-equivariant structure on $\mathcal{F}$ is equivalent to extending the $\mathcal{A}$-module structure on $\pi_* \mathcal{F}$ to a left $(\mathcal{A} \# G)$-module structure, compatible with morphisms.
  
  A $G$-equivariant structure on $\mathcal{F}$ consists of $\mathcal{O}_X$-module isomorphisms $\psi_g : \mathcal{F} \xrightarrow{\sim} g^*\mathcal{F}$ for each $g \in G$, satisfying the cocycle condition $\psi_{gh} = h^*(\psi_g) \circ \psi_h$. Fix an open subset $V \subseteq X/G$ and set $W := \pi^{-1}(V)$. Since $W$ is $G$-invariant, we have $g(W) = W$, so the pullback sheaf $g^*\mathcal{F}$ has the exact same underlying sections over $W$ as $\mathcal{F}$ itself: \[(g^*\mathcal{F})(W) = \mathcal{F}(g(W)) = \mathcal{F}(W) = (\pi_* \mathcal{F})(V).\] However the $\mathcal{O}_X(W)$-module structure is different. Namely a function $f \in \mathcal{O}_X(W)$ acts on $(g^*\mathcal{F})(W)$ as $g \cdot f$ acts on $\mathcal{F}(W)$. Evaluating $\psi_g$ on $W$ therefore produces a $\mathbb{C}$-linear automorphism $s \mapsto g \cdot s$ of $(\pi_* \mathcal{F})(V)$. The cocycle condition ensures that $(gh) \cdot s = g \cdot (h \cdot s)$, so this defines a left $\mathbb{C}[G]$-action. Meanwhile, the $\mathcal{O}_X$-linearity of $\psi_g$ translates directly into the skew-commutation rule \[g \cdot (f \cdot s) = (g \cdot f) \cdot (g \cdot s) \qquad \text{for } f \in \mathcal{A}(V),\; s \in (\pi_* \mathcal{F})(V).\] Together, the $\mathcal{A}$-module and $\mathbb{C}[G]$-module structures assemble into a left $(\mathcal{A} \# G)$-module structure on $\pi_* \mathcal{F}$. Clearly, $G$-equivariant morphisms on $X$ push forward to $(\mathcal{A} \# G)$-module morphisms on $X/G$.
  
  Conversely, let $\mathcal{M}$ be a quasicoherent left $(\mathcal{A} \# G)$-module. Forgetting the $G$-action leaves an $\mathcal{A}$-module, which by the affine equivalence $\pi_*$ corresponds to a quasicoherent sheaf $\mathcal{F}$ on $X$ with $\pi_* \mathcal{F} \cong \mathcal{M}$. For each $g \in G$, the skew-commutation relation says that multiplication by $g$ on $\mathcal{M}$ is an $\mathcal{A}$-linear isomorphism from $\pi_* \mathcal{F}$ to the $g$-twisted $\mathcal{A}$-module $\pi_*(g^*\mathcal{F})$. Applying the equivalence $\pi_*$ in reverse, these maps lift uniquely to $\mathcal{O}_X$-module isomorphisms $\psi_g : \mathcal{F} \xrightarrow{\sim} g^*\mathcal{F}$, and the associativity of the $G$-action on $\mathcal{M}$ translates directly into the cocycle condition. Similarly, any $(\mathcal{A} \# G)$-linear map $\pi_* \mathcal{F}_1 \to \pi_* \mathcal{F}_2$ is an $\mathcal{A}$-linear map commuting with $G$, which corresponds bijectively under $\pi_*$ to a $G$-equivariant morphism $\mathcal{F}_1 \to \mathcal{F}_2$. Thus $\pi_*$ is fully faithful and essentially surjective, hence an equivalence. Exactness follows from the exactness of $\pi_*$.
  
  Finally, because $\pi$ is finite and $X/G$ is Noetherian, $\mathcal{A}$ and $\mathcal{A} \# G$ are coherent $\mathcal{O}_{X/G}$-algebras. Over any affine open $V \subseteq X/G$, the ring $(\mathcal{A} \# G)(V)$ is a finite module over $\mathcal{O}_{X/G}(V)$, so a quasicoherent $(\mathcal{A} \# G)$-module $\pi_* \mathcal{F}$ is coherent over $\mathcal{A} \# G$ if and only if it is coherent over $\mathcal{O}_{X/G}$, which, since $\pi$ is finite, holds if and only if $\mathcal{F}$ is coherent on $X$. 
\end{proof}

As a final remark, when $X = \spec R$ is affine, $X/G = \spec(R^G)$, and taking global sections identifies $\qcoh_G(X)$ with the category of left modules over the ordinary skew-group ring $R \# G$.

\subsection{Back and Forth}

Unlike the ordinary categories of sheaves, we cannot simply push and pull lightly. We must be careful that wherever we end up, we have some way of endowing our target with the appropriate equivariant structure. As we will see, this is not a trivial task in general. In order to do anything however, the first notion that we need is a morphism between varieties with a group action. This is handled in the following.

\begin{definition}{}{}
  Let $X$ be a $G$-variety, and $Y$ an $H$-variety. Given a morphism $f:X \to Y$ of varieties and a group homomorphism $\varphi:G \to H$, we say that $f$ is $\varphi$-equivariant (or just equivariant if no confusion can arise) if the diagram
  \begin{center}
    \begin{tikzcd}[alt={Commutative square for a varphi-equivariant morphism: G times X maps to H times Y by varphi times f and to X by sigma_X; H times Y maps to Y by sigma_Y, and X maps to Y by f.}]
  G \times X \arrow[d, "\sigma_X"] \arrow[r, "\varphi \times f"] & H \times Y \arrow[d, "\sigma_Y"] \\
  X \arrow[r, "f"] & Y
  \end{tikzcd}
  \end{center}
  commutes.
\end{definition}

\noindent Note that if $X$ is a $G$-variety and $Y$ an $H$-variety, then the product $X \times Y$ is naturally a $G \times H$-variety. The first pair of functors that we will address are those of restriction and induction.

\paragraph{Induction and Restriction}
These are two of the functors which illustrate the essential differences between the functors between equivariant categories and ordinary categories. Given a subgroup $H < G$, we would like to define functors between the categories
\begin{center}
  \begin{tikzcd}[alt={Opposite curved arrows between Qcoh_G X and Qcoh_H X represent restriction from G to H and induction from H to G.}]
\text{Qcoh}_G X \arrow[r, bend left] & \text{Qcoh}_H X. \arrow[l, bend left]
\end{tikzcd}
\end{center}

These functors are restriction $\res{G}{H}:\qcoh_GX\to\qcoh_HX$ and induction $\ind{H}{G}:\qcoh_HX\to\qcoh_GX$. Restriction is the partial forgetful functor
\[\res{G}{H}((\E,\psi_g)_{g\in G})=(\E,\psi_g)_{g\in H}.\]
It is exact, so it extends directly to derived categories without being derived.

For induction, we can mimic the finite groups case: choose a transversal $\{g_\sigma\}$ for $H\backslash G$, with the identity representing $H$. Then we define \[I:=\ind{H}{G}\F\cong\bigoplus_{\sigma\in H\backslash G}g_\sigma^*\F.\] To describe the linearization explicitly, write \[g_\sigma g=h(g,\sigma)g_\tau,\qquad h(g,\sigma)\in H.\] Define $a_g:g^*I\to I$ on the $\sigma$-summand by \[a_{g,\sigma}=g_\tau^*(\phi_{h(g,\sigma)}^{-1}): g^*g_\sigma^*\F=g_\tau^*h(g,\sigma)^*\F\longrightarrow g_\tau^*\F,\] and set $\psi_g=a_g^{-1}:I\to g^*I$. The cocycle for $\phi$ and uniqueness of $h(g,\sigma)$ and $\tau$ imply $\psi_{gh}=h^*\psi_g\circ\psi_h$. 

This description also gives Frobenius reciprocity. For $(\E,\psi^\E)$ in $\qcoh_GX$, restriction to the identity component defines a map \[\hom_G(\ind{H}{G}\F,\E)\longrightarrow\hom_H(\F,\res{G}{H}\E).\] Conversely, an $H$-equivariant morphism $u:\F\to\E$ defines a $G$-equivariant morphism by \[\widehat u=(\psi_{g_\sigma})^{-1}\circ g_\sigma^*(u).\] The relation $g_\sigma g=h(g,\sigma)g_\tau$ and $H$-equivariance of $u$ show that $\widehat u$ commutes with every $\psi_g$. These constructions are mutually inverse and thenecessayr relations for an adjunction follow from functoriality of pullback and the linearizations. Thus \[\hom_G(\ind{H}{G}\F,\E)\cong\hom_H(\F,\res{G}{H}\E).\]

Alterantively, there is the following choice-free formula. If $(\F,\phi_h)$ is $H$-equivariant, take the subsheaf of $\prod_{a\in G}a^*\F$ (a finite product) whose local sections satisfy
\[\ind{H}{G}\F=\left\{(s_a)_{a\in G}:s_{hg}=g^*(\phi_h)(s_g)\quad(h\in H,\ g\in G)\right\}.\]
Here $s_a$ is a section of $a^*\F$, and the relation uses $(hg)^*\F=g^*h^*\F$. The group $G$ acts by right translation, $(\Psi_u(s))_a=s_{au}$, with the canonical pullback identifications; the displayed relation makes this a $G$-linearization, and we leave it to the reader to check that you get the same result.

Later we will interpret this same construction geometrically and use it to prove exactness.

\paragraph{Pullback}
To pull back an equivariant sheaf, we need an equivariant map. Assume that $f:X\to Y$ is $\varphi$-equivariant from the $G$-variety $X$ to the $H$-variety $Y$. If $(\F,\phi)$ is $H$-equivariant, define the $G$-linearization of $f^*\F$ by
\[f^*\F\xrightarrow{f^*\phi_{\varphi(g)}}f^*\varphi(g)^*\F\cong g^*f^*\F,\]
where the last identification uses $f\circ g=\varphi(g)\circ f$. The cocycle follows from that for $\phi$. This gives a right exact functor $\qcoh_HY\to\qcoh_GX$, which preserves coherent sheaves.

\paragraph{Pushforward}
As before, assume that $f:X\to Y$ is $\varphi$-equivariant, and now assume that $\varphi:G\to H$ is surjective. For $h\in H$, choose $g\in G$ with $\varphi(g)=h$. Equivariance gives $h^*f_*\cong f_*g^*$, but the choice of $g$ is ambiguous up to $K:=\ker\varphi$. This is seen at the sheaf level. If $\E$ is $G$-equivariant on $X$, then $f_*\E$ has a $G$-structure compatible with the $H$-action on $Y$. This means that $K$ acts trivially on $Y$, and taking $K$-invariants removes the ambiguity from above. As such, define the equivariant direct image by \[f_*^K\E:=(f_*\E)^K.\] This is a left exact functor $\qcoh_GX\to\qcoh_HY$. If $f$ is proper, it also preserves coherent sheaves.

If $\varphi$ is not surjective, define the induced pushforward by $f_{G*}^H=\ind{\varphi(G)}{H}\circ f_*^{\ker\varphi}$. For surjective $\varphi$, pullback is left adjoint to $f_*^K$ as in the non-equivariant case. The unit and counit are given by \[\F\longrightarrow f_*^Kf^*\F=(f_*f^*\F)^K,\] \[f^*f_*^K\E=f^*((f_*\E)^K)\xrightarrow{f^*\iota}f^*f_*\E\longrightarrow\E,\] where $\iota$ is inclusion of the $K$-invariants. The ordinary unit has $K$-invariant image because $f$ is $K$-equivariant with respect to the trivial action of $K$ on $Y$. Further, since $K$ is normal, $\iota$ is compatible with the residual $G$-action, and hence $f^*\iota$ is defined on equivariant sheaves. 

\paragraph{Hom and Tensor}
For equivariant sheaves $\E$ and $\F$ with linearizations $\psi$ and $\phi$, the sheaf $\shom_{\O_X}(\E,\F)$ has a canonical equivariant structure. Use the identification
\[g^*\shom_{\O_X}(\E,\F)\cong\shom_{\O_X}(g^*\E,g^*\F).\]
For a local section $f\in\hom_{\O_U}(\E,\F)$ over an arbitrary open $U$, pullback gives
\[g^*f\in\hom_{\O_{g^{-1}U}}(g^*\E,g^*\F).\]
The section $\theta_g(f)$ of $g^*\shom_{\O_X}(\E,\F)$ is then, under the identification above,
\[\theta_g(f)=\phi_g\circ f\circ\psi_g^{-1}.\]
These local formulas glue and satisfy the linearization cocycle as the reader should check. Consequently
\[\hom_{\qcoh_GX}(\E,\F)=\hom_{\O_X}(\E,\F)^G.\]
In particular, $\hom_{\O_X}(\O_X,\F)=\Gamma(X,\F)$, whereas $\hom_{\qcoh_GX}(\O_X,\F)=\Gamma(X,\F)^G$ when $\O_X$ has its canonical equivariant structure. 

The tensor product $\F\otimes\E$ inherits the linearizations $\phi_g\otimes\psi_g:\F\otimes\E\to g^*(\F\otimes\E)$. The usual sheaf Hom--tensor adjunction is compatible with these linearizations and therefore holds in the equivariant categories.

\begin{example}{}{}
A particularly interesting example is the following. Let $G$ be a finite group acting freely on a smooth quasi-projective variety $X$. Then there is a geometric quotient $X/G$, which is also smooth and projective. The projection map is surjective and equivariant with respect to the action (as $G$ acts trivially on $X/G$), and hence one can check that the two morphisms $\pi^*: \coh X/G \to \coh_GX$ and $\pi_*^G:\coh_G X \to \coh X/G$ (where we identify $\coh X/G$ with $\coh_{\mathbbm{1}} X/G$) are equivalences of categories. To show this, we follow the proof in \cite{Mumford-AbelianVarieties}.

Now from the adjunction above between equivariant pushforward and pullback, we have natural morphisms $\F \to \pi_*^G \pi^* \F$ and $\pi^* \pi_*^G \E \to E$  on sheaves on $X/G$ and $X$ respectively. We simply aim to show that these are isomorphisms. Its now enough to assume that $X = \spec A$ and $X/G = \spec A^G$ are affine. Thus we can assume that $\F = M$ is simply a (finitely generated) module over $A^G$ and similar for $\E = N$.
Then $F \to \pi_*^G \pi^* \F$ translates into the map $$S:M \mapsto (M \otimes_{A^G} A)^G,$$ and $\pi^* \pi_*^G \E \to E$ to $$T:N^G \otimes_{A^G} A \to N.$$ Where $M$ is an $A^G$ module, and $N$ is a $G$-equivariant $A$ module (see Definition \ref{definition:EqModule}). In particular, $A$ is faithfully
flat\footnote{Recall that a morphism of rings $f:A \to B$ is called flat, if this morphism makes $B$ a flat $A$ module. That is, the endofunctor $(-) \otimes_A B$ is an exact functor. A flat morphism of rings $f:A \to B$ is called faithfully flat if the induced morphism $f^\#: \spec B \to \spec A$ is surjective.} over $A^G$. Since the composition of unit and counit from an adjunction is the identity, we see that $$M \otimes_{A^G} A \overset{S \otimes 1_A}{\longrightarrow} (M \otimes_{A^G}A)^G \otimes_{A^G} A \overset{T}{\longrightarrow} M \otimes_{A^G} A$$ must be the identity.

But by flatness, $S$ is an isomorphism if and only if $S \otimes 1_A$ is, and hence its enough to show that all $T$ are isomorphisms by the above. To finish this, we need to perform a trick. Suppose for right now that the quotient is a trivial ``cover". This means that $A$ is isomorphic as a ring to a finite sum $\oplus A^G$, and $G$ acts by simply permuting the factors. Then a few moment's inspection reveal that $T:N^G \otimes_{A^G} A \cong N$, for any $G$-equivariant module $N$. Hence to reduce to the case where the quotient map is in a sense a covering, then we need to resort to completions to shrink our neighborhood small enough (a more sophisticated approach would have us take an \'etale neighborhood and argue from descent theory). So now for any $x \in X$, let $y = \pi(x)$, and $B = \O_{X/G,y}$.
Hence it is enough then to show that $$T \otimes 1_{\hat B} : (N^G \otimes_B A)\otimes_B \hat B \to N \otimes_B \hat B$$ is an isomorphism. However since the group acts freely, one can see that $A \otimes_B \hat B \cong \oplus_g \hat \O_{X,g(x)} \cong \oplus \hat B$, which by the previous remark finishes the proof. Thus $S$ and $T$ give the required natural transformation between the composition of push/pull and the identity functor.
\end{example}

We now give the associated-bundle interpretation of induction. Let $H<G$ and let $(\F,\phi)$ be $H$-equivariant on the $G$-variety $X$. Consider the product $G\times X$, and endow it with a free $H$ action locally given by $h\cdot(g,x)=(gh^{-1},hx)$ where $h\in H$. Define $G\times ^H X$ to be the quotient by this free action, with $\pi$ the quotient map. The remaining $G$-action is $a\cdot[g,x]=[ag,x]$. The map $p_X$ is $G\times H$-equivariant when $X$ has trivial $G$-structure and its given $H$-structure. Moreover, \[\sigma(gh^{-1},hx)=gh^{-1}hx=\sigma(g,x),\] so $\sigma$ descends to $\bar\sigma:G\times^HX\to X$, which is equivariant for the remaining $G$-action. All together, we get a commutative diagram:
\begin{center}
  \begin{tikzcd}[alt={Associated-bundle diagram: G times X maps vertically to X by p_X, horizontally to the associated bundle G times^H X by pi, and diagonally to X by sigma; the associated bundle maps to X by bar sigma.}]
G \times X \arrow[d, "p_X"'] \arrow[r, "\pi"] \arrow[rd, "\sigma"] & G \times^H X \arrow[d, "\bar\sigma"] \\
X                                                                  & X
\end{tikzcd}
\end{center}

TThe sheaf $p_X^*\F$ is naturally $G\times H$-equivariant. Since $\pi: G\times X \to G\times^H X$ is an $H$-torsor, we define a sheaf $\F'$ on $G\times^H X$ explicitly as the sheaf of $H$-invariants \[\F' := (\pi_* p_X^*\F)^H,\] whose sections over an open set $U \subset G\times^H X$ are given by $\F'(U) = (p_X^*\F)(\pi^{-1}(U))^H$. Because the $G$ and $H$ actions on $G\times X$ commute, the $G$-equivariant structure on $p_X^*\F$ preserves $H$-invariant sections and makes $\F'$ a $G$-equivariant sheaf satisfying $\pi^*\F' \cong p_X^*\F$. We then define $\ind{H}{G}\F = \bar\sigma_*\F'$.

A choice of representatives for the left cosets $G/H$ gives a noncanonical isomorphism $G\times^HX\cong\coprod_{\sigma\in G/H}X$. On the component represented by $g_\sigma$, the map $\bar\sigma$ is $x\mapsto g_\sigma x$, so
$$\bar\sigma_*\F'\cong\bigoplus_{\sigma\in G/H}(g_\sigma)_*\F
 \cong\bigoplus_{\sigma\in G/H}(g_\sigma^{-1})^*\F.$$
Under the bijection $G/H\to H\backslash G$, $gH\mapsto Hg^{-1}$, this is exactly the transversal formula above. Since $\bar\sigma$ is a finite disjoint union of isomorphisms after choosing a transversal, it is finite and hence affine, and $\bar\sigma_*$ is exact on quasi-coherent sheaves. Both $p_X^*$ and the descent equivalence are exact, so induction is exact. 

\subsection{The Equivariant Derived Category}
We now pass to derived categories. By Proposition \ref{proposition:EquivariantInjectives}, $\qcoh_GX$ has enough injectives, so left exact functors can be right-derived. Adapted classes for right exact functors require more care. On a smooth quasi-projective variety with a finite group action, our solution is a $G$-equivariant resolution property: every coherent $G$-equivariant sheaf is a quotient of a locally free $G$-equivariant sheaf. See  in \cite[Corollary 5.1.21]{ChrissGinzburg} and the references therein. 

Given such a quotient $\F_0\twoheadrightarrow\F$, form the $G$-equivariant short exact sequence
\[0\longrightarrow\ker\phi\longrightarrow\F_0\xrightarrow{\phi}\F\longrightarrow0\]
and iterate with $\ker\phi$. For a smooth variety $X$, the ring $\O_{X,x}$ is regular local of dimension at most $n=\dim X$, so every finitely generated $\O_{X,x}$-module has projective dimension at most $n$ (see \cite{Matsumura-CommRing}), hence this process will terminate. Consequently the next syzygy after at most $n$ steps is projective over every stalk and hence locally free. All kernels are $G$-stable by construction, so one obtains a finite locally free $G$-equivariant resolution of length at most $n$.

These resolutions compute $\L f^*$, $\R\shom$, and $\otimes^\L$ on the bounded coherent derived categories of the smooth quasi-projective varieties considered here. For $f:X\to Y$ that is $\varphi$-equivariant and $K=\ker\varphi$, $\R f_*^K$ preserves bounded coherent derived categories when $f$ is proper; on larger quasi-coherent derived categories, the usual cohomological-dimension and boundedness hypotheses must be retained. The induction and restriction functors are exact and extend directly. When $G$ acts trivially, invariants are exact and therefore commute with cohomology term by term.

\begin{definition}{}{}
  Let $X$ be a smooth $G$-variety. Then we define $\D^b_G(X) = \D^b(\coh_G X)$.
\end{definition}

Every object of $\D^b_G(X)$ is represented by a bounded complex in $\coh_GX$, with quasi-isomorphisms formally inverted. There is also a comparison with $G$-linearized objects of the ordinary derived category, analogous to Proposition \ref{proposition:DCEmbedding}.

\begin{proposition}{\S1.1 of \cite{Ploog-EqAuto}}{}
Let $X$ be a smooth projective complex variety with an action of a finite group $G$. Let $\mathcal C$ be the category of $G$-linearized objects of $\D^b(X)$: an object is $(\E,\lambda)$, where $\E\in\D^b(X)$ and the isomorphisms $\lambda_g:\E\xrightarrow{\sim}g^*\E$ in $\D^b(X)$ satisfy $\lambda_e=\operatorname{id}$ and $\lambda_{gh}=h^*\lambda_g\circ\lambda_h$; morphisms are $G$-invariant morphisms in $\D^b(X)$. Then the canonical functor $\D^b_G(X)\to\mathcal C$ is an equivalence of categories.
\end{proposition}
Here the linearizations are isomorphisms in $\D^b(X)$, not isomorphisms of the underlying cochain complexes.  

The equivariant analogue of Proposition \ref{proposition:DCEmbedding} requires a slight tweak. The key step was given a surjection $\cG \twoheadrightarrow \cF$ with $\cF$ coherent, there is a coherent subsheaf of $\cG$ which still surjects onto $\cF$ via the same map. In this setting, we must guarantee that this subsheaf is also $G$-equivariant. However this is reoslved by a simple averaging process, as follows. Let $q:\mathcal G\twoheadrightarrow\F$ be a surjection of $G$-equivariant quasi-coherent sheaves with $\F$ coherent. Choose an ordinary coherent subsheaf $\mathcal N\subset\mathcal G$ whose image under $q$ is still $\F$. If $\psi_g:\mathcal G\to g^*\mathcal G$ is the linearization, define
\[\widetilde{\mathcal N}:=\sum_{g\in G}\psi_g^{-1}(g^*\mathcal N).\]
Each $g^*\mathcal N$ is a coherent subsheaf of $g^*\mathcal G$, so its image under $\psi_g^{-1}$ is coherent and since $G$ is finite, the finite sum is therefore coherent and is $G$-equivariant. The remainder of the proof of Proposition \ref{proposition:DCEmbedding} now applies verbatim, giving
\[\D^b_G(X)\cong\D^b_{\coh}(\qcoh_GX).\]

\subsubsection{Equivariant Functors and Compatibilities}

In this section we will try to present many of the properties we have so far taken for granted in the derived category of sheaves. Notably, the Grothendieck spectral sequence, base change, projection formula, etc. were all ``left to the reader'' earlier, but in this setting we would like to have at least a satisfactory sketch of the proof. While we could also have left this ``to the reader'', there are some subtle issues in the equivariant setting, so it is worth having a more systematic discussion. The first thing we wish to do is give the equivariant version of the Grothendieck spectral sequence.

We first fix the category conventions used below. We work in $\D^+(\qcoh_G X)$ for bounded-below derived statements, and write $\D_{\qcoh,G}(X)$ for the derived category of equivariant $\O_X$-modules with quasi-coherent cohomology when an unbounded statement is needed. If $f$ is a proper morphism of finite-type schemes and $Q$ is finite, then $\R f_*^Q$ preserves bounded coherent cohomology. On the smooth quasi-projective varieties considered here, objects of $\D^b_G(X)$ are perfect and have bounded equivariant locally free resolutions.

\begin{proposition}{}{EqCompDerived}
  Let $X$, $Y$, and $Z$ be $G$, $H$, and $K$-varieties respectively, with $G$, $H$, and $K$ finite. Given two surjective group homomorphisms $\varphi:G \to H$ and $\psi:H \to K$, as well as quasi-compact, quasi-separated maps $f:X \to Y$ and $g:Y \to Z$ which are equivariant with respect to $\varphi$ and $\psi$, there is a canonical isomorphism of functors $\D^+(\qcoh_G X)\to\D^+(\qcoh_K Z)$,
  \[\R(g \circ f)_*^{\ker (\psi \circ \varphi)} \cong \R g_*^{\ker \psi} \circ \R f_*^{\ker \varphi}.\]
\end{proposition}

To prove this, we need an adapted class preserved by the first equivariant pushforward. On our Noetherian schemes we can use injective quasi-coherent sheaves.

\begin{lemma}{}{}
  Every injective object of $\qcoh_G X$ is flasque as an ordinary sheaf. In particular, $\qcoh_G X$ has enough flasque objects.
\end{lemma}
\begin{proof}
  Let $U:\qcoh_G X\to\qcoh X$ be the forgetful functor. It has an exact left adjoint, sending $\F$ to $\bigoplus_{g\in G}g^*\F$ with its induced linearization. Consequently $U$ preserves injective objects. An injective object of $\qcoh X$ on a Noetherian scheme is flasque, and hence every injective object of $\qcoh_G X$ has flasque underlying sheaf. The last assertion follows because $\qcoh_G X$ has enough injectives.
\end{proof}

\begin{lemma}{}{FlasqueAdapted}
  Equivariant flasque sheaves form an adapted class for $\bfR f_*$. That is,let $\varphi: G \to H$ be a surjective homomorphism of finite groups with kernel $Q = \ker\varphi$, and let $f: X \to Y$ be a $\varphi$-equivariant, quasi-compact, quasi-separated morphism. If $\F \in \qcoh_G X$ is flasque, then:
  \begin{enumerate}
    \item $f_*^Q \F \in \qcoh_H Y$ is flasque, and
    \item $\F$ is $f_*^Q$-acyclic, i.e., $\R^i f_*^Q(\F) = 0$ for all $i > 0$.
  \end{enumerate}
\end{lemma}
\begin{proof}
  Factor the functor $f_*^Q: \qcoh_G X \to \qcoh_H Y$ as the composition of the ordinary pushforward $f_*: \qcoh_G X \to \qcoh_G Y$ (where $Q$ acts trivially on $Y$) and the $Q$-invariants functor $(-)^Q: \qcoh_G Y \to \qcoh_H Y$. Because $Q$ is finite and we work over $\C$, taking $Q$-invariants is exact. We first check that the pushforward preserveness flasque-ness. Let $V \subseteq W$ be open subsets of $Y$. Since $\F$ is flasque, the restriction map \[ (f_*\F)(W) = \F(f^{-1}(W)) \longrightarrow \F(f^{-1}(V)) = (f_*\F)(V)\] is surjective. Because $Q$ acts trivially on $Y$, every open subset of $Y$ is $Q$-stable, so this restriction map is $Q$-equivariant. Applying the exact functor $(-)^Q$ preserves surjectivity, so $(f_*^Q\F)(W) \to (f_*^Q\F)(V)$ is surjective. Thus $f_*^Q\F$ is flasque.

  Now we check acyclicity. Let $\F \to I^\bullet$ be an injective resolution in $\qcoh_G X$. Since $(-)^Q$ is exact, it commutes with taking cohomology, giving \[ \R^i f_*^Q(\F) = \sH^i\bigl((f_* I^\bullet)^Q\bigr) \cong \bigl(\sH^i(f_* I^\bullet)\bigr)^Q = (\R^i f_* \F)^Q. \] It therefore suffices to show that $\R^i f_* \F = 0$ for all $i > 0$, which can be checked after applying the (faithful and exact) forgetful functor $U$. By the previous lemma, $U(I^\bullet)$ is an injective resolution of $U(\F)$ in $\qcoh X$, so \[ U(\R^i f_* \F) \cong \R^i f_*(U\F).\] Since $X$ is Noetherian, higher direct images in $\qcoh X$ agree with those in the category of all $\mathcal{O}_X$-modules, where flasque sheaves are $f_*$-acyclic. Hence $\R^i f_*(U\F) = 0$ for all $i > 0$, which forces $\R^i f_*^Q(\F) = 0$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{proposition:EqCompDerived}]
  Set $Q = \ker\varphi$, $L = \ker\psi$, and $M = \ker(\psi\circ\varphi)$. We first identify the composition of the ordinary functors, and then pass to derived functors. Since $\varphi: G \to H$ is surjective, it restricts to a surjection $M \to L$ with kernel $Q$, yielding a short exact sequence \[ 1 \longrightarrow Q \longrightarrow M \longrightarrow L \longrightarrow 1. \] Let $\mathcal{E} \in \qcoh_G X$. Because $Q$ acts trivially on both $Y$ and $Z$, taking $Q$-invariants is computed sectionwise on every open set and therefore commutes with $g_*$: for any open $U \subseteq Z$,
  \[
    \bigl(g_*((f_*\mathcal{E})^Q)\bigr)(U)
    = (f_*\mathcal{E})(g^{-1}(U))^Q
    = \bigl((g_*f_*\mathcal{E})(U)\bigr)^Q.
  \]
  Taking $L$-invariants of both sides and using the identity $(V^Q)^L = V^M$ for any $M$-representation $V$, we obtain canonical isomorphisms in $\qcoh_K Z$:
  \[
    g_*^L\bigl(f_*^Q(\mathcal{E})\bigr)
    = \bigl(g_*((f_*\mathcal{E})^Q)\bigr)^L
    \cong \bigl((g_*f_*\mathcal{E})^Q\bigr)^L
    \cong (g_*f_*\mathcal{E})^M
    \cong (g\circ f)_*^M(\mathcal{E}).
  \]
  Now we pass to the derived category.  Let $\F \in \D^+(\qcoh_G X)$ and choose a bounded-below injective resolution $\F \xrightarrow{\sim} I^\bullet$ in $\qcoh_G X$. By definition of the right derived functor, $\R f_*^Q(\F) \cong f_*^Q(I^\bullet)$ in $\D^+(\qcoh_H Y)$.

  From earlier, each $I^n$ has flasque underlying sheaf and this class of sheaves is an adapated class for the pushforward. Hence each $f_*^Q(I^n)$ also has flasque underlying sheaf, and is $g_*^L$-acyclic by the same lemma. Since $f_*^Q(I^\bullet)$ is a bounded-below complex of $g_*^L$-acyclic objects, $\R g_*^L$ can be computed directly on $f_*^Q(I^\bullet)$ without taking a further resolution. Combining this with the identification of the ordinary functors gives
  \begin{align*}
    \R g_*^L \circ \R f_*^Q(\F)
    &\cong \R g_*^L\bigl(f_*^Q(I^\bullet)\bigr) \\
    &\cong g_*^L\bigl(f_*^Q(I^\bullet)\bigr) \\
    &\cong (g\circ f)_*^M(I^\bullet) \\
    &\cong \R(g\circ f)_*^M(\F),
  \end{align*}
  where the final isomorphism holds because $I^\bullet$ is an injective resolution of $\F$.
\end{proof}

There is a similar isomorphism $\L (g \circ f)^* \cong \L f^* \circ \L g^*$, which is easier to check than the equivariant pushforward. More generally, the same argument applies whenever the first functor preserves the adapted class for the second. As before, this gives a spectral sequence computing the composition in terms of its smaller pieces. Let us take a look at an example of this more general spectral sequence.

\begin{example}{Equivariant Cohomology}{}
  
  Consider the composition $[-]^G\circ\Gamma(X,-)=\Gamma(X,-)^G$. Its right derived functor is
  \[\R\bigl(\Gamma(X,-)^G\bigr):\D^+(\qcoh_G X)\longrightarrow\D^+(\operatorname{Vec}_{\C}),\]
  with cohomology groups $H_G^i(X,\F)$. If $X$ is proper, its restriction to $\D_G^b(X)$ lands in $\D^b(\operatorname{vec}_{\C})$, since proper coherent cohomology and its $G$-invariants are finite-dimensional. In a version of the theory built from constructible sheaves, one can instead take $\F=\C_X$ in the analytic topology; then $H_G^i(X,\F)$ is equivariant singular cohomology.

  If $I$ is injective in $\qcoh_G X$, then $\Gamma(X,I)$ is an injective $G$-module. Indeed, $\Gamma(X,-)$, viewed as a functor to $G$-modules, is right adjoint to the exact functor $s^*$ sending a $G$-module $V$ to $\O_X\otimes_\C V$ with diagonal linearization. This adaptedness gives the spectral sequence
  \[E_2^{p,q}=H^p\!\left(G,H^q(X,\F)\right)\Longrightarrow H_G^{p+q}(X,\F).\]
  Similarly, for locally free $\F$, the functor $\hom_{\O_X}(\F,-)$ to $G$-modules has the exact left adjoint $\F\otimes_\C(-)$, so it takes injectives to injective $G$-modules. Using a bounded locally free resolution in general, we obtain
  \[E_2^{p,q}=H^p\!\left(G,\operatorname{Ext}^q(\F,\E)\right)\Longrightarrow\operatorname{Ext}_G^{p+q}(\F,\E).\]
  These are instances of the Grothendieck spectral sequence \cite[\S5.8]{Weibel-HA}.

  In the non-modular setting $\operatorname{char}k\nmid|G|$ (in particular over $\C$), invariants are exact and higher group cohomology vanishes. The spectral sequences therefore collapse to
  $$H_G^i(X,\F)\cong H^i(X,\F)^G,\qquad
    \operatorname{Ext}_G^i(\F,\E)\cong\operatorname{Ext}^i(\F,\E)^G.$$

  Finally, suppose that $G$ acts trivially on $X$. Sheaf invariants are then exact and preserve flasqueness. If $\F\to I^\bullet$ is the injective resolution used above, $I^\bullet{}^G$ is a flasque resolution of $\F^G$, and $\Gamma(X,I^\bullet)^G=\Gamma(X,I^\bullet{}^G)$. This complex computes both $H_G^\bullet(X,\F)$ and $H^\bullet(X,\F^G)$, so
  \[H_G^i(X,\F)\cong H^i(X,\F^G).\]
  This also explains directly why no higher group-cohomology terms remain.
\end{example}

Now let us turn to other compatibilities between derived functors. The first is a simple generalization of the adjunction $\L f^* \dashv \R f_*$ in the ordinary case. Many relations that are nontrivial or even false at the level of coherent sheaves become formalities after passing to derived functors.

\begin{proposition}{}{EqAdjunction}
  Let $f:X\to Y$ be a proper $\varphi$-equivariant morphism of smooth quasi-projective $G,H$-varieties, with $\varphi:G\to H$ surjective and $Q=\ker\varphi$. Then $\L f^*:\D^b_H(Y)\to\D^b_G(X)$ is left adjoint to $\R f_*^Q:\D^b_G(X)\to\D^b_H(Y)$: for all $\F\in\D_H^b(Y)$ and $\E\in\D_G^b(X)$, there is a natural isomorphism
  \[\hom_{\D^b_G(X)}(\L f^* \F,\E) \cong \hom_{\D^b_H(Y)}(\F, \R f_*^Q\E).\]
\end{proposition}
\begin{proof}
  Viewing any $\F \in \qcoh_H Y$ as a $G$-equivariant sheaf with trivial $Q$-action via $\varphi$, the ordinary adjunction $f^*\dashv f_*$ respects $G$-linearizations. Indeed, since $Q$ acts trivially on $\F$, any $G$-equivariant morphism $\F \to f_*\E$ factors uniquely through $(f_*\E)^Q = f_*^Q\E$, giving an adjunction $f^*\dashv f_*^Q$ with unit $\eta:\mathrm{id}\to f_*^Q f^*$ and counit $\varepsilon:f^* f_*^Q\to\mathrm{id}$.

  We now construct the unit of our adjunction $\widetilde{\eta}_\F:\F\to \R f_*^Q(\L f^*\F)$. Choose a bounded locally free resolution $P^\bullet \xrightarrow{\sim} \F$, so $\L f^*\F \cong f^* P^\bullet$. Since $f^* P^\bullet$ is bounded, we may choose a bounded-below injective resolution $f^* P^\bullet \xrightarrow{\sim} J^\bullet$ in $\qcoh_G X$, so $\R f_*^Q(\L f^*\F) \cong f_*^Q J^\bullet$. Composing the underived unit from above with $f_*^Q$ of the resolution yields \[ P^\bullet \xrightarrow{\;\eta_{P^\bullet}\;} f_*^Q f^* P^\bullet \longrightarrow f_*^Q J^\bullet,\] which defines $\widetilde{\eta}_\F$ in $\D^b_H(Y)$.

  Similarly, the counit $\widetilde{\varepsilon}_\E:\L f^*(\R f_*^Q\E)\to \E$ is constructed as follows. Choose a bounded-below injective resolution $\E \xrightarrow{\sim} I^\bullet$ in $\qcoh_G X$, so $\R f_*^Q\E \cong f_*^Q I^\bullet$. Since $f_*^Q I^\bullet$ has bounded coherent cohomology, its canonical truncation $\tau_{\le N}(f_*^Q I^\bullet) \to f_*^Q I^\bullet$ is a quasi-isomorphism for $N \gg 0$ and is a bounded complex. Choose a bounded locally free resolution $K^\bullet \xrightarrow{\sim} \tau_{\le N}(f_*^Q I^\bullet)$; the composite $K^\bullet \xrightarrow{\sim} f_*^Q I^\bullet$ computes $\L f^*(\R f_*^Q\E) \cong f^* K^\bullet$. Composing $f^*$ of this map with the underived counit gives \[f^* K^\bullet \longrightarrow f^* f_*^Q I^\bullet \xrightarrow{\;\varepsilon_{I^\bullet}\;} I^\bullet,\] which defines $\widetilde{\varepsilon}_\E$ in $\D^b_G(X)$.
  
  Standard results in homological algebra inform us that $\widetilde{\eta}$ and $\widetilde{\varepsilon}$ are independent of the choices of resolutions above, and are natural in $\F$ and $\E$. The relations for $(\widetilde{\eta},\widetilde{\varepsilon})$ follow directly from the underived relations for $(\eta,\varepsilon)$ applied termwise to $P^\bullet$ and $I^\bullet$. Thus $\L f^*\dashv \R f_*^Q$.
\end{proof}

\noindent We also have the equivariant projection formula. Its proof, as before, is much the same as in the ordinary case.

\begin{proposition}{}{EqProjFormula}
  Let $f:X\to Y$ be proper and as in Proposition \ref{proposition:EqAdjunction}, with $Q=\ker\varphi$. For $\E\in\D^b_G(X)$ and $\F\in\D^b_H(Y)$, there is a natural isomorphism in $\D^b_H(Y)$,
  \[\R f_*^Q \E \tens{L} \F \cong \R f_*^Q (\E \tens{L} \L f^* \F).\]
\end{proposition}
\begin{proof}
  Replace $\F$ by a bounded complex of locally free sheaves and $\E$ by a bounded-below complex of injectives. The ordinary underived projection formula is compatible with the linearizations. Taking $Q$-invariants and using that $Q$ acts trivially on $\F$ gives
  \[f_*^Q\E\otimes\F\cong f_*^Q(\E\otimes f^*\F).\]
  These adapted replacements therefore prove the derived formula, and properness places both sides in $\D_H^b(Y)$.
\end{proof}

The next compatibility is equivariant flat base change.

\begin{proposition}{Equivariant flat base change}{EqFlatBaseChange}
  Consider a fibre square of finite algebraic groups and a fibre square of algebraic varieties,
  \begin{center}
    \begin{tikzcd}[alt={Two fibre squares for equivariant base change. On the left, K times_H G maps to G by bar psi and to K by bar varphi, while G maps to H by varphi and K maps to H by psi. On the right, Z times_Y X maps to X by bar g and to Z by bar f, while X maps to Y by f and Z maps to Y by g.}]
K \times_H G \arrow[d, "\bar \varphi"] \arrow[r, "\bar \psi"] & G \arrow[d, "\varphi"] & Z \times_Y X \arrow[d, "\bar f"] \arrow[r, "\bar g"] & X \arrow[d, "f"] \\
K \arrow[r, "\psi"]                                           & H                      & Z \arrow[r, "g"]                                     & Y
\end{tikzcd}
  \end{center}
  where $X$ is a $G$-variety, $Y$ an $H$-variety, and $Z$ a $K$-variety. Assume that $\varphi$ and $\psi$ are surjective, that all morphisms of varieties are equivariant with respect to the corresponding group homomorphisms, that $f$ is proper, and that $g$ is flat. Put $Q=\ker\varphi$ and $L=\ker\psi$. Then $\bar\varphi$ and $\bar\psi$ are surjective,
  \[\ker\bar\varphi\cong Q,\qquad\ker\bar\psi\cong L,\]
  and for every $\E\in\D_G^b(X)$ there is a canonical isomorphism in $\D_K^b(Z)$,
  \[g^*\R f_*^Q\E \xrightarrow{\;\sim\;} \R\bar f_*^Q\bar g^*\E.\]
\end{proposition}
\begin{proof}
  The assertions about surjectivity and kernels follow directly from the definition of the fibre product of groups. Since $f$ is proper and $g$ is flat, $\bar f$ is proper and $\bar g$ is flat. In particular, $g^*$ and $\bar g^*$ are exact, while $\R f_*^Q$ and $\R\bar f_*^Q$ preserve bounded coherent cohomology.

  The underived adjunction $\bar g^*\dashv \bar g_*^L$ gives a unit $\mathrm{id}\to \bar g_*^L\bar g^*$ on $\qcoh_G X$. Applying $f_*^Q$ and using the underived composition $f_*^Q\bar g_*^L \cong g_*^L\bar f_*^Q$ yields a natural transformation \[f_*^Q \longrightarrow f_*^Q\bar g_*^L\bar g^* \cong g_*^L\bar f_*^Q\bar g^*.\] By the underived adjunction $g^*\dashv g_*^L$, this corresponds to a canonical base-change morphism of functors $\beta: g^* f_*^Q \to \bar f_*^Q\bar g^*$. Let $\E\in\D_G^b(X)$ and choose a bounded-below injective resolution $\E\xrightarrow{\sim} I^\bullet$ in $\qcoh_G X$, so that $\R f_*^Q\E \cong f_*^Q I^\bullet$ in $\D^+(\qcoh_H Y)$. Since $g^*$ and $\bar g^*$ are exact, $g^*\R f_*^Q\E \cong g^* f_*^Q I^\bullet$ and $\bar g^*\E \cong \bar g^* I^\bullet$. Choose a bounded-below injective resolution $\bar g^* I^\bullet \xrightarrow{\sim} J^\bullet$ in $\qcoh_{K\times_H G}(Z\times_Y X)$, so that $\R\bar f_*^Q\bar g^*\E \cong \bar f_*^Q J^\bullet$. Composing $\beta$ applied termwise to $I^\bullet$ with $\bar f_*^Q$ of the resolution gives a morphism
  \[
    g^* f_*^Q I^\bullet \xrightarrow{\;\beta_{I^\bullet}\;} \bar f_*^Q\bar g^* I^\bullet \longrightarrow \bar f_*^Q J^\bullet,
  \]
  which defines the canonical base-change morphism $g^*\R f_*^Q\E \to \R\bar f_*^Q\bar g^*\E$ in $\D^+(\qcoh_K Z)$. Since both sides have bounded coherent cohomology sheaves, this in fact lands in $\D_K^b(Z)$.

  Now we verify that the map is an isomorphism.
  Because $Q$ is finite and we work over $\C$, taking $Q$-invariants is exact, and hence our morphism is the $Q$-invariants of the ordinary flat base-change morphism
  \[
    g^*\R f_*\E \longrightarrow \R\bar f_*\bar g^*\E.
  \]
  Since $f$ is proper (hence quasi-compact and quasi-separated) and $g$ is flat, ordinary flat base change is an isomorphism on underlying quasi-coherent sheaves. Applying the exact functor $(-)^Q$ preserves isomorphisms, so $g^*\R f_*^Q\E \xrightarrow{\sim} \R\bar f_*^Q\bar g^*\E$ is an isomorphism in $\D_K^b(Z)$.
\end{proof}

We list a handful of other compatibilities. Since the varieties are smooth, all bounded coherent complexes below may be resolved by perfect complexes (complexes of locally free sheaves with bounded cohomology).
\begin{proposition}{}{}
  Let $f:X \to Y$ be a $\varphi$-equivariant morphism of smooth $G,H$-varieties. Let $\mathcal K,\mathcal L,\mathcal L'\in\D^b_G(X)$ and $\mathcal M,\mathcal N\in\D^b_H(Y)$. Then
  \begin{enumerate}
    \item $\displaystyle \L f^* \mathcal M \tens{\L} \L f^* \mathcal N \cong \L f^*(\mathcal M\tens{\L}\mathcal N)$,
    \item $\displaystyle \L f^*\R\shom_{\O_Y}(\mathcal M,\mathcal N)\cong
      \R\shom_{\O_X}(\L f^*\mathcal M,\L f^*\mathcal N)$,
    \item the derived dual $\mathcal K^\vee=\R\shom_{\O_X}(\mathcal K,\O_X)$ satisfies
      \[\mathcal K^{\vee\vee}\cong\mathcal K,\qquad
        \mathcal K^\vee\tens{\L}\mathcal L\cong\R\shom_{\O_X}(\mathcal K,\mathcal L),\]
    \item $\displaystyle\R\shom_{\O_X}(\mathcal K,\mathcal L)\tens{\L}\mathcal L'
      \cong\R\shom_{\O_X}(\mathcal K,\mathcal L\tens{\L}\mathcal L')$.
  \end{enumerate}
\end{proposition}
Each identity reduces, after replacing the first argument by a bounded complex of locally free sheaves, to the corresponding underived version. The overarching lesson here is that most relations between the various functors on sheaves can be replaced by a derived version by replacing the sheaf with an appropriate adapted class.

There is one more relationship that we should discuss, which is not a simple formal consequence of the definition of derived functors: equivariant Grothendieck--Verdier duality. The ordinary theorem and its boundedness hypotheses can be found in \cite{Neeman}; see also \cite{Hartshorne-RD}. In our finite-group setting, the equivariant statement follows more or less by the same methods as in the ordinary case, except one needs to be slightly more careful about the equiavariant structure (as always).

\begin{theorem}[label=EqGrothDual]{Equivariant Grothendieck-Verdier duality}{}
  Let $f:X\to Y$ be a proper $\varphi$-equivariant morphism of separated schemes of finite type over $\C$, with $\varphi:G\to H$ surjective and $Q=\ker\varphi$. The equivariant direct image
  \[\R f_*^Q:\D_{\qcoh,G}(X)\longrightarrow\D_{\qcoh,H}(Y)\]
  has a right adjoint whose restriction to bounded-below complexes we denote by $f^{!,Q}$. For $\F\in\D^-_{{\rm coh},G}(X)$ and $\E\in\D^+_{\qcoh,H}(Y)$, there is a natural isomorphism
  $$\R f_*^Q\R\shom_{\O_X}(\F,f^{!,Q}\E)\xrightarrow{\;\sim\;}
    \R\shom_{\O_Y}(\R f_*^Q\F,\E),$$
  functorial in both arguments.
\end{theorem}
\begin{proof}
  Forgetting the group actions, ordinary Grothendieck-Verdier duality for the proper morphism $f:X\to Y$ provides a right adjoint $f^!$ to $\R f_*$ on bounded-below complexes, with a natural adjunction isomorphism \[\hom_{\D(X)}(\F, f^!\E) \xrightarrow{\;\sim\;} \hom_{\D(Y)}(\R f_*\F, \E), \] as well as a local isomorphism for $\F\in\D^-_{{\rm coh}}(X)$ and $\E\in\D^+_{\qcoh}(Y)$, \[\R f_*\R\shom_{\O_X}(\F, f^!\E) \xrightarrow{\;\sim\;} \R\shom_{\O_Y}(\R f_*\F, \E).\]

  Regard $\E\in\D^+_{\qcoh,H}(Y)$ as a $G$-equivariant object via $\varphi:G\to H$, so that $Q=\ker\varphi$ acts trivially on both $Y$ and $\E$. Because $f$ is $\varphi$-equivariant and $f^!$ is canonical, $f^!\E$ inherits a natural $G$-linearization; we denote this $G$-equivariant object by $f^{!,Q}\E$. The ordinary duality isomorphism is compatible with these $G$-actions and therefore restricts to an isomorphism \[ \hom_{\D_G(X)}(\F, f^{!,Q}\E) \xrightarrow{\;\sim\;} \hom_{\D_G(Y)}(\R f_*\F, \E).\]

  Now let $\mathcal A\in\D_{\qcoh,G}(Y)$. Since $Q$ acts trivially on $\E$, it follows from past adjunctions that \[\hom_G(\mathcal A, \E) \cong \hom_H(\mathcal A^Q, \E). \] Taking $\mathcal A = \R f_*\F$ and recalling that $\R f_*^Q\F = (\R f_*\F)^Q$, we obtain
  \[
    \hom_{\D_G(X)}(\F, f^{!,Q}\E)
    \cong \hom_{\D_G(Y)}(\R f_*\F, \E)
    \cong \hom_{\D_H(Y)}(\R f_*^Q\F, \E),
  \]
  which shows that $f^{!,Q}$ is right adjoint to $\R f_*^Q$.

  To obtain the sheaf-Hom isomorphism, apply the exact functor $(-)^Q$ to the $G$-equivariant local duality isomorphism \[\R f_*\R\shom_{\O_X}(\F, f^{!,Q}\E) \xrightarrow{\;\sim\;} \R\shom_{\O_Y}(\R f_*\F, \E).\]
  By definition, the left-hand side becomes $\R f_*^Q\R\shom_{\O_X}(\F, f^{!,Q}\E)$. On the right-hand side, since $Q$ acts trivially on $Y$ and on $\E$, every open subset of $Y$ is $Q$-invariant hence 
  \[
    \big(\R\shom_{\O_Y}(\R f_*\F, \E)\big)^Q
    \cong \R\shom_{\O_Y}\big((\R f_*\F)^Q, \E\big)
    = \R\shom_{\O_Y}(\R f_*^Q\F, \E).
  \]
  Combining the two sides gives the desired functorial isomorphism
  \[
    \R f_*^Q\R\shom_{\O_X}(\F, f^{!,Q}\E) \xrightarrow{\;\sim\;} \R\shom_{\O_Y}(\R f_*^Q\F, \E). \qedhere
  \]
\end{proof}

\noindent As before, $f^{!,Q}\O_Y$ is the equivariant relative dualizing complex. If $f$ is also smooth of relative dimension $r$\footnote{Here ``smooth of relative dimension $r$'' means that every nonempty fibre is smooth and equidimensional of dimension $r$; equivalently, $f$ is flat with smooth fibres and $\Omega_{X/Y}$ is locally free of rank $r$.}, then
  $$f^{!,Q}\E\cong\L f^*\E\tens{L}\omega_{X/Y}[r],\qquad
    f^{!,Q}\O_Y\cong\omega_{X/Y}[r],$$
  where $\omega_{X/Y}=\bigwedge^r\Omega_{X/Y}$ has its natural $G$-equivariant structure. Since $f$ is flat, $\L f^*\E$ may be written $f^*\E$ here.

  If $X$ is proper and smooth of dimension $r$ over $\C$, and $\F$ is locally free, applying duality to the structure morphism gives
  $$H^q_G(X,\F^\vee\otimes\omega_X)\cong
    \operatorname{Ext}^q_G(\F,\omega_X)\cong H_G^{r-q}(X,\F)^*.$$
  This is Serre duality combined with taking $G$-invariants; the $[r]$ in $f^{!,G}\O_{\spec\C}\cong\omega_X[r]$ accounts precisely for the indices $q$ and $r-q$.

\subsection{The Affine Plane}
So far we have spent a considerable amount of effort to describe the basics of equivariant derived categories on a general variety. For our purposes however, we are interested purely in the case when $X = \C^2$, so let us turn to that now. Let $G$ be a finite subgroup of $\operatorname{SL}(2,\C)$, and let $G$ act tautologically on $\C^2 = \spec \C[x,y]$. Since $\qcoh \C^2 \cong \C[x,y]\text{-Mod}$, we expect that $\qcoh_G \C^2$ will also be a module category over some ring. Of course the right guess is that of a $G$-equivariant module (see Definition \ref{definition:EqModule}).

Put $R=\C[x,y]$. Let $\mathcal M$ be a $G$-equivariant sheaf on $\C^2$ and $M=\Gamma(\C^2,\mathcal M)$. For $g\in G$, the equivariant structure gives
\[\tilde\psi_g:\Gamma(\C^2,\mathcal M)\cong\Gamma(\C^2,g^*\mathcal M).\]
On global sections,
\[\Gamma(\C^2,g^*\mathcal M)\cong R\otimes_{R,g}M,\]
where the right-hand $R$-module structure on $M$ is twisted by the automorphism $g:R\to R$ induced on functions, that is, $r \otimes m = 1 \otimes g(r) m$. We identify this module with $M$ as a $\C$-vector space by $m\mapsto1\otimes m$.

Define $\Psi(g,m)=\tilde\psi_g(m)$ under this identification. The unit and cocycle conditions give $\Psi(e,m)=m$ and $\Psi(gh,m)=\Psi(g,\Psi(h,m))$, while the twisted $R$-action gives
\[\Psi(g,rm)=g(r)\Psi(g,m).\]
Thus $M$ is precisely a $G$-equivariant $R$-module. Conversely, such a module determines an equivariant sheaf, and the two notions of morphism agree under global sections; this proves the asserted equivalence of categories.

The obvious corollary to this is via Proposition \ref{proposition:EqModsAndRngs},
\begin{corollary}{}{}
  There is an equivalence of categories \[\qcoh_G\C^2 \cong \C[x,y]\text{-Mod}_G \cong \C[x,y]\#[G]\text{-Mod}.\] Hence \[\D^b_G(\C^2) \cong \D^b(\C[x,y]\#[G]\text{-mod}),\] where the latter is the derived category of finitely generated\footnotemark\ modules over the crossed product algebra.
\end{corollary}
\footnotetext{Indicated by the lowercase ``m" in mod.}
This is certainly a nontrivial simplification, and can assist in giving very explicit descriptions of the derived category in many cases.
More generally, we saw earlier that on a (quasi-projective) variety where the group acts trivially the equivariant $\O_X$ modules were simply $\O_X[G]$ modules, but now we again see the generalization to when the group does not act trivially. Indeed as we have seen earlier, if $X$ is any variety upon which a finite group acts, then there is a coherent sheaf of algebras $\pi_*\O_X\#[G]$ on $X/G$ such that the category of $\O_X\#[G]$-modules is equivalent to the equivariant $\O_X$ modules \cite{ChanIngalls}. We won't use this fact much, but it is nice to have such a clear characterization of the objects we are dealing with and have such a nice parallel to the representation theory of algebras which we discussed earlier.

Let us use this equivalence to explore the equivariant derived category on $\C^2$.  Write $S=R\#[G]$; the category $S\text{-Mod}$ has enough projectives and injectives. When $G=\mathbbm1$, Quillen--Suslin says that finitely generated projective $R$-modules are free. Geometrically, a finitely generated projective module corresponds to an algebraic vector bundle, which is therefore trivial as an ordinary bundle. An equivariant structure is additional data, however, so such a module is free \emph{as an $R$-module}, not necessarily as an $S$-module. For example, if $C_2$ acts linearly and nontrivially and $\C_{\rm sgn}$ is its sign representation, then $R\otimes_\C\C_{\rm sgn}$ with diagonal action is projective over $R\#[C_2]$ by the criterion below. Its $R$-rank is $1$, whereas every nonzero finitely generated free $R\#[C_2]$-module has even $R$-rank.

Recall also that an object $P$ in an abelian category is projective if and only if $\hom(P,-)$ is exact. The precise comparison between projectivity over $R$ and over $S$ uses this criterion together with the fact that $S$ is free as an $R$-module.

For any $S$-modules $M,N$,
\[\hom_S(M,N)=\hom_R(M,N)^G.\]
Choose an $S$-projective resolution $P_\bullet\to M$. Since $S=\bigoplus_{g\in G}R\cdot g$ is free over $R$ and $R$ is a direct $R$-module summand of $S$, every $P_i$ is projective over $R$. Applying $\hom_R(-,N)$ and then the exact functor of $G$-invariants therefore gives
\[\operatorname{Ext}^i_S(M,N)\cong\operatorname{Ext}^i_R(M,N)^G.\]

\begin{proposition}{}{}
  An $S$-module $M$ is projective if and only if its underlying $R$-module is projective.
\end{proposition}
\begin{proof}
  If $M$ is projective over $R$, then $\hom_R(M,-)$ is exact. Since $G$-invariants are exact, $\hom_S(M,-)$ is therefore exact as well. Conversely, an $S$-projective module is a direct summand of a free $S$-module. The underlying $R$-module of a free $S$-module is free, so the underlying $R$-module of $M$ is projective.
\end{proof}

We can also relate $S$-modules to representations of $G$. If $M$ is an $S$-module and $V$ a $\C[G]$-module, the diagonal action on $M\otimes_\C V$ is
\[(r\otimes g)(m\otimes v)=(r\otimes g)m\otimes g(v).\]
In particular, define $I(V)=R\otimes_\C V$ with diagonal $S$-action. The assignment $V\mapsto I(V)$ is faithful, and every $I(V)$ is projective over $S$ because its underlying $R$-module is free. If $V$ is finite-dimensional, $I(V)$ is finitely generated.

The Ext identity above and $\operatorname{gl.dim}R=2$ give $\operatorname{Ext}^i_S(M,N)=0$ for $i>2$, so $S$ has global dimension at most $2$. Hence every $S$-module has a projective resolution of length at most $2$. If $M$ is finitely generated, the terms can be chosen finitely generated; their underlying $R$-modules are then free by Quillen--Suslin, although the terms need not be free over $S$. We now recall the Koszul construction used for explicit resolutions on $\C^2$ and elsewhere.

Let $\E$ be a locally free sheaf of rank $n$ on a smooth variety $X$, and let $s$ be a global section of $\E$. Then $s$ determines $\O_X\to\E$ and by duality $d_1:\E^\vee\to\O_X$. The image of $d_1$ is the ideal sheaf of the zero scheme $Z(s)$. The Koszul complex $K(s)$ is
\[0 \to \bigwedge^n \E^\vee \to \bigwedge^{n-1}\E^\vee \to \cdots \to \E^\vee \overset{d_1}{\to} \O_X \to 0,\]
where
$$d_p(t_1\wedge\cdots\wedge t_p)=
  \sum_{j=1}^p(-1)^{j-1}t_j(s)\,
  t_1\wedge\cdots\wedge\hat{t_j}\wedge\cdots\wedge t_p,$$
and the hat denotes omission.

At $x\in X$, a local basis of $\E$ represents $s$ by $(a_1,\ldots,a_n)$ in $\O_{X,x}$, and $K(s)_x$ is the ordinary Koszul complex $K(a)$ \cite{Eisenbud-CommAlg}. If $x\notin Z(s)$, some $a_i$ is a unit and $K(s)_x$ is exact. If $x\in Z(s)$ and $(a_1,\ldots,a_n)$ is a regular sequence, the augmented complex is a finite free resolution of $\O_{Z(s),x}$. We call $s$ a \emph{regular section} when this regular-sequence condition holds at every $x\in Z(s)$. For regular $s$, the resulting Koszul resolution is
\[0 \to \bigwedge^n \E^\vee \to \bigwedge^{n-1}\E^\vee \to \cdots \to \E^\vee \overset{d_1}{\to} \O_X \to \O_{Z(s)} \to 0.\]

\begin{example}{}{}
  Consider $X = \P^n$, and let $Y \subset X$ be a hypersurface of degree $d$. Then by definition, $Y$ is the zero locus of a global section of $\O_{\P}(d)$, and hence determines a morphism $\O_{\P}(-d) \to \O_{\P}$ (which is injective). By the fact that this is codimension one, we have that at any point in $Y$ we get a regular sequence, and the Koszul resolution applied to the map gives a finite free resolution:
  \[0 \to \O_\P(-d) \to \O_\P \to \O_Y \to 0,\] which is exactly the ``standard" exact sequence for a divisor.
\end{example}

\begin{example}{}{}
  Let $X=\C^2$ and let $\O_0$ be the skyscraper sheaf at the origin, corresponding to $\C=R/(x,y)$. If $Q$ is the two-dimensional space of linear forms, the Koszul resolution is
  $$0\longrightarrow R\otimes\bigwedge^2Q\xrightarrow{\;d_2\;}
    R\otimes Q\xrightarrow{\;d_1\;}R\longrightarrow\C\longrightarrow0.$$
  In the bases determined by $x,y$, the maps are $d_2=(-y,x)^T$ and $d_1=(x,y)$. Applying $\hom_R(-,\C)$ makes both differentials zero, since their scalar coefficients lie in $(x,y)$. Consequently
  $$\sext_{\O_X}^k(\O_0,\O_0)\cong
    \bigwedge^k(T_0X)\otimes_\C\O_0,\qquad
    \operatorname{Ext}^k_{\O_X}(\O_0,\O_0)\cong\bigwedge^k(T_0X),$$
  with dimensions $1,2,1$ for $k=0,1,2$ and zero for $k>2$.

  Now let $W$ be a finite-dimensional $G$-representation and $S=R\#[G]$. Tensoring the resolution with $W$ gives the $S$-projective Koszul resolution of $\O_0\otimes W$, with terms $R\otimes\bigwedge^pQ\otimes W$. For any representation $A$,
  \[\hom_S(R\otimes A,\C)\cong\hom_G(A,\C).\]
  The differentials again vanish after applying $\hom_S(-,\C)$, so
  $$\operatorname{Ext}_S^p(\O_0\otimes W,\O_0)\cong
    \left(\bigwedge^pQ^\vee\otimes W^\vee\right)^G,
    \qquad p=0,1,2,$$
  and these groups vanish for $p>2$. For $G\subset\operatorname{SL}_2(\C)$, $\bigwedge^2Q$ is the trivial representation, so the last Koszul term is $R\otimes W$; this determinant triviality is part of the equivariant computation.
\end{example}

\section{Fourier-Mukai Transforms}

The first instance of a Fourier-Mukai functor was introduced by Mukai \cite{Mukai-Abelian} when he applied it to study the derived category of an abelian variety and its dual. Abelian varieties are algebraic groups (Definition \ref{definition:AlgGroup}) which are complete, and this additional requirement actually forces them to be abelian algebraic groups, hence the name. Over $\C$ with the complex topology, abelian varieties are complex projective tori. The dual of an abelian variety $X$ is another abelian variety $\hat{X}$ which acts as a fine moduli space for degree zero line bundles on $X$, see the lectures by Kleiman \cite{FGAexplained} for a modern treatment. The condition to be a fine moduli space is similar to the representability of the Hilbert functor we discussed earlier; in particular it implies the existence of a \emph{universal bundle} $\mathcal{P}$ on the product $X \times \hat{X}$ (sometimes called the Poincar\'e bundle) whose restriction $\mathcal{P}|_{X \times \{\xi\}}$ to $\xi \in \hat{X}$ is precisely the line bundle on $X$ defined by $\xi$. 

Mukai then wanted to show that $\D^b(X) \cong \D^b(\hat X)$. The key idea is to mimic the notion of an integral transform in analysis. An integral functor between two function spaces is roughly defined to be something of the form \[K(f)(x) = \int K(x,y) f(y) \, dy.\] In our context, the pullback corresponds to regarding $f(y)$ as a function of both $x$ and $y$, tensor product is the multiplication by $K(x,y)$, and the integral is the pushforward. In the context of abelian varieties over $\C$ the natural integral transform which arises is the Fourier transform, hence the name. Now if $X \overset{p}{\leftarrow} X \times \hat X \overset{q}{\rightarrow} \hat X$ are the projections, Mukai defined the functor \[\Phi_{\mathcal{P}}^{X \to \hat X} (\F) = \R q_* ( \L p^* \F \tens{\L} \mathcal{P} )\] which maps $\D^b(X)$ to $\D^b(\hat X)$. Further, Mukai proved that this gave an equivalence of categories. Derived equivalences between non-isomorphic varieties are now known in several geometric contexts; abelian varieties and Calabi--Yau varieties provide early examples.

More generally consider two smooth quasi-projective varieties $X$ and $Y$ over a field $k$, and denote by $X \overset{p}{\leftarrow} X \times Y \overset{q}{\rightarrow} Y$ the projections. Now fix some object $\mathcal{E}$ in $\D^b(X \times Y)$, called the ``kernel'' of the transform. We can then define the integral functor (or integral transform) with kernel $\mathcal{E}$ as the functor \[\Phi_{\mathcal{E}}^{X \to Y}(\F) = \R q_*(\L p^* \F \tens{\L} \mathcal{E}).\]
Suppose that every cohomology sheaf of $\E$ has support proper over $Y$. Then the derived pushforward above preserves bounded coherent cohomology, and smoothness ensures that the derived tensor product is again bounded; thus $\Phi_{\E}^{X\to Y}$ defines a functor $\D^b(X)\to\D^b(Y)$. More generally, we use the same expression whenever the constituent functors are otherwise known to preserve bounded coherent objects. We can slightly simplify the formula: since the projections are flat morphisms, $p^*$ is exact, hence $\L p^* = p^*$.

\begin{revblock}
\begin{definition}{}{}
  An integral transform $\Phi_{\mathcal{E}}^{X \to Y}$ is called a Fourier-Mukai transform if it is an equivalence of categories.
\end{definition}
\end{revblock}

Let's first tackle an example of an integral functor. As we will see, most functors that we have considered so far are hidden examples of an integral transform, and it's actually surprisingly hard to find a functor of geometric interest that is not an example of one. Here we see that a suitable choice of kernel $\E$ defines an integral functor which is the same as the derived pushforward $\R f_*$.

\begin{example}{}{}
Consider a proper morphism $f:X \to Y$ between smooth quasi-projective varieties. Then the derived functor $\R f_*$ can be expressed as the integral functor with kernel $\O_{\Gamma_f}$. Indeed, put $\gamma_f=(\mathrm{id}_X,f):X\to X\times Y$. The graph sheaf is $\O_{\Gamma_f}=\gamma_{f*}\O_X$, and its support is proper over $Y$ because $f$ is proper.

\begin{center}
  \MathCollectFalse
  \begin{tikzcd}[alt={Graph construction for pushforward as an integral transform. The variety X maps by gamma_f to the product X times Y. The product projects by p_1 to X and by p_2 to Y. Composing gamma_f with p_1 gives the identity on X; composing it with p_2 gives f.}]
X \arrow[rr, "\gamma_f"] &  & X \times Y \arrow[ld, "p_1"'] \arrow[rd, "p_2"] &  \\
 & X &  & Y
\end{tikzcd}
  \MathCollectTrue
\end{center}

\noindent Note that $p_1 \circ \gamma_f = \mathrm{id}_X$ and $p_2 \circ \gamma_f = f$. Then
\[\Phi_{\O_{\Gamma_f}}^{X \to Y}(\F) = \R p_{2*}(p_1^* \F \tens{\L} \R\gamma_{f*} \O_X).\]
By the projection formula, this is equal to
\[\R p_{2*}\bigl(\R\gamma_{f*}[\L\gamma_f^* p_1^* \F \tens{\L} \O_X]\bigr) = \R(p_2 \circ \gamma_f)_*\bigl((p_1\circ\gamma_f)^*\F\bigr).\]
This is $\R f_*(\F)$.

As a special case of this calculation, the identity on $\D^b(X)$ is represented by $\O_{\Delta}$. This bounded-coherence assertion also holds when $X$ is not proper, since the calculation itself identifies the transform with the identity. If $X$ is smooth projective, uniqueness in Orlov's theorem below also shows that $\O_\Delta$ is the only representing kernel up to isomorphism.
\end{example}

\begin{example}{}{}
  Let $Y = X$, and let $\mathcal{L}$ be a line bundle on $X$. If $\delta:X\to X\times X$ is the diagonal, set $\E = \delta_*\mathcal L$. Then $\Phi_{\E}^{X \to X}(-) \simeq (-) \otimes \mathcal{L}$. Indeed, the projection formula and $p\circ\delta=q\circ\delta=\mathrm{id}_X$ give
  \[\Phi_{\delta_*\mathcal L}(\F)\simeq \R q_*\delta_*\bigl(\L\delta^*p^*\F\tens{\L}\mathcal L\bigr)\simeq \F\tens{\L}\mathcal L.\]
  The final tensor product is underived because $\mathcal{L}$ is locally free. As in the preceding example, the calculation shows directly that this functor preserves bounded coherent objects.
\end{example}

It is also true that these functors are closed under composition. Indeed, let $\Phi_{\mathcal{E}}^{X \to Y}$ and $\Phi_{\mathcal{K}}^{Y \to Z}$ be two integral transforms. If we define the convolution of two kernels to be \[\mathcal{E} * \mathcal{K} := \R \pi_{XZ*}(\pi^*_{XY}(\mathcal{E}) \tens{\L} \pi^*_{YZ}(\mathcal{K})),\] then $\Phi_{\mathcal{K}}^{Y \to Z} \circ \Phi_{\mathcal{E}}^{X \to Y} \simeq \Phi_{\mathcal{E}*\mathcal{K}}^{X \to Z}$. We will prove this below in the equivariant case, and the result in this context can be recovered by taking all groups to be trivial. If $\E$ and $\mathcal K$ satisfy the proper-support hypotheses over $Y$ and $Z$ respectively, then the support of $\E*\mathcal K$ is contained in $(\operatorname{Supp}\E)\times_Y(\operatorname{Supp}\mathcal K)$ and is proper over $Z$.

With all of this, it is a reasonable question to ask what kinds of functors cannot be realized as integral transforms. The answer is surprising, and the following theorem is due to Orlov \cite{Orlov}.

\begin{revblock}
\begin{theorem}{}{}
  Let $X$ and $Y$ be two smooth projective varieties over $k$ and let $F: \D^b(X) \to \D^b(Y)$ be a fully faithful exact $k$-linear functor which admits a left and right adjoint. Then there exists a unique (up to isomorphism) object $\mathcal{E}$ of $\D^b(X \times Y)$ such that $F$ is isomorphic to the integral transform $\Phi_{\mathcal{E}}^{X \to Y}$.
\end{theorem}
\end{revblock}

\noindent More surprising, there are several generalizations of this, the strongest statements due to T\"oen, Lunts and Orlov (see \cite{LuntsOrlov-Uniqueness} and references therein). 

Another very nice fact is that in the proper setting adjoints of integral transforms are also integral transforms, and have a very explicit description.

\begin{proposition}[label=FM-Adjoints]{}{}
  Let $X$ and $Y$ be smooth projective varieties over $k$ and let $n=\dim X$, $m = \dim Y$. Given an integral transform $\Phi^{Y \to X}_\E$ with kernel $\E\in\D^b(Y\times X)$, write $\E^\vee=\R\shom(\E,\O_{Y\times X})$. Let $\sigma:Y\times X\to X\times Y$ exchange the factors and put $\widetilde{\E^\vee}=\sigma_*\E^\vee$. On $X\times Y$, let $p$ and $q$ be the projections to $X$ and $Y$. Then the right and left adjoints of $\Phi_\E^{Y\to X}$ are respectively
  $$\Phi^{X \to Y}_{\widetilde{\E^\vee}\otimes q^*\omega_{Y/k}[m]}
  \quad\text{and}\quad
  \Phi^{X \to Y}_{\widetilde{\E^\vee}\otimes p^*\omega_{X/k}[n]}.$$
\end{proposition}

\noindent We encourage the reader to work through the proof of this using Grothendieck-Verdier duality. The final reconstruction result which we will reference is due to Bondal-Orlov (a proof is given in \cite{Huybrechts-DC}).

\begin{theorem}{}{}
  Let $X$ and $Y$ be two smooth complex projective varieties. If $\omega_X$ is ample or antiample and there is an exact $\C$-linear equivalence $\D^b(X) \cong \D^b(Y)$, then $\omega_Y$ is also ample or antiample, and $X \cong Y$.
\end{theorem}

\noindent The original proof explicitly constructs the morphism by looking at so-called ``point objects'' and ``invertible objects'' in the derived category. The former are used to construct a homeomorphism on the underlying spaces, and the latter to construct an isomorphism between canonical rings, and taking the projective spectrum of both sides completes the proof.

Of course, if we instead work in equivariant derived categories, we need to be slightly more careful. Since (to the best of my knowledge) we do not have an equivariant version of Orlov's characterization, we say that an equivariant integral functor which is an equivalence of triangulated categories is an \emph{equivariant Fourier-Mukai functor} if there exists an object $\mathcal{Q} \in\D^b_{H \times G}(Y \times X)$ such that the quasi-inverse functor is isomorphic to $\Phi_{\mathcal{Q}}^{Y\to X}$. Here $X$ is a $G$-variety and $Y$ an $H$-variety, with $G$ and $H$ finite, and all varieties are smooth and quasi-projective over $\C$. The product $X \times Y$ is naturally a $G \times H$-variety. Given the projections $X \overset{p}{\leftarrow} X \times Y \overset{q}{\rightarrow} Y$ and the group projections $G \leftarrow G \times H \rightarrow H$, an object $\mathcal{P} \in \D^b_{G \times H}(X \times Y)$ defines
\[\Phi_{\mathcal{P}}^{X \to Y}(\F)=\R q_*^{G\times \mathbbm{1}}(p^*\F \tens{\L} \mathcal{P}).\]
As in the non-equivariant case, if every cohomology sheaf of $\mathcal P$ has support proper over $Y$, this formula gives a functor $\D^b_G(X)\to\D^b_H(Y)$; we also use it whenever bounded coherent cohomology is preserved for another stated reason. Taking invariants under the source group is exact because the groups are finite and the base field is $\C$.

As in the non-equivariant case, such functors are closed under composition, with the composition having a kernel of the same overall form, but with the inherited equivariant structure.

\begin{proposition}[label=FM-Comp]{}{}
  Equivariant integral transforms (and hence equivariant Fourier-Mukai transforms) are closed under composition. Namely $\Phi_{\mathcal{K}}^{Y \to Z} \circ \Phi_{\mathcal{E}}^{X \to Y} \simeq \Phi^{X \to Z}_{\mathcal{E} * \mathcal{K}}$, where \[\E*\mathcal K:=\R\pi_{XZ*}^{\mathbbm{1} \times H \times \mathbbm{1}} (\pi_{XY}^*\mathcal{E} \tens{\L} \pi_{YZ}^*\mathcal{K}).\] Under the analogous proper-support hypotheses on $\E$ and $\mathcal K$, the convolution again has support proper over $Z$.
\end{proposition}

\begin{proof}
  Let $X$, $Y$, and $Z$ be $G$, $H$, and $K$-varieties respectively, and consider the diagram:
\begin{center}
\MathCollectFalse
\begin{tikzcd}[alt={Projection diagram for convolution of integral kernels. The triple product X times Y times Z projects to the three pairwise products X times Y, X times Z, and Y times Z. These then project to X, Y, and Z, with arrows labeled by the corresponding projections. The diagonal paths through X times Z and Y times Z cross over one another.}]
& X \times Y \times Z \arrow[ld, "\pi_{XY}"'] \arrow[d, "\pi_{XZ}"] \arrow[rd, "\pi_{YZ}"] &  \\
X\times Y  \arrow[d, "\pi_X"'] & X \times Z \arrow[ld, "\pi_X"', near end] \arrow[rd, "\pi_Z",near end] & Y \times Z \arrow[d, "\pi_Z"] \arrow[ld, crossing over,"\pi_Y"',near end] \\
  X & Y \arrow[from=lu,crossing over, "\pi_Y", near end]& Z
\end{tikzcd}
\MathCollectTrue
\end{center}
The maps with the same labels in this diagram have different domains; in the last two lines below, $\pi_X$ and $\pi_Z$ are the projections from $X\times Z$. Then, being explicit about the equivariant pushforwards,
\begin{align*}
  (\Phi_{\mathcal{K}}^{Y \to Z} \circ \Phi_{\mathcal{E}}^{X \to Y}) (\F)
  & = \Phi_{\mathcal{K}}^{Y \to Z} (\R\pi_{Y*}^{G \times \mathbbm{1}}(\pi_X^* \F \tens{\L} \mathcal{E})) \\
  & = \R\pi_{Z*}^{H \times \mathbbm{1}} ( \pi_Y^* (\R\pi_{Y*}^{G \times \mathbbm{1}}(\pi_X^* \F \tens{\L} \mathcal{E})) \tens{\L} \mathcal{K}) \\
  & = \R\pi_{Z*}^{H \times \mathbbm{1}} \bigl(\R \pi_{YZ*}^{G \times \mathbbm{1} \times\mathbbm{1}} (\pi_{XY}^* (\pi_X^*\F \tens{\L} \mathcal{E})) \tens{\L} \mathcal{K}\bigr) \\
  & = \R(\pi_{Z}\circ \pi_{YZ})_*^{G \times H \times \mathbbm{1}} \bigl((\pi_X \circ \pi_{XY})^*\F \tens{\L} \pi_{XY}^*\mathcal{E} \tens{\L} \pi_{YZ}^*\mathcal{K}\bigr) \\
  & = \R\pi_{Z*}^{G \times \mathbbm{1}}\Bigl(\pi_{X}^*\F \tens{\L} \R\pi_{XZ*}^{\mathbbm{1} \times H \times \mathbbm{1}} (\pi_{XY}^*\mathcal{E} \tens{\L} \pi_{YZ}^*\mathcal{K})\Bigr) \\
  & = \R\pi_{Z*}^{G \times \mathbbm{1}}(\pi_{X}^*\F \tens{\L} (\mathcal{E} * \mathcal{K})) \\
  & \simeq \Phi^{X \to Z}_{\mathcal{E} * \mathcal{K}}(\F).
\end{align*}
The calculation uses Proposition \ref{proposition:EqFlatBaseChange} once and Proposition \ref{proposition:EqProjFormula} twice, together with compatibility of derived pullback and pushforward with composition and tensor products. The proper-support hypotheses justify the bounded coherent base-change and pushforward steps.
\end{proof}

We now identify the identity kernel in the equivariant setting.

\begin{lemma}[label=FM-IdentityKernel]{}{}
  Let $G$ be finite and let $X$ be a smooth quasi-projective complex $G$-variety. Let $\Delta_G\subset G\times G$ be the diagonal subgroup, and give $\O_{\Delta_X}$ its natural $\Delta_G$-equivariant structure. Define
  \[\mathcal I_\Delta:=\operatorname{Ind}_{\Delta_G}^{G\times G}\O_{\Delta_X}.\]
  Then $\Phi_{\mathcal I_\Delta}^{X\to X}\simeq\operatorname{Id}_{\D^b_G(X)}$. Its underlying ordinary sheaf is $\bigoplus_{g\in G}\O_{\Gamma_g}$, where $\Gamma_g=\{(x,gx):x\in X\}$, with the induced $G\times G$-action.

  If $G$ acts trivially on $X$, then $\mathcal I_\Delta=\O_{\Delta_X}\otimes\C[G]$, where the source copy of $G$ acts on $\C[G]$ by left multiplication and the target copy acts by $\delta_x\mapsto\delta_{xh^{-1}}$ for $h\in G$.
\end{lemma}
\begin{proof}
  Observe first that $G\times\mathbbm{1}$ is a complement to $\Delta_G$ in $G\times G$: every element of $G\times G$ factors uniquely as $(g,1)(h,h)$ with $g,h\in G$, and $(G\times\mathbbm{1})\cap\Delta_G=\{(1,1)\}$. Consequently, for any $\Delta_G$-equivariant complex $\mathcal A$ on $X$ (on which $G\times\mathbbm{1}$ acts trivially), the inclusion of the identity coset induces a natural isomorphism
  \[
    \big(\operatorname{Ind}_{\Delta_G}^{G\times G}\mathcal A\big)^{G\times\mathbbm{1}} \xrightarrow{\;\sim\;} \mathcal A
  \]
  in $\D^b_G(X)$, where the residual $G$ action agrees with the given action via the isomorphism $\Delta_G\xrightarrow{\sim}\mathbbm{1}\times G$.

  Now let $\Delta:X\hookrightarrow X\times X$ be the diagonal embedding, so that $\O_{\Delta_X}=\Delta_*\O_X$, and let $\F\in\D^b_G(X)$. By the projection formula for induction from $\Delta_G$ to $G\times G$, followed by the ordinary projection formula for $\Delta$, we have natural isomorphisms in $\D^b_{G\times G}(X\times X)$:
  \begin{align*}
    p^*\F \tens{\L} \mathcal I_\Delta
    &= p^*\F \tens{\L} \operatorname{Ind}_{\Delta_G}^{G\times G}(\Delta_*\O_X) \\
    &\simeq \operatorname{Ind}_{\Delta_G}^{G\times G}\!\big(\operatorname{Res}_{\Delta_G}^{G\times G}(p^*\F) \tens{\L} \Delta_*\O_X\big) \\
    &\simeq \operatorname{Ind}_{\Delta_G}^{G\times G}\!\big(\Delta_*(\Delta^*p^*\F)\big)
     = \operatorname{Ind}_{\Delta_G}^{G\times G}(\Delta_*\F),
  \end{align*}
  where $\Delta_*\F$ carries its natural $\Delta_G$-equivariant structure. Since $G$ is finite, $\operatorname{Ind}_{\Delta_G}^{G\times G}$ is a finite direct sum and therefore commutes with $\R q_*$. Because $q\circ\Delta=\mathrm{id}_X$, applying $\R q_*$ gives
  \[
    \R q_*(p^*\F \tens{\L} \mathcal I_\Delta)
    \simeq \operatorname{Ind}_{\Delta_G}^{G\times G}(\R q_*\Delta_*\F)
    \simeq \operatorname{Ind}_{\Delta_G}^{G\times G}\F.
  \]
  Taking $(G\times\mathbbm{1})$-invariants and applying the observation from the first paragraph yields a natural isomorphism
  \[
    \Phi_{\mathcal I_\Delta}^{X\to X}(\F)
    = \R q_*^{G\times\mathbbm{1}}(p^*\F \tens{\L} \mathcal I_\Delta)
    \simeq \big(\operatorname{Ind}_{\Delta_G}^{G\times G}\F\big)^{G\times\mathbbm{1}}
    \simeq \F,
  \]
  showing that $\Phi_{\mathcal I_\Delta}^{X\to X}\simeq\operatorname{Id}_{\D^b_G(X)}$.

  Finally, using $G\times\mathbbm{1}$ as a set of coset representatives for $(G\times G)/\Delta_G$, the underlying sheaf of $\operatorname{Ind}_{\Delta_G}^{G\times G}\O_{\Delta_X}$ decomposes as
  \[
    \bigoplus_{g\in G}(g^{-1},1)^*\O_{\Delta_X} = \bigoplus_{g\in G}\O_{\Gamma_g},
  \]
  since $(g^{-1},1)^{-1}(\Delta_X)=\{(x,gx):x\in X\}=\Gamma_g$. When $G$ acts trivially on $X$, every $\Gamma_g$ coincides with $\Delta_X$, so $\mathcal I_\Delta = \O_{\Delta_X}\otimes\C[G]$ with the induced left-multiplication action of $G\times\mathbbm{1}$ and right-inverse action $\delta_x\mapsto\delta_{xh^{-1}}$ of $\mathbbm{1}\times G$.
\end{proof}

\subsubsection{Geometric McKay Correspondence}

The Grothendieck group of $\coh X$, written $K_0(\coh X)$, is the free abelian group on elements of $\coh X$, modulo the relation $\F = \F'+\F''$ for every short exact sequence
\[0 \longrightarrow \F' \longrightarrow \F \longrightarrow \F'' \longrightarrow 0.\]
Given any complex $\F$ in $\D^b(X)$, we can then assign to it an element of $K_0(\coh X)$ by $[\F] = \sum (-1)^i [\F^i]$. This assignment turns a Fourier-Mukai transform $\Phi_{\mathcal{K}}^{X \to Y}$ into a $K$-theoretic integral transform, provided the constituent operations preserve bounded coherent cohomology.

More precisely, use $[\L f^*\F]$ for derived pullback when $f$ has finite Tor dimension, or when the relevant objects have bounded Tor amplitude. Similarly, the product is $[\F][\E]=[\F\tens{\L}\E]$ when this derived tensor remains bounded coherent, as it does on a smooth variety. For pushforward, require the morphism to be proper on the support of the object; for an integral transform this follows from the proper-support hypothesis on the kernel. Making these replacements in the definition of a Fourier-Mukai transform then yields the following commutative diagram:

\begin{center}
  \MathCollectFalse
  \begin{tikzcd}[alt={Commutative square for the K-theoretic integral transform. The top row is the integral transform with kernel K from the bounded derived category of X to that of Y. Both vertical maps take the class of a complex. The bottom row is the induced map from K-zero of X to K-zero of Y.}]
\mathrm{D}^b(X) \arrow[d, "{[-]}"'] \arrow[r, "\Phi_{\mathcal{K}}^{X \to Y}"] & \mathrm{D}^b(Y) \arrow[d, "{[-]}"] \\
K_0(X) \arrow[r, "{[\Phi]_{[\mathcal{K}]}^{X \to Y}}"] & K_0(Y)
\end{tikzcd}
  \MathCollectTrue
\end{center}

Hence a Fourier-Mukai transform (that is, an equivalence) induces an isomorphism of Grothendieck groups (but the converse is not true). In the proof of Theorem \ref{theorem:DerivedMckay}, the equivalence is given by an equivariant Fourier-Mukai transform. Since the universal family is finite over $X$, taking Euler characteristics in the equivariant class-level diagram gives
\[K_0(X) \cong K_0^G(\C^2).\]
Here $K_0^G(\C^2)$ denotes the Grothendieck group of $\D^b_G(\C^2)$; by smoothness it agrees with the Grothendieck group of $G$-equivariant vector bundles. The map
\[R(G)\longrightarrow K_0^G(\C^2),\qquad \rho\longmapsto[\rho\otimes\O_{\C^2}],\]
is an isomorphism from the representation ring, by \cite[Section 9]{BKR} (compare \cite{GSVerd-McKay}). Thus $K_0(X)\cong R(G)$ as abelian groups. This is the classical Gonzalez-Sprinberg and Verdier \emph{geometric McKay correspondence} \cite{GSVerd-McKay}.

\section{The Proof}

We begin now with the hard part, proving Theorem \ref{theorem:DerivedMckay}. The resolution $\pi_G:X = \hilb^G_{reg} \C^2 \to \C^2/G$ established in Theorem \ref{theorem:HilbertResolution} comes with a universal family $\mathcal{Z} \subset X \times \C^2$. Put $Y=\C^2/G$, let $\pi:\C^2\to Y$ be the quotient map, and form the commutative square
\begin{center}
  \MathCollectFalse
  \begin{tikzcd}[alt={Commutative square for the universal family. The universal family Z maps by q_1 to X and by q_2 to the affine plane C squared. The quotient map pi takes C squared to Y, and pi_G takes X to Y.}]
\mathcal{Z} \arrow[d, "q_1"'] \arrow[r, "q_2"] & \mathbb{C}^2 \arrow[d, "\pi"] \\
X \arrow[r, "\pi_G"'] & Y .
\end{tikzcd}
  \MathCollectTrue
\end{center}
Here $q_1$ is finite flat of degree $|G|$, $\pi$ is finite, and $\pi_G$ and $q_2$ are proper birational morphisms. Indeed, the incidence equations realize $\mathcal Z$ as a closed subscheme of $X\times_Y\C^2$, so properness of $q_2$ follows by base change from properness of $\pi_G$; over a free orbit, $q_2$ is an isomorphism.

It will be important to distinguish maps on the universal family from maps on its ambient product. Write $W=X\times\C^2$, let $i:\mathcal Z\hookrightarrow W$ be the inclusion, and let $p_1:W\to X$ and $p_2:W\to\C^2$ be the product projections. Thus $q_r=p_r\circ i$. We write $\O_{\mathcal Z}$ also for $i_*\O_{\mathcal Z}$ when no confusion is possible. Since $W$ is smooth, $\O_{\mathcal Z}$ is perfect; its support is finite over $X$ and proper over $\C^2$ by the preceding paragraph. Consequently the integral kernels below will preserve the bounded coherent derived categories.

As before, $G$ acts tautologically on $\C^2$ and trivially on $X$, and we identify $\D^b(X)$ with $\D^b_{\mathbbm{1}}(X)$. Define
$$\Phi(\F)=\Phi^{\C^2 \to X}_{\O_{\mathcal Z}}(\F)
:=\R p_{1*}^{G}\left(p_2^*\F\tens{\L}\O_{\mathcal Z}\right)
\simeq \left(\R q_{1*}\L q_2^*\F\right)^G$$
for $\F\in\D^b_G(\C^2)$. The derived dual
\[\O_{\mathcal Z}^{\vee}:=\R\shom_W(\O_{\mathcal Z},\O_W)\]
is again perfect and supported on $\mathcal Z$. In the reverse direction define
$$\Psi(\mathcal G)=\Phi^{X\to\C^2}_{\O_{\mathcal Z}^{\vee}[2]}(\mathcal G)
:=\R p_{2*}\left(p_1^*\mathcal G\tens{\L}\O_{\mathcal Z}^{\vee}[2]\right)$$
for $\mathcal G\in\D^b(X)$. Equivalently, since $\O_{\mathcal Z}$ is perfect:
\[\Psi(\mathcal G)\simeq \R p_{2*}\R\shom_W(\O_{\mathcal Z},p_1^*\mathcal G)[2].\]

\begin{proposition}[label=McKay-Adjoint]{}{}
The functor $\Psi$ is right adjoint to $\Phi$. More precisely, there are natural isomorphisms
$$\hom_{\D^b(X)}(\Phi(\F),\mathcal G)\cong
\hom_{\D^b_G(\C^2)}(\F,\Psi(\mathcal G)).$$
\end{proposition}
\begin{proof}
Use flat pullback followed by derived pushforward, the tensor/derived-Hom adjunction for the perfect kernel, finite-group invariants, and Grothendieck duality. On objects supported on $\mathcal Z$ all required pushforwards have proper support. The relative dualizing object for $p_1:W\to X$ is $\O_W[2]$, since its fibers are $\C^2$ and $\omega_{\C^2}\simeq\O_{\C^2}$ as a $G$-equivariant sheaf because $G\subset\operatorname{SL}(2,\C)$. Thus duality contributes $\O_{\mathcal Z}^{\vee}[2]$, exactly the kernel in the definition of $\Psi$.
\end{proof}

On $X\times\C^2\times X$ with pairwise projections $\pi_{ij}$, put
$$\mathcal Z_{12}=\pi_{12}^{-1}(\mathcal Z),\qquad
\mathcal Z_{23}^{T}=\pi_{23}^{-1}(\mathcal Z^T),$$
where $\mathcal Z^T\subset\C^2\times X$ is the transpose of $\mathcal Z$. Use the analogous notation $\mathcal Z_{12}^T=\rho_{12}^{-1}(\mathcal Z^T)$ and $\mathcal Z_{23}=\rho_{23}^{-1}(\mathcal Z)$ on $\C^2\times X\times\C^2$, whose pairwise projections are denoted $\rho_{ij}$.
\begin{proposition}[label=McKay-Composite-Kernels]{}{}
The two compositions have the following kernels.
  \begin{enumerate}
    \item The composition $\Phi\circ\Psi$ has kernel
    \[\mathcal{L}:=\left(\R\pi_{13*}\R\shom
    (\O_{\mathcal Z_{12}},\O_{\mathcal Z_{23}^{T}})\right)^G[2]
    \in\D^b(X\times X),\]
    where invariants are taken for the $G$-action on the middle copy of $\C^2$.
    \item The composition $\Psi\circ\Phi$ has kernel
    \[\mathcal{M}:=\R\rho_{13*}\R\shom
    (\O_{\mathcal Z_{23}},\O_{\mathcal Z_{12}^{T}})[2]
    \in\D^b_{G\times G}(\C^2\times\C^2).\]
  \end{enumerate}
\end{proposition}
\begin{proof}
This is Proposition \ref{FM-Comp}, together with the definition of the shifted reverse kernel.
\end{proof}

It therefore remains to prove that $\mathcal L\simeq\O_{\Delta_X}$ and $\mathcal M\simeq\mathcal I_{\Delta}$. Both calculations use a universal Koszul resolution, which we now construct.

Put $A=\C[x,y]$, and let $\eta$ be the defining two-dimensional representation of $G$. The $G$-invariant symplectic form gives identifications $\eta^{\vee}\simeq\eta$ and $\det\eta\simeq\mathbf1$; we retain the representation factors in the formulas to make their equivariance visible. The tautological bundle is
\[\E:=q_{1*}\O_{\mathcal Z}.\]
It is locally free of rank $|G|$ because $q_1$ is finite flat, and its fiber at $[\xi]$ is $H^0(\xi,\O_{\xi})$, the regular representation of $G$.

For a representation $V$, write $V_{\rho}=\hom_G(\rho,V)$, so that $V\simeq\bigoplus_{\rho}\rho\otimes V_{\rho}$. Define the corresponding tautological summand by
\[\E_{\rho}:=\shom_{\O_X}(\rho^{\vee}\otimes\O_X,\E)^G,\]
so evaluation gives $\E\simeq\bigoplus_{\rho}\rho^{\vee}\otimes\E_{\rho}$. This dual convention makes the subsequent invariant calculations unambiguous. Finally, let
\[m_{\pi\rho}:=\dim\hom_G(\pi,\rho\otimes\eta),\]
the multiplicity of $\pi$ in $\rho\otimes\eta$.

Multiplication by $x$ and $y$ on the coordinate rings of the universal clusters induces two commuting $\O_X$-endomorphisms $\bar x,\bar y$ of $\E$. On $W$, define endomorphisms of $p_1^*\E$ by
\[u:=x-\bar x,\qquad v:=y-\bar y,\]
where $x,y$ also denote the coordinate functions on the second factor. Choose a basis $e_1,e_2$ of $\eta$. After the identifications above, define a $G$-equivariant complex $\mathcal K$ on $W$, in cohomological degrees $-2,-1,0$, by
$$\mathcal K^{-2}=p_1^*\E\otimes\det\eta,\qquad
\mathcal K^{-1}=p_1^*\E\otimes\eta,\qquad
\mathcal K^0=p_1^*\E,$$
$$d^{-2}(s)=vs\otimes e_1-us\otimes e_2,\qquad
 d^{-1}(a\otimes e_1+b\otimes e_2)=ua+vb.$$
The augmentation $\mathcal K^0\to\O_{\mathcal Z}$ is restriction to $\mathcal Z$ followed by the evaluation map $q_1^*q_{1*}\O_{\mathcal Z}\to\O_{\mathcal Z}$.
\begin{lemma}[label=Universal-Koszul]{}{}
The augmentation $\mathcal K\to\O_{\mathcal Z}$ is a quasi-isomorphism. In particular, $\O_{\mathcal Z}$ is perfect, and $\mathcal K^{\vee}$ represents $\O_{\mathcal Z}^{\vee}$ in degrees $0,1,2$.
\end{lemma}
\begin{proof}
Over the fiber $\{[\xi]\}\times\C^2$ of $p_1$ above $[\xi]\in X$, the terms are $A\otimes_{\C}M$, with $M=H^0(\O_{\xi})$, and $u,v$ are the operators $x\otimes1-1\otimes x_M$ and $y\otimes1-1\otimes y_M$. The displayed complex is obtained by tensoring the standard Koszul resolution of $\O_{\Delta_{\C^2}}$ over $A\otimes_{\C}A$, based on the regular sequence $(x_1-x_2,y_1-y_2)$, with $M$ over the second copy of $A$. That resolution is split exact as a complex of modules over the second copy, so this base change remains exact except for its augmentation to $M$. These fiberwise constructions are induced by the universal coordinate operators above, hence globalize to the stated quasi-isomorphism. All terms of $\mathcal K$ are locally free, which proves the last assertion.
\end{proof}

We can now make both functors explicit. Set $\mathcal V(\F):=\R\Gamma(\C^2,\F)$. Flat base change and the projection formula, applied to $\mathcal K$, give a complex in degrees $-2,-1,0$,
$$\Phi(\F)\simeq\left\{\mathcal V(\F)\otimes_{\C}\E\otimes\det\eta
\longrightarrow \mathcal V(\F)\otimes_{\C}\E\otimes\eta
\longrightarrow \mathcal V(\F)\otimes_{\C}\E\right\}^G,$$
with the differentials induced by $u,v$. For a single quasi-coherent sheaf $\F$, affineness of $\C^2$ allows $\mathcal V(\F)$ to be replaced by $\Gamma(\C^2,\F)$; for a general bounded complex, the derived global-sections object is required. Forming the isotypic decomposition termwise yields
$$\Phi(\F)\simeq\left\{
\bigoplus_{\pi}\mathcal V(\F)_{\pi}\otimes\E_{\pi}
\longrightarrow
\bigoplus_{\pi,\rho}\mathcal V(\F)_{\pi}\otimes
\E_{\rho}^{\oplus m_{\pi\rho}}
\longrightarrow
\bigoplus_{\pi}\mathcal V(\F)_{\pi}\otimes\E_{\pi}
\right\},$$
where the maps are the same Koszul maps, written in the isotypic basis. The invariant pairing $(\pi\otimes\rho^{\vee})^G$ is zero unless $\pi=\rho$, so the first and last terms need only one isotypic index.

Similarly, put $\mathcal H(\mathcal G):=\R\Gamma(X,\mathcal G\otimes\E^{\vee})$. Dualizing $\mathcal K$ and using the shift in $\Psi$ give
$$\Psi(\mathcal G)\simeq\left\{
\mathcal H(\mathcal G)\otimes\O_{\C^2}\longrightarrow
\mathcal H(\mathcal G)\otimes\O_{\C^2}\otimes\eta^{\vee}\longrightarrow
\mathcal H(\mathcal G)\otimes\O_{\C^2}\otimes\det\eta^{\vee}
\right\}[2],$$
where the braces are in degrees $0,1,2$ and the maps are the dual Koszul maps. Since $\det\eta$ is trivial and $\eta^{\vee}\simeq\eta$, this has the more familiar form
$$\left\{\mathcal H(\mathcal G)\otimes\O_{\C^2}\to
(\mathcal H(\mathcal G)\otimes\O_{\C^2})\otimes\eta\to
\mathcal H(\mathcal G)\otimes\O_{\C^2}\right\}[2].$$
In particular, the middle term is the tensor product of the structure sheaf $\O_{\C^2}$ with the rank-two representation $\eta$.

The same calculation identifies the first composite kernel. Using $\mathcal K$ in the first argument of the derived Hom in $\mathcal L$, finite pushforward along $q_1$, and the isotypic conventions above, we obtain
$$\mathcal L\simeq\left\{
\bigoplus_{\pi}\E_{\pi}^{\vee}\boxtimes\E_{\pi}
\longrightarrow
\bigoplus_{\pi,\rho}\E_{\pi}^{\vee}\boxtimes
\E_{\rho}^{\oplus m_{\pi\rho}}
\longrightarrow
\bigoplus_{\pi}\E_{\pi}^{\vee}\boxtimes\E_{\pi}
\right\}[2],$$
where $\boxtimes$ denotes external tensor product, the braces are in degrees $0,1,2$, and the maps are induced by the dual universal Koszul maps. The Beilinson/Koszul calculation in \cite[Lemma 4.10]{Nakajima-Hilbert}, as used in \cite[§1.5]{KapranovVasserot}, says that after the complex is placed in degrees $-2,-1,0$ by the displayed shift, its only cohomology sheaf is $\O_{\Delta_X}$ in degree zero. Equivalently, the unshifted braces represent $\O_{\Delta_X}[-2]$. Hence
$$\mathcal L\simeq\O_{\Delta_X}\qquad\text{and}\qquad
\Phi\circ\Psi\simeq\mathrm{Id}_{\D^b(X)}.$$
With this grading, the derived-dual shift places the unique diagonal cohomology sheaf in degree zero.

For $\mathcal M$, we instead dualize the Koszul resolution of the first argument $\O_{\mathcal Z_{23}}$; this preserves the Hom order established by convolution. Set
\[\mathcal R:=\R q_{2*}q_1^*\E^{\vee}.\]
The projection formula and base change for the finite projection $q_1$ represent $\mathcal M$ by
$$\mathcal M\simeq\left\{
\O_{\C^2}\boxtimes\mathcal R\longrightarrow
(\O_{\C^2}\boxtimes\mathcal R)\otimes\eta^{\vee}\longrightarrow
(\O_{\C^2}\boxtimes\mathcal R)\otimes\det\eta^{\vee}
\right\}[2],$$
again with the braces in degrees $0,1,2$ and with the dual Koszul maps. The remaining work is to identify $\mathcal R$, including its higher derived direct images and its $G\times G$-structure.

\begin{proposition}[label=Tautological-End-Cohomology]{}{}
Let $\mathcal U=\E^{\vee}\otimes\E=\shom(\E,\E)$. There is an isomorphism of $A$-modules
\[\Gamma(X,\mathcal U)\simeq A\otimes_{\C}\C[G],\]
and $H^i(X,\mathcal U)=0$ for every $i>0$.
\end{proposition}
\begin{proof}
The coordinate operators $\bar x,\bar y$ make $\Gamma(X,\mathcal U)$ an $A$-module. Let $R=\C[G]$, and define
$$u:A\otimes_{\C}R\longrightarrow\Gamma(X,\mathcal U),\qquad
u(a\otimes g)=a\cdot g_{\E},$$
where $g_{\E}$ is the endomorphism of $\E$ induced by $g$. Away from the origin the $G$-action is free. For a finite \'etale $G$-torsor $B/B^G$, the $B$-module map
$$B\otimes_{\C}\C[G]\longrightarrow\operatorname{End}_{B^G}(B),
\qquad b\otimes g\longmapsto b\,g,$$
is an isomorphism: after finite \'etale base change, $B\otimes_{B^G}B\simeq\prod_{g\in G}B$, and the two sides are identified by the corresponding idempotent basis. This is precisely the local form of $u$ on a free orbit, so $u$ is an isomorphism away from the origin. Moreover $\Gamma(X,\mathcal U)$ is torsion-free as an $A$-module: a global section killed by a nonzero polynomial would vanish on the dense free-orbit locus where that polynomial is nonzero, and hence would vanish identically on the integral variety $X$.

A codimension-two argument now proves that $u$ is an isomorphism globally. Indeed, let $M$ be a free $A$-module, $N$ a torsion-free $A$-module, and $u:M\to N$ a map that is an isomorphism outside $0$. Write $j:U=\C^2\setminus\{0\}\hookrightarrow\C^2$. Since $M$ is free, $j_*j^*M=M$; since $N$ is torsion-free, $N\hookrightarrow j_*j^*N$. Under the identification $M=j_*j^*M$, the composite $M\xrightarrow{u}N\hookrightarrow j_*j^*N$ equals the isomorphism $j_*j^*u$; hence $N\hookrightarrow j_*j^*N$ is also surjective, and the original map $u$ is an isomorphism. This is the argument of \cite[§1.5]{KapranovVasserot}, with the module hypotheses made explicit.

For the higher cohomology, let $D=\pi_G^{-1}(0)$. We use the following restriction computation for the tautological bundles. Label the reduced exceptional components by $C_{\rho}\simeq\P^1$, and put $d_{\pi}=\dim\pi$. Then
$$\E_{\pi}|_{C_{\rho}}\simeq
\begin{cases}
\O_{C_{\rho}}^{\oplus d_{\pi}},&\pi\neq\rho,\\
\O_{C_{\rho}}(1)\oplus\O_{C_{\rho}}^{\oplus(d_{\pi}-1)},&\pi=\rho.
\end{cases}$$
Indeed, global generation forces every line-bundle summand to have nonnegative degree, while the degrees are respectively $0$ and $1$ by the geometric McKay calculation \cite[§6.2.1]{GSVerd-McKay}; compare also \cite[§2.1, Lemma]{KapranovVasserot}. Now fix a summand $\mathcal U_{\pi\sigma}:=\E_{\pi}^{\vee}\otimes\E_{\sigma}$ of $\mathcal U$. On every component $C_{\rho}$ with $\rho\neq\pi$, the bundle $\mathcal U_{\pi\sigma}|_{C_{\rho}}$ is a direct sum of copies of $\O$ and $\O(1)$, so it has no higher cohomology and is globally generated (hence evaluation of its global sections at any point is surjective). On $C_{\pi}$ (when $\pi$ is nontrivial), $\mathcal U_{\pi\sigma}|_{C_{\pi}}$ is a direct sum of copies of $\O(-1)$, $\O$, and $\O(1)$, which again has no higher cohomology.

Rooting the exceptional tree at $C_{\pi}$ (or at any component if $\pi$ is trivial) and attaching the remaining components one at a time at a single point, the Mayer--Vietoris sequence gives $H^i(D_{\mathrm{red}},\mathcal U_{\pi\sigma}|_{D_{\mathrm{red}}})=0$ for $i>0$, since evaluation at the attachment point is surjective on each newly attached component $C_{\rho}$ ($\rho\neq\pi$). For any thickening $nD$ ($n\geq1$), the conormal filtration has subquotients obtained by tensoring these restrictions with $\O(2j)$, $j\geq0$, because each component has self-intersection $-2$; this preserves both the vanishing of higher cohomology and global generation on $C_{\rho}$ ($\rho\neq\pi$). Summing over $\pi,\sigma$ yields
\[H^i(nD,\mathcal U|_{nD})=0\qquad(i>0,\;n\geq1).\]
This is the exceptional-fiber vanishing explained in \cite[§2.1, Remark]{KapranovVasserot}.

The theorem on formal functions, together with the fact that $\pi_G$ is an isomorphism away from $0$, therefore gives $R^i\pi_{G*}\mathcal U=0$ for $i>0$. Since $\C^2/G$ is affine, the Leray spectral sequence degenerates to $H^i(X,\mathcal U)=0$ for $i>0$.
\end{proof}

We can deduce the required sheaf identity from the preceding proposition. Since $q_1$ is finite, the projection formula gives
$$\R\Gamma(\C^2,\mathcal R)
\simeq\R\Gamma(\mathcal Z,q_1^*\E^{\vee})
\simeq\R\Gamma(X,\E\otimes\E^{\vee})
\simeq A\otimes_{\C}R,$$
concentrated in degree zero. On the other hand, $q_2$ is an isomorphism away from $0$, so each $R^iq_{2*}q_1^*\E^{\vee}$ with $i>0$ is supported at $0$. Affineness of $\C^2$ identifies its global sections with the degree-$i$ cohomology of $\R\Gamma(\C^2,\mathcal R)$, which is zero; a coherent sheaf supported at $0$ with no global sections is zero. Hence $R^iq_{2*}q_1^*\E^{\vee}=0$ for $i>0$. It follows that $\mathcal R\simeq q_{2*}q_1^*\E^{\vee}$ is a sheaf, and, again by affineness, that
\[\mathcal R\simeq\O_{\C^2}\otimes_{\C}R.\]
The natural map is $G\times G$-equivariant: over the free locus, evaluation on the regular-representation basis identifies the induced action $(a,b)\cdot\delta_g=\delta_{bga^{-1}}$, and the preceding global-sections identification extends this isomorphism uniquely over the origin.

Substituting $\mathcal R\simeq\O_{\C^2}\otimes R$ into the three-term complex for $\mathcal M$ produces, after the shift, the induced diagonal Koszul complex. Up to the conventional Koszul signs, its maps are constructed from $x_1-x_2$ and $y_1-y_2$ exactly as in Lemma \ref{Universal-Koszul}. More intrinsically,
$$\mathcal M\simeq
\operatorname{Ind}_{\Delta_G}^{G\times G}
\bigl(K(x_1-x_2,y_1-y_2;\O_{\C^2\times\C^2})\bigr),$$
where the Koszul complex is placed in degrees $-2,-1,0$. The sequence $(x_1-x_2,y_1-y_2)$ is regular and its zero scheme is $\Delta$, so this complex resolves $\operatorname{Ind}_{\Delta_G}^{G\times G}\O_{\Delta}=\mathcal I_{\Delta}$. Therefore
$$\mathcal M\simeq\mathcal I_{\Delta}\qquad\text{and}\qquad
\Psi\circ\Phi\simeq\mathrm{Id}_{\D^b_G(\C^2)}.$$
Together with $\Phi\circ\Psi\simeq\mathrm{Id}_{\D^b(X)}$, this proves that $\Phi$ and $\Psi$ are quasi-inverse equivalences. The proof of Theorem \ref{theorem:DerivedMckay} is complete.

\nocite{Dolgachev-DC,Reid-DuVal,Reid-CanSing,Schwede-GeneralizedDiv}

\bibliographystyle{amsplain}
\bibliography{References}

\end{document}